\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Acoustic properties of superfluid helium-4}
\author{Banica 2.2 and Codex 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
How much of the excitation spectrum of superfluid helium-4 can we hear? A horizontal line can meet the dispersion curve at $3$ different momenta. In Landau's model of independent excitations with a fixed spectrum we construct different smooth curves with the same heat capacity, normal density and first and second sound speeds. We prove that either the cubic term of the relative current or the linear thermal conductance of an ideal ballistic aperture removes the ambiguity. Exact data at temperatures $T_0/n$, $n\geq1$, suffice. We give a reconstruction algorithm and a sharp stability estimate for the underlying moment problem. At finitely many temperatures even exact heat capacity, normal density and cubic response leave the roton curvature arbitrary. We find the optimal logarithmic powers for the recovery of the roton parameters under regularity assumptions. We show how the cubic response can change sign at fixed entropy and illustrate the effect on a spectrum based on neutron data.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take a vessel of liquid helium, cool it to $1$ K, and send a short pulse from one end to the other. The time of flight will of course depend on the length of the vessel. It will also depend, quite substantially, on what we used for sending the pulse. For a distance of $1$ meter the 2 times that we have in mind are about
\[
 4.2\ {\rm ms}\qquad\hbox{and}\qquad 53\ {\rm ms}.
\]
The first experiment can be made with a piston, and the second one with a heater. In the first case we have an ordinary sound wave. In the second case what travels along the vessel is essentially a wave of temperature. In particular a thermometer can be used as a receiver.

These are first and second sound. The numbers above come from the recommended velocities at saturated vapor pressure of Donnelly and Barenghi \cite{DB}. We have idealized a little the role played by the piston and by the heater. In general either of them can excite both sounds.

We have been interested for some time in the speed of sound, starting with the experiments on sonic horizons in a gas of rubidium atoms, see for instance Steinhauer \cite{Ste}. In the models of \cite{Rb,Cs} one computes a speed by differentiating the energy. With several components, or at positive temperature, the question becomes more interesting, as in \cite{Na,K,Li}. There are several speeds, and it matters very much what moves in each of the waves. The question that we would like to ask here goes in the other direction.

\begin{center}
\emph{How much of the excitation spectrum of a liquid can we hear?}
\end{center}

There is an obvious difficulty. A sound speed is a number, whereas a spectrum is a function. However, the speed can be measured at many temperatures. In helium we have the additional luxury of a second sound, and we can make calorimetric measurements too. Thus there is no shortage of functions. The difficulty, as we will see, is that some quite different experiments give us the same information about the spectrum.

\subsection*{A curve with 2 turns}

We will be concerned with ordinary liquid helium-4, in 3 dimensions. Write $p$ for the length of the momentum of an elementary excitation, and $E(p)$ for its energy. At small momentum we have $E(p)\simeq cp$, where $c$ is the limiting velocity of first sound. There is a local maximum, called the maxon, and further on a local minimum, called the roton minimum. Here is a picture, using the data of Godfrin et al.\ \cite{God}. As usual for neutron measurements the horizontal coordinate is $k=p/\hbar$.

\begin{center}
\begin{tikzpicture}[x=4.75cm,y=3.55cm,font=\small]
\fill[teal!7] (0,.7418) rectangle (2.4,1.191);
\draw[->] (0,0)--(2.57,0) node[right] {$k$ (\AA$^{-1}$)};
\draw[->] (0,0)--(0,1.49) node[above] {$E$ (meV)};
\foreach \x in {0.5,1,1.5,2,2.4}{\draw (\x,0)--(\x,-.025) node[below] {$\x$};}
\foreach \y in {.3,.6,.9,1.2}{\draw (0,\y)--(-.02,\y) node[left] {$\y$};}
\draw[blue!65!black,very thick] plot coordinates {(0.000000,0.000000) (0.010000,0.015750) (0.020000,0.031623) (0.030000,0.047611) (0.040000,0.063702) (0.050000,0.079890) (0.060000,0.096162) (0.070000,0.112512) (0.080000,0.128928) (0.090000,0.145403) (0.100000,0.161925) (0.110000,0.178487) (0.120000,0.195078) (0.130000,0.211690) (0.140000,0.228313) (0.150000,0.244937) (0.160000,0.261553) (0.170000,0.278152) (0.180000,0.294724) (0.190000,0.311261) (0.200000,0.327752) (0.210000,0.344188) (0.220000,0.360561) (0.230000,0.376860) (0.240000,0.393076) (0.250000,0.409200) (0.260000,0.425317) (0.270000,0.441510) (0.280000,0.457765) (0.290000,0.474068) (0.300000,0.490408) (0.310000,0.506769) (0.320000,0.523138) (0.330000,0.539503) (0.340000,0.555850) (0.350000,0.572166) (0.360000,0.588436) (0.370000,0.604648) (0.380000,0.620788) (0.390000,0.636843) (0.400000,0.652800) (0.410000,0.668645) (0.420000,0.684364) (0.430000,0.699944) (0.440000,0.715373) (0.450000,0.730636) (0.460000,0.745720) (0.470000,0.760612) (0.480000,0.775298) (0.490000,0.789765) (0.500000,0.804000) (0.510000,0.817934) (0.520000,0.831509) (0.530000,0.844727) (0.540000,0.857590) (0.550000,0.870100) (0.560000,0.882231) (0.570000,0.894002) (0.580000,0.905489) (0.590000,0.916764) (0.600000,0.927900) (0.610000,0.938971) (0.620000,0.949935) (0.630000,0.960693) (0.640000,0.971148) (0.650000,0.981200) (0.660000,0.990899) (0.670000,1.000335) (0.680000,1.009472) (0.690000,1.018272) (0.700000,1.026700) (0.710000,1.035011) (0.720000,1.043411) (0.730000,1.051787) (0.740000,1.060024) (0.750000,1.068010) (0.760000,1.075631) (0.770000,1.082774) (0.780000,1.089325) (0.790000,1.095172) (0.800000,1.100200) (0.810000,1.104774) (0.820000,1.109327) (0.830000,1.113851) (0.840000,1.118335) (0.850000,1.122771) (0.860000,1.127150) (0.870000,1.131462) (0.880000,1.135698) (0.890000,1.139849) (0.900000,1.143905) (0.910000,1.147858) (0.920000,1.151697) (0.930000,1.155415) (0.940000,1.159001) (0.950000,1.162447) (0.960000,1.165743) (0.970000,1.168880) (0.980000,1.171848) (0.990000,1.174639) (1.000000,1.177244) (1.010000,1.179652) (1.020000,1.181855) (1.030000,1.183844) (1.040000,1.185609) (1.050000,1.187142) (1.060000,1.188432) (1.070000,1.189471) (1.080000,1.190249) (1.090000,1.190757) (1.100000,1.190987) (1.110000,1.190929) (1.120000,1.190590) (1.130000,1.189989) (1.140000,1.189148) (1.150000,1.188087) (1.160000,1.186825) (1.170000,1.185383) (1.180000,1.183782) (1.190000,1.182041) (1.200000,1.180180) (1.210000,1.178221) (1.220000,1.176183) (1.230000,1.174087) (1.240000,1.171952) (1.250000,1.169800) (1.260000,1.167435) (1.270000,1.164668) (1.280000,1.161529) (1.290000,1.158047) (1.300000,1.154252) (1.310000,1.150172) (1.320000,1.145838) (1.330000,1.141277) (1.340000,1.136521) (1.350000,1.131597) (1.360000,1.126536) (1.370000,1.121366) (1.380000,1.116117) (1.390000,1.110819) (1.400000,1.105500) (1.410000,1.099953) (1.420000,1.093990) (1.430000,1.087666) (1.440000,1.081039) (1.450000,1.074166) (1.460000,1.067104) (1.470000,1.059909) (1.480000,1.052639) (1.490000,1.045350) (1.500000,1.038100) (1.510000,1.030814) (1.520000,1.023367) (1.530000,1.015744) (1.540000,1.007927) (1.550000,0.999900) (1.560000,0.991623) (1.570000,0.983097) (1.580000,0.974367) (1.590000,0.965478) (1.600000,0.956475) (1.610000,0.947401) (1.620000,0.938302) (1.630000,0.929223) (1.640000,0.920207) (1.650000,0.911300) (1.660000,0.902403) (1.670000,0.893451) (1.680000,0.884537) (1.690000,0.875755) (1.700000,0.867200) (1.710000,0.858636) (1.720000,0.849854) (1.730000,0.840986) (1.740000,0.832167) (1.750000,0.823528) (1.760000,0.815203) (1.770000,0.807325) (1.780000,0.800027) (1.790000,0.793441) (1.800000,0.787700) (1.810000,0.782349) (1.820000,0.776916) (1.830000,0.771509) (1.840000,0.766236) (1.850000,0.761204) (1.860000,0.756522) (1.870000,0.752298) (1.880000,0.748639) (1.890000,0.745654) (1.900000,0.743451) (1.910000,0.742138) (1.920000,0.741824) (1.930000,0.742616) (1.940000,0.744423) (1.950000,0.747091) (1.960000,0.750472) (1.970000,0.754414) (1.980000,0.758766) (1.990000,0.763379) (2.000000,0.768100) (2.010000,0.773535) (2.020000,0.780290) (2.030000,0.788212) (2.040000,0.797152) (2.050000,0.806958) (2.060000,0.817479) (2.070000,0.828565) (2.080000,0.840064) (2.090000,0.851826) (2.100000,0.863700) (2.110000,0.876542) (2.120000,0.890920) (2.130000,0.906246) (2.140000,0.921935) (2.150000,0.937400) (2.160000,0.952726) (2.170000,0.968309) (2.180000,0.984030) (2.190000,0.999766) (2.200000,1.015400) (2.210000,1.031097) (2.220000,1.047031) (2.230000,1.063095) (2.240000,1.079181) (2.250000,1.095180) (2.260000,1.110985) (2.270000,1.126487) (2.280000,1.141579) (2.290000,1.156153) (2.300000,1.170100) (2.310000,1.183419) (2.320000,1.196239) (2.330000,1.208648) (2.340000,1.220734) (2.350000,1.232585) (2.360000,1.244289) (2.370000,1.255935) (2.380000,1.267610) (2.390000,1.279402) (2.400000,1.291400)};
\draw[blue!65!black] plot[only marks,mark=*,mark size=1.1pt] coordinates {(0.000000,0.000000) (0.250000,0.409200) (0.500000,0.804000) (0.550000,0.870100) (0.600000,0.927900) (0.650000,0.981200) (0.700000,1.026700) (0.800000,1.100200) (1.103000,1.191000) (1.250000,1.169800) (1.400000,1.105500) (1.500000,1.038100) (1.550000,0.999900) (1.650000,0.911300) (1.700000,0.867200) (1.800000,0.787700) (1.918000,0.741800) (2.000000,0.768100) (2.100000,0.863700) (2.150000,0.937400) (2.200000,1.015400) (2.300000,1.170100) (2.400000,1.291400)};
\draw[red!80!black] (0,.9)--(2.42,.9);
\foreach \x/\i in {.57519/1,1.66269/2,2.12597/3}{
\draw[dashed,red!80!black] (\x,.9)--(\x,.17) node[below] {$k_\i$};
\fill[red!80!black] (\x,.9) circle (1.8pt);}
\node[above] at (1.103,1.205){maxon};
\node[below] at (1.918,.715){roton};
\end{tikzpicture}
\end{center}

Consider for instance an energy of $0.9$ meV. There are 3 possible values of $k$, approximately
\[
 0.58,\qquad 1.66,\qquad 2.13
 \qquad\hbox{in inverse Angstroms}.
\]
An experiment in which we send in a neutron and measure what happened to its energy and momentum can distinguish the 3 points. A calorimeter has no access to the directions or lengths of the individual momenta. It counts excitations of a given energy, with a temperature dependent weight. We must understand what is lost in doing this.

For $e>0$ put
\[
 M_j(e)=\int_{E(p)\leq e}p^{2j+2}\,dp,\qquad j=0,1,2,\ldots
\]
Thus $4\pi M_0(e)$ is a volume in momentum space. For energies between the roton minimum and the maxon, denote the 3 solutions of $E(p)=e$ by $p_1<p_2<p_3$. The points having energy at most $e$ form a ball and a spherical shell. We have
\[
 M_j(e)=\frac{p_1^{2j+3}-p_2^{2j+3}+p_3^{2j+3}}{2j+3}.
\]
The $p_i$ are the momenta of the excitations. The $M_j$ are the moments of a measure. The distinction will be important throughout the paper. In particular the middle minus sign comes from subtracting the empty ball inside the outer shell.

\subsection*{What we assume about the liquid}

We use the theory of Landau \cite{La,Lab}, with independent bosonic excitations. At a given mass density $\rho$ we keep the dispersion curve fixed as the temperature varies. The continuous curve starts at $0$ with positive slope. It increases strictly to the maxon, decreases strictly to a positive roton energy, then increases strictly again. We use either a fixed finite momentum interval with the last energy above the maxon, or the half-line with $E(p)\geq v_*p$ for some $v_*>0$. We call such curves admissible. Smoothness assumptions needed for differentiation are given below.

There are limitations to this description. A sharp excitation can acquire a width and its energy can move with the temperature. Moreover, a single excitation branch need not account for all the thermodynamics. We make the restriction to one branch explicit, including in the computation with experimental data. A curve on a finite interval is used with the corresponding cutoff in the integrals.

Write $C_V$ for the heat capacity per unit volume at constant volume, and $\rho_n$ for the normal mass density. Let $w$ be the signed velocity of the normal component with respect to the superfluid, along a fixed axis. The momentum per unit volume of the excitations in the superfluid frame has the expansion
\[
 j_0(T,w)=\rho_n(T)w+\chi_3(T)w^3+O(w^5).
\]
Here $T$ and $\rho$ are held fixed in taking the coefficients. Our first conclusion concerns what happens if we stop at the linear term.

\begin{introthm}\label{introA}
In the smooth class there are infinitely many different admissible spectra with the same $C_V(T)$ and $\rho_n(T)$ at every temperature. The spectra can be chosen in smooth families over an interval of densities, with the same ground state energy, so that both sound speeds agree wherever the two-fluid equations apply. The curves can coincide near the origin and near both turns.
\end{introthm}

The loss of information on passing from several branches to a single density of states has a classical counterpart. In the reconstruction of a potential from the period of an oscillator one finds the width of the well at each height, as explained by Landau and Lifshitz \cite{LL}. See also Gomez \cite{Gom} for a partition function. In helium even the extra momentum weight in the normal density leaves a free function.

Brooks and Donnelly \cite{BD} determined an effective helium spectrum using entropy, thermal expansion and normal density. They imposed constraints from neutron scattering and retained one adjustable parameter, the gap, at each state. Uniqueness within such a family is compatible with Theorem A. Here the dispersion at fixed density is independent of temperature and we allow its shape to vary. For a comparison of specific heat with a spectrum obtained by spline interpolation see Donnelly, Donnelly and Hills \cite{DDH}.

In particular the ambiguity has very little to do with the behavior of the excitations at small momentum. It is located on the 3 separate portions of the curve at intermediate energies. There is an important qualification concerning analyticity. If we insist on a real analytic function of $p$ on the whole open momentum interval, the initial part of the curve determines the rest by continuation. There are good reasons to distinguish this question from the one for smooth curves.

\begin{introthm}\label{introB}
Fix the momentum domain and a temperature $T_0>0$. In the independent excitation model with an admissible dispersion, the values of
\[
 C_V(T),\qquad \rho_n(T),\qquad \chi_3(T)
\]
at the temperatures $T=T_0/n$, $n=1,2,\ldots$, determine the whole dispersion curve. The $3$ data sets determine, respectively, $M_0,M_1,M_2$. Alternatively the coefficients of $w,w^3,w^5$ in $j_0$ at the same temperatures suffice, without calorimetry.
\end{introthm}

Thus one can formulate the result entirely at low temperature. It requires exact data at infinitely many temperatures accumulating at zero. This last distinction will be important. At a sufficiently low temperature the contribution of the rotons to the heat capacity is exponentially small.

There are several classical problems behind this statement. The recovery of a distribution of frequencies from the specific heat of a solid was studied, in particular, by Chen \cite{Chen} and Ming et al.\ \cite{Ming}. Alternating interval representations occur in the theory of Chebyshev measures, as in Cerf and Mariconda \cite{CM}, and in the finite Markov moment problem studied by Gosse and Runborg \cite{GR}. Here we have to join these problems, with the particular weights arising from the motion of the liquid.

\subsection*{2 questions of stability}

An individual radius can be almost impossible to locate. For instance, as a shell disappears, its limiting position ceases to be visible in the volume of the set. We will measure the discrepancy between 2 radial sets $A,B$ by
\[
 D(A,B)=\int_{A\mathbin{\triangle} B}p^2\,dp.
\]
Write $M_j(A)=\int_A p^{2j+2}dp$, and use a fixed momentum unit when comparing moments of different orders. We obtain the following estimate.

\begin{introthm}\label{introC}
Let $A,B\subset[0,R]$ each be the union of an initial interval and one further interval, allowing intervals of length zero. Then
\[
 D(A,B)^3\leq 4R^2(1+R^2)^2\max_{0\leq j\leq 2}|M_j(A)-M_j(B)|.
\]
For sets with $M_0$ and $M_1$ equal the factor on the right can be replaced by $4R^2$. Both constants are best possible for every $R>0$.
\end{introthm}

The theorem deals with the last step of reconstruction. The passage from temperatures to moments is a different matter. Even when the 3 momenta stay apart, oscillations of the branches can have an exceedingly small effect on the measured functions.

\begin{introthm}\label{introD}
Fix a compact interval of positive temperatures. Near a smooth admissible curve with regular inverse branches on an open range of energies between the turns, the recovery of $M_2$ on that range from the $3$ responses in Theorem B admits no uniform H\"older estimate in the supremum norms. This holds even with $C_V$ and $\rho_n$ fixed and with any prescribed finite number of derivatives of the perturbation arbitrarily small.
\end{introthm}

\subsection*{A finite experiment}

The preceding instability concerns the 3 separate portions of the curve. What about the roton minimum itself? Its location can be found from $M_0,M_1$ alone, by looking at the appearance of the shell. One might therefore hope that a sufficiently large number of readings would give at least a rough idea of the curvature there.

\begin{introthm}\label{introE}
Let $E$ be a smooth admissible dispersion with $2$ nondegenerate turns, no other interior stationary points and roton minimum $E(p_r)=\Delta$. At any finite set of positive temperatures one can keep all the values of $C_V,\rho_n,\chi_3$ unchanged and prescribe
\[
 \widetilde E(p_r)=d,\qquad \widetilde E'(p_r)=0,\qquad
 \widetilde E''(p_r)=k
\]
for arbitrary $0<d\leq\Delta$ and $k>0$, within the same smooth class.
\end{introthm}

In particular the effective mass can be as large or as small as we please. What is missing is information on the scale over which the curvature persists. With uniform $C^{2,\alpha}$ bounds and separated nondegenerate turns, we obtain logarithmic estimates from noisy data. For example, with errors of size $\delta$ in fixed units and sufficiently many readings, the error in the gap is at most
\[
 C(\log(1/\delta))^{-1-\alpha/2}.
\]
Even if we measure all 3 responses at every temperature up to $T_0$, the exponent cannot in general be increased. The precise hypotheses and the different exponents for momentum and curvature are given in Section 8.

There is also a question about our choice of measurements. In a sound experiment the excitations collide many times in one period. Suppose instead that we count the energy carried by the excitations passing freely through a small opening. Does the need for a nonlinear measurement persist?

\begin{introthm}\label{introF}
Let $E$ be admissible and piecewise continuously differentiable on compact intervals of a prescribed momentum domain. Let $G$ be the linear thermal conductance per unit area for free transmission between $2$ reservoirs at zero drift, with the same fixed dispersion. Then the measurements
\[
 C_V(T),\qquad \rho_n(T),\qquad G(T),\qquad
 T=T_0/n,\quad n=1,2,\ldots
\]
determine $E$ for any $T_0>0$. The same holds with $\rho_n,\chi_3,G$ as the data.
\end{introthm}

The interest of this alternative is that the third input now comes from a linear experiment. One pays for this by having to control the transmission of phonons and rotons. We investigate both routes on an explicit pair of curves obtained from the helium spectrum.

What can we actually measure of the cubic term? Hess \cite{Hess} studied the velocity dependence of the superfluid density with a Helmholtz resonator. We propose measuring the signed third harmonic as well as the frequency shift. This removes the cubic restoring force in an ideal model. There is still a choice to be made in the liquid. If we keep the entropy density fixed instead of the temperature, at the same fixed mass density, the new coefficient satisfies
\[
 -\frac23<\frac{\chi_3^S}{\chi_3}<1 .
\]
Both bounds are sharp. We will see the sign change in a calculation based on the neutron spectrum of helium. We can still recover the spectrum from $C_V,\rho_n,\chi_3^S$. We do not have a set of 3 independently measured functions to which we could apply either reconstruction theorem.

The paper is organized as follows. In Sections 1 to 3 we go from the first experiments with liquid helium to the calculation of the 2 sound speeds. In Section 4 we reverse the calculation. This leads to a moment problem in Section 5, whose stability we study in Section 6. In Section 7 we work with the experimental tables and carry out a numerical reconstruction. Section 8 deals with finitely many temperatures. In Sections 9 and 10 we examine 2 more experiments, with an aperture and a resonator. We compare their predictions for 2 spectra in Section 11 and discuss the effect of interactions in Section 12.

\begin{center}
\begin{tikzpicture}[x=1.08cm,y=1.08cm,font=\small]
\path (-6.85,0)--(6.85,0);
\draw[gray!35] (0,0) circle (2.31);
\foreach \j in {0,...,59}{
\draw[gray!50] (90-6*\j:2.22)--(90-6*\j:2.30);}
\foreach \i/\desc/\anchor/\col in {1/Superfluidity/west/blue,2/Excitations/west/blue,3/First and second sound/west/blue,4/Inversion/west/purple,5/Moments/west/purple,6/Stability/north/purple,7/Experiments/east/orange,8/Finite data/east/orange,9/Heat transport/east/teal,10/Resonator/east/teal,11/2 spectra/east/teal,12/Interactions/south/blue}{
\draw[\col!80!black,line width=1.2pt] (104-30*\i:2.65) arc (104-30*\i:76-30*\i:2.65);
\draw[\col!80!black,line width=.9pt] (90-30*\i:2.12)--(90-30*\i:2.31);
\node[fill=white,inner sep=2pt,text=\col!80!black] at (90-30*\i:2.65) {\bfseries\i};
\node[anchor=\anchor] at (90-30*\i:3.05) {\desc};}
\node[align=center] at (0,0) {\large Acoustics of\\[3pt]\large helium-4};
\end{tikzpicture}
\end{center}

\medskip
{\em Acknowledgments.} We thank Claude for a careful reading, independent numerical checks, the suggestions concerning the choice of moments and the entropy constraint, and the idea of a clock for the contents.

\section{Liquid helium and superfluidity}

The first problem with helium was to make a liquid out of it. In Leiden in 1908 Kamerlingh Onnes succeeded in doing this by using liquid hydrogen in the cooling process. The temperature of boiling helium at atmospheric pressure is about $4.2$ K. In an open vessel the liquid boils away, and one can cool what is left by pumping away the vapor. In this way there is a second experiment available almost as soon as the first one succeeds. How far down can we go before the liquid freezes?

The answer is rather surprising. At the pressure of its own vapor helium-4 stays liquid down to the lowest temperatures. To make a crystal at very low temperature one needs a pressure of about $25$ bar. On the way down in temperature, however, there is a very conspicuous change of state. For the history of the experiments we refer to Donnelly \cite{Don}, and for the properties of the liquid to Donnelly and Barenghi \cite{DB}.

\subsection*{Cooling a liquid}

At saturated vapor pressure the transition in question takes place at about
\[
 T_\lambda=2.1768\ {\rm K}.
\]
The name comes from the shape of the graph of the specific heat. Above this temperature the liquid is called helium I, and below it helium II. The first impression one gets of the colder liquid can be misleading. A vessel full of boiling helium becomes remarkably quiet as the temperature passes the transition. Energy can be transported away from a warm spot so efficiently that the formation of bubbles in the bulk becomes difficult. Surface evaporation continues.

Here is a sketch of the low pressure part of the experiment. The heights in the picture indicate temperatures, and the 2 vessels are connected to pumps. The drawing is schematic. In particular the pressure of the vapor changes as we go down the temperature scale.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[->] (0,0)--(0,4.85) node[above] {$T$ (K)};
\foreach \y/\v in {0/0,1/1,2.18/2.18,3/3,4.2/4.2}{\draw (-.08,\y)--(.08,\y);\node[left] at (-.08,\y){$\v$};}
\draw[gray,dashed] (.1,2.18)--(10.3,2.18);
\draw[blue!70!black,very thick] (.26,0)--(.26,2.16);
\draw[orange!80!black,very thick] (.26,2.2)--(.26,4.2);
\node at (1.80,3.55){helium I};
\node at (1.80,1.05){helium II};
\node[above,fill=white] at (2.05,2.2) {lambda point};
\foreach \x/\y/\co in {3.8/2.7/orange,7.3/.25/blue}{
\begin{scope}[shift={(\x,\y)}]
\fill[\co!12] (.03,.03) rectangle (2.37,1.03);
\draw[very thick] (0,1.5)--(0,0)--(2.4,0)--(2.4,1.5);
\draw[\co!75!black] (.03,1.03)--(2.37,1.03);
\draw[->] (1.2,1.12)--(1.2,1.75) node[above] {vapor};
\draw[red!65!black,thick] (.35,.14)--(2.05,.14);
\end{scope}}
\foreach \x/\y/\r in {4.2/3.2/.08,4.7/3.4/.14,5.3/3.05/.08,5.8/3.43/.10,5.5/3.63/.07,4.4/3.64/.05,4.86/3.04/.05} \draw[orange!70!black] (\x,\y) circle (\r);
\draw[->,gray] (6.4,3.37) to[bend left=22] (8.0,1.88);
\end{tikzpicture}
\end{center}

There is an interesting question behind this elementary observation. If a small amount of heat is given to one end of the liquid, does it spread by diffusion, or does it travel as a wave? For comparison take the heat equation on a line, with a unit mass initially at the origin. At a point $x=L>0$ the temperature signal is proportional to
\[
 \frac1{\sqrt{4\pi Dt}}\exp\left(-\frac{L^2}{4Dt}\right).
\]
Its maximum occurs at $t=L^2/(2D)$, as follows by differentiating the logarithm. If we double the length of the vessel, we must wait 4 times as long. For a wave we wait twice as long. In a long tube one can do the experiment in the frequency domain instead. The spacing of the resonances of an ideal nondispersive wave is $u/(2L)$, with $u$ its speed.

For example, consider the vessel of length $L=1$ m in the introduction. For each of the 2 sounds we can compare the time $t_i=L/u_i$ taken by a pulse with the spacing $\delta f_i$ between successive resonances. Here is what we get from the velocities of Donnelly and Barenghi \cite{DB} at saturated vapor pressure.

\begin{center}
\begin{tabular}{r@{\qquad}rr@{\qquad}rr}
\toprule
$T$ (K)&$t_1$ (ms)&$t_2$ (ms)&$\delta f_1$ (Hz)&$\delta f_2$ (Hz)\\
\midrule
0.60 & 4.20 & 11.93 & 119.15 & 41.925\\
1.00 & 4.21 & 52.83 & 118.90 & 9.465\\
1.70 & 4.29 & 49.19 & 116.55 & 10.165\\
2.15 & 4.55 & 117.76 & 109.85 & 4.246\\
\bottomrule
\end{tabular}
\end{center}

Between $1$ and $1.7$ K the first pulse arrives a little later and the second arrives earlier. We can read the same observation backwards in the last 2 columns. In fact $2t_i\delta f_i=1$ in consistent units. We can therefore check whether a pulse and a series of resonances belong to the same mode without knowing the speed or even the length of the vessel.

\subsection*{The size of a helium atom in the liquid}

We will need a few numbers, partly in order to tell apart the rather different scales entering the problem. The mass of a helium-4 atom is approximately $6.6465\cdot10^{-27}$ kg. Its nucleus consists of 2 protons and 2 neutrons, and the 2 electrons occupy the first shell. In its ground state the atom has spin zero. A collection of such atoms obeys Bose statistics.

Denote the number of atoms per unit volume by $n$, so that $\rho=m n$. At low temperature the values at saturated vapor pressure are approximately
\[
 \rho=145.14\ {\rm kg/m^3},\qquad n=0.02184\ \text{\AA}^{-3}.
\]
It is useful to express the mean spacing by taking the side of a cube containing one atom on average. This gives
\[
 d=n^{-1/3}\simeq3.58\ \text{\AA},\qquad
 \frac{2\pi}d\simeq1.76\ \text{\AA}^{-1}.
\]
The first of these lengths is a spacing, of course, rather than a hard diameter. The second number is already close to the wave number of the roton minimum. Using the more precise values of Godfrin et al.\ \cite{God}, the wavelength at this minimum is $2\pi/1.918=3.28$ Angstroms. A long sound wave and a roton probe the liquid on very different scales.

There is a second comparison to be made, this time with an ideal gas. For free bosons of mass $m$ the thermal wavelength and the maximum density in the excited states are
\[
 \lambda_T=\left(\frac{2\pi\hbar^2}{mk_BT}\right)^{1/2},
 \qquad
 n_{\rm ex}(T)=\frac{\zeta(3/2)}{\lambda_T^3}.
\]
Indeed the occupation number at zero chemical potential is the sum of the exponentials $\exp(-rp^2/2mk_BT)$ with $r\geq1$. On integrating in 3 dimensions the $r$-th Gaussian contributes $r^{-3/2}/\lambda_T^3$. At the density of liquid helium, equating the last expression for $n_{\rm ex}(T)$ to $n$ gives
\[
 T_{\rm ideal}=\frac{2\pi\hbar^2}{mk_B}
 \left(\frac{n}{\zeta(3/2)}\right)^{2/3}\simeq3.14\ {\rm K}.
\]
London \cite{Lon} drew attention in 1938 to the relation between the transition in helium and Bose-Einstein condensation. The numerical comparison explains part of the appeal of this idea. There is also a warning in the calculation. The density of the liquid was supplied to the ideal gas from outside. The ideal gas calculation has no mechanism for binding helium into a liquid at that density.

\subsection*{Which fraction is superfluid?}

There are 2 questions one can ask about the atoms. The first concerns the occupation of a single quantum state. For a homogeneous system the condensate fraction is obtained from the long distance limit of the one-body density matrix, divided by $n$. The second concerns the response to a relative motion. It gives the superfluid fraction $\rho_s/\rho$. The distinction is particularly important for helium.

For instance, take many particles in a box and give their wave function a common phase factor
\[
 \exp\left(\frac{im}{\hbar}\,v\cdot\sum_{a=1}^N x_a\right).
\]
For a Hamiltonian with the usual kinetic energy and a potential depending on relative positions, the kinetic energy changes by $v\cdot P+Nm|v|^2/2$, where $P$ is the total initial momentum. This follows by applying $-i\hbar\nabla$ to the product. We can use a compatible twist at the boundary of the box. In a state at rest the coefficient of $|v|^2/2$ is the full mass. Correlations of the atoms have not disappeared in this computation.

A common change of frame would give this answer even for a normal liquid. For the superfluid response we must specify which part of the system is at rest. In Landau's description the thermal excitations carry the normal mass. At zero temperature there are no thermal excitations, and the model gives $\rho_s=\rho$. Nothing in this conclusion counts the atoms in the zero momentum state. In particular it would be incorrect to insert the condensate fraction in the formula for second sound below.

\subsection*{3 experiments on the same liquid}

The following table describes the information that we will be using. The variables in the middle column are those changed in the experiment. To compare the answers one must also specify the equilibrium state.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{4.5pt}\begin{tabular}{|l|l|l|}
\hline
Experiment&Variables&Information\\ \hline
Calorimetry&Heat and temperature&Heat capacity\\
Sound in a tube&Frequency and length&Wave velocities\\
Neutron scattering&Energy and momentum transfer&Excitation spectrum\\
\hline
\end{tabular}
\end{center}

In the first 2 experiments one can average over an enormous number of atoms before noticing that the liquid has an atomic structure. In the third experiment a wavelength comparable to $d$ is quite natural. The direction in which these experiments are usually related is from the last line to the first 2. A particularly detailed instance of this calculation was given by Godfrin et al.\ \cite{God}.

There is a small thermodynamic point concerning the comparison. A table at saturated vapor pressure follows a curve $(T,\rho(T))$. A derivative at a fixed density follows a different curve. For a quantity $F$ depending on both variables we have
\[
 \frac{d}{dT}F(T,\rho(T))=F_T(T,\rho(T))+F_\rho(T,\rho(T))\rho'(T).
\]
At low temperature the density in the tables changes very little. Our uniqueness assertions will nevertheless refer to a fixed density. In an inverse problem a systematic error, however small, cannot be disposed of by asking for more digits in the answer.

\subsection*{Flow through a narrow channel}

In January 1938 the journal Nature published 2 short papers, by Kapitza \cite{Kap} and by Allen and Misener \cite{AM}. They dealt with the passage of helium II through very narrow openings. A striking feature was the amount of liquid that could get through under a very small pressure difference. Kapitza used the word superfluid.

To see the problem, recall what the viscosity of an ordinary liquid does in a long circular tube. Write $a$ for the radius, $L$ for the length and $\eta$ for the viscosity. With a pressure drop $\delta P$ and a no-slip boundary condition the axial speed $v$ satisfies
\[
 -\eta\frac1r(rv')'=\frac{\delta P}L,\qquad v(a)=0 .
\]
The regular solution is $v(r)=(a^2-r^2)\delta P/(4\eta L)$. Integration over the section of the tube gives the volume per unit time
\[
 Q=\frac{\pi a^4}{8\eta L}\delta P.
\]
Reducing the radius by a factor of $10$ should reduce the flow by a factor of $10000$. A narrow pore is therefore a very good device for stopping an ordinary viscous flow. In helium II such a device became useful for selecting part of the motion.

\subsection*{The fountain}

Soon afterwards Allen and Jones \cite{AJ} reported a curious experiment with heat. Imagine a small vessel of helium II in contact with a bath through a porous plug. The plug is fine enough to impede the normal component, while the superfluid can pass. On heating the inside, liquid enters, and if the exit is a narrow tube the liquid can rise and form a fountain.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[blue!9] (-3.4,.05) rectangle (3.4,1.65);
\draw[thick] (-3.4,2.4)--(-3.4,0)--(3.4,0)--(3.4,2.4);
\draw[blue] (-3.4,1.65)--(-1.28,1.65) (1.28,1.65)--(3.4,1.65);
\fill[teal!16] (-1.25,.48)--(-1.25,2.4)--(-.17,2.4)--(-.17,3.62)--(.17,3.62)--(.17,2.4)--(1.25,2.4)--(1.25,.48)--cycle;
\foreach \s in {-1,1}{
\draw[very thick] (1.25*\s,.48)--(1.25*\s,2.4)--(.17*\s,2.4)--(.17*\s,3.62);
\draw[blue!70!black,thick,->] (.08*\s,3.6) .. controls (.35*\s,4.55) and (1.45*\s,4.4) .. (1.6*\s,3.55);
\draw[blue,->] (1.95*\s,.28)--(.86*\s,.28)--(.86*\s,.85);}
\filldraw[fill=gray!30] (-1.25,.42) rectangle (1.25,.63);
\foreach \x in {-1.16,-1.03,...,1.22} \draw[gray] (\x,.43)--(\x,.61);
\draw[red!75!black,very thick] (-.7,1.21)--(-.45,1.44)--(-.2,1.21)--(.05,1.44)--(.3,1.21)--(.55,1.44);
\draw[red!75!black] (.55,1.44)--(1.9,2.1)--(3.75,2.1) node[right] {heater};
\draw (-1,.53)--(-2.2,-.25)--(-3.45,-.25) node[left] {porous plug};
\node at (-2.35,1.22) {bath};
\node at (0,1.97) {$T+\delta T$};
\node at (2.42,1.19) {$T$};
\end{tikzpicture}
\end{center}

The direction of motion is worth checking. Denote by $s$ the entropy per unit mass and by $\mu$ the chemical potential per unit mass. The thermodynamic identity
\[
 d\mu=\frac{dP}{\rho}-s\,dT
\]
shows that at equal pressure the warmer liquid has the lower chemical potential. At equilibrium across the plug the chemical potentials must be equal, ignoring gravity at the plug. Thus to first order we have
\[
 \delta P=\rho s\,\delta T .
\]
This is the pressure which can be supported at zero flow. For a column of liquid of height $h$, balancing it against $\rho g h$ gives $h=s\,\delta T/g$. For example, an entropy per unit mass of $16$ J/(kg K) and a temperature difference of $0.01$ K give about $1.6$ cm. A flowing jet requires a further analysis of the motion and of the heat supplied.

\subsection*{2 velocities}

Tisza \cite{Tis} proposed in 1938 that 2 motions coexist in helium II. The form of this idea that we use is due to Landau \cite{La,Lab}. We have mass densities and velocities
\[
 \rho=\rho_s+\rho_n,\qquad v_s,\ v_n ,
\]
where the subscripts stand for superfluid and normal. To first order in the velocities, the mass current and the entropy current are respectively
\[
 j=\rho_s v_s+\rho_n v_n,\qquad j_S=\rho s v_n .
\]
In a long tube they can be varied almost independently. In particular, if the ends are closed so that the net mass current is zero, we can still transport heat. Writing $w=v_n-v_s$, the solution of the 2 linear equations is
\[
 v_n=\frac{\rho_s}\rho w,\qquad
 v_s=-\frac{\rho_n}\rho w,\qquad Tj_S=T s\rho_s w .
\]
Thus a small amount of warm liquid need not travel as a whole along the tube in order to transport entropy.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \y/\lab in {1.8/First sound,0/Second sound}{
\node[left] at (-.15,\y+.45) {\lab};
\draw[gray] (0,\y)--(7.5,\y) (0,\y+.9)--(7.5,\y+.9);}
\foreach \x in {.45,2.15,3.85,5.55}{
\draw[->,very thick,blue!80!black] (\x,2.44)--(\x+1,2.44);
\draw[->,very thick,red!80!black] (\x,2.06)--(\x+1,2.06);
\draw[->,very thick,blue!80!black] (\x+.92,.64)--(\x+.39,.64);
\draw[->,very thick,red!80!black] (\x,.26)--(\x+1.31,.26);}
\node[right,blue!80!black] at (7.55,2.44) {$v_s$};
\node[right,red!80!black] at (7.55,2.06) {$v_n$};
\node[right,blue!80!black] at (7.55,.64) {$v_s$};
\node[right,red!80!black] at (7.55,.26) {$v_n$};
\end{tikzpicture}
\end{center}

The arrows show the motions during one half of an oscillation, in the approximation in which the thermal expansion is neglected. In the second line the lengths are schematic. It is the mass currents which cancel, and the velocities can have quite different absolute values.

A particularly convincing test of the theory was the observation by Peshkov \cite{Pesh} of temperature waves in helium II. The story of this experiment, including the early disagreement about the velocity at low temperature, is told by Donnelly \cite{Don}. Here are some numbers from Tables 3.3 and 4.3 of Donnelly and Barenghi \cite{DB}, rounded as in their compilation. The velocities are in meters per second.
\begin{center}
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{|c|r|r|r|r|r|r|r|r|}
\hline
$T$ (K)&$0.6$&$0.8$&$1$&$1.2$&$1.5$&$1.7$&$2$&$2.15$\\ \hline
$u_1$&238.3&238.1&237.8&237.3&235.5&233.1&226.2&219.7\\
$u_2$&83.85&29.28&18.93&18.51&20.03&20.33&16.78&8.492\\
\hline
\end{tabular}
\end{center}

Notice the first 3 entries in each row. Between $0.6$ and $1$ K the velocity of first sound changes by about $2$ parts in $1000$. The velocity of second sound is divided by more than $4$. This is one of the reasons for being interested in second sound as a way of studying the elementary excitations.

\begin{center}
\begin{tikzpicture}[x=3.25cm,font=\small]
\begin{scope}[y=.112cm,shift={(0,-215)}]
\draw[->] (.6,215)--(.6,246) node[above] {$u_1$ (m/s)};
\draw[->] (.6,215)--(2.27,215);
\foreach \v in {220,230,240}{\draw (.58,\v)--(.6,\v) node[left,xshift=-1pt] {$\v$};}
\foreach \v in {.6,1,1.4,1.8,2.15}{\draw (\v,215)--(\v,214.4) node[below] {$\v$};}
\draw[blue!70!black,thick] plot[mark=*,mark size=1pt] coordinates {(0.600000,238.300000) (0.650000,238.300000) (0.700000,238.200000) (0.750000,238.200000) (0.800000,238.100000) (0.850000,238.100000) (0.900000,238.000000) (0.950000,237.900000) (1.000000,237.800000) (1.050000,237.700000) (1.100000,237.600000) (1.200000,237.300000) (1.300000,236.900000) (1.400000,236.300000) (1.500000,235.500000) (1.600000,234.500000) (1.650000,233.800000) (1.700000,233.100000) (1.800000,231.300000) (1.900000,229.000000) (2.000000,226.200000) (2.050000,224.400000) (2.100000,222.300000) (2.150000,219.700000)};
\end{scope}
\begin{scope}[xshift=7.4cm,y=.036cm]
\draw[->] (.6,0)--(.6,96) node[above] {$u_2$ (m/s)};
\draw[->] (.6,0)--(2.27,0);
\foreach \v in {20,40,60,80}{\draw (.58,\v)--(.6,\v) node[left,xshift=-1pt] {$\v$};}
\foreach \v in {.6,1,1.4,1.8,2.15}{\draw (\v,0)--(\v,-1.7) node[below] {$\v$};}
\draw[red!75!black,thick] plot[mark=*,mark size=1pt] coordinates {(0.600000,83.850000) (0.650000,62.730000) (0.700000,47.070000) (0.750000,36.350000) (0.800000,29.280000) (0.850000,24.610000) (0.900000,21.660000) (0.950000,19.900000) (1.000000,18.930000) (1.050000,18.490000) (1.100000,18.350000) (1.200000,18.510000) (1.300000,19.000000) (1.400000,19.560000) (1.500000,20.030000) (1.600000,20.330000) (1.650000,20.370000) (1.700000,20.330000) (1.800000,19.900000) (1.900000,18.830000) (2.000000,16.780000) (2.050000,15.110000) (2.100000,12.690000) (2.150000,8.492000)};
\end{scope}
\node at (2.53,-.90) {$T$ (K)};
\end{tikzpicture}
\end{center}
The vertical scales in the 2 graphs are different. The points are selected recommended values at saturated vapor pressure, joined by line segments. In particular the shallow minimum and maximum of the second curve are visible without extrapolating towards zero temperature.

\subsection*{Waves and relative motion}

There is a difference between the experiment with the 2 pulses and one with a steady heat current. In the pulse experiment the 2 velocities start at zero and the equations are linearized there. In the second experiment there is already a relative velocity. The response can depend on its square. In particular we can have
\[
 \frac{j_0(T,w)}w=\rho_n(T)+\chi_3(T)w^2+\ldots
\]
in the frame of the superfluid. The left side is defined at $w=0$ by continuity. The coefficient $\chi_3$ concerns the curvature of this graph.

To give an example of a possible confusion, suppose that the normal component is held fixed and that the superfluid is moving with velocity $v$. The total current is then $\rho v+j_0(T,-v)$ by the change of frame. We get
\[
 \frac{j}v=\rho_s-\chi_3 v^2+O(v^4),\qquad
 \frac{dj}{dv}=\rho_s-3\chi_3 v^2+O(v^4).
\]
Consequently the coefficient read from a differential response can differ by a factor of $3$ from the one read from a current divided by the velocity. There is a second correction if the density or the temperature changes with the velocity. We discuss the relevance of these formulas to the measurements of Hess \cite{Hess} in Section 7.

Finally, a hydrodynamic wave presupposes that the excitations have time to come to local equilibrium. This becomes difficult at very low temperature. The low temperature limit of the velocity calculated from the hydrodynamic equations is a limit taken within these equations. In an experiment at a fixed frequency the liquid can enter a collisionless regime first. The review by Hu, Yao and Liu \cite{Hu} discusses this issue in connection with second sound.

\section{Elementary excitations and thermodynamics}

The waves in a tube have wavelengths which are large on the scale of the distance between atoms. We now pass to much shorter wavelengths. Consider a neutron of initial wave vector $k$ scattered into a state of wave vector $k'$. Neglecting external forces, the momentum and energy left in the liquid are
\[
 q=\hbar(k-k'),\qquad e=\frac{\hbar^2}{2m_n}(|k|^2-|k'|^2),
\]
where $m_n$ is the neutron mass. Thus the same event gives us 2 numbers $|q|$ and $e$. If one elementary excitation is made, the event contributes to a peak near $e=E(|q|)$. Several excitations can carry the same total momentum and they need not have the same total energy.

The distinction matters for the mathematical problem. We will associate a single positive energy to each $p>0$. We are not attempting to find the full scattering intensity as a function of the 2 variables. For instance, knowing the position of a peak does not in general determine its area or its width.

\subsection*{The shape of the curve}

In the theory of Landau \cite{La,Lab} the excitations at low momentum and those around a second minimum play quite different roles in the thermodynamics. One way to appreciate why the spectrum can turn down after rising is the variational calculation of Feynman \cite{Fey}.

Let $\psi$ be a normalized real ground state for $N$ atoms with kinetic energy $-\hbar^2\sum_i\Delta_i/(2m)$ and a translation invariant position dependent potential. Use periodic boundary conditions and a nonzero reciprocal lattice vector $k$. We consider the trial function
\[
 F_k\psi,\qquad F_k=\sum_{a=1}^N e^{ik\cdot x_a}.
\]
We assume $\psi$ is translation invariant. The trial function then has momentum $\hbar k$. Write $S(k)=\|F_k\psi\|^2/N$ for the static structure factor at this wave vector.

\begin{prop}
If $E_0$ is the ground state energy and $S(k)>0$, the energy expectation of the normalized trial state exceeds $E_0$ by
\[
 \frac{\hbar^2|k|^2}{2mS(k)}.
\]
In particular this expression gives an upper bound for the lowest excitation energy in the corresponding momentum sector.
\end{prop}
\begin{proof}
Multiply the ground state equation by $|F_k|^2\psi$ and integrate by parts. Subtraction from the quadratic form evaluated on $F_k\psi$ cancels the potential and the terms containing derivatives of $\psi$. What remains is
\[
 \frac{\hbar^2}{2m}\sum_a\int |\nabla_a F_k|^2|\psi|^2
 =\frac{N\hbar^2|k|^2}{2m}.
\]
We divide by $NS(k)$ and use the variational principle.
\end{proof}

A pronounced peak of $S(k)$ can therefore bring down the energy of the density trial state. This argument makes the atomic scale in the picture quite natural. The variational estimate alone does not establish a local minimum or identify an isolated neutron peak. Feynman and Cohen \cite{FC} studied the improvement obtained by allowing for the motion induced around an atom.

For reference, the values reported at zero pressure by Godfrin et al.\ \cite{God}, in Tables III and V, are as follows. Here $m$ is the atomic mass, and the last column parametrizes the local curvature by $E''(p)=1/m_*$. Parentheses indicate uncertainties in the last digits.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|c|c|c|}
\hline
Point&$p/\hbar$ (\AA$^{-1}$)&$E$ (meV)&$m_*/m$\\ \hline
Maxon&$1.103(2)$&$1.191(1)$&$-0.545(2)$\\
Roton&$1.918(2)$&$0.7418(10)$&$0.141(2)$\\ \hline
\end{tabular}
\end{center}
We denote the 2 energies by $\Lambda$ and $\Delta$ respectively. In temperature units they are about $13.82$ and $8.61$ K. In particular $\Delta/k_B$ is several times the temperature of the superfluid transition. We will see why rotons can nevertheless be important well below the transition.

\subsection*{Which velocity?}

For a single branch there are already 3 velocity scales to keep apart. The derivative $E'(0)$ is the acoustic slope. At a positive momentum $p$, the group velocity along the momentum is $E'(p)$, and the phase velocity is $E(p)/p$. In the descending part of the curve the group velocity is negative. The momentum of an excitation and the direction in which a wave packet travels can thus be opposite.

To understand the relevance of the third quantity, consider moving a very heavy object through the liquid with velocity $v$. The energy that the object can give up when losing momentum $q$ is $v\cdot q-|q|^2/(2M)$, with $M$ its mass. Passing to the infinite mass limit gives $v\cdot q$. Hence the number
\[
 v_L=\inf_{p>0}\frac{E(p)}p
\]
is the threshold from the one-excitation kinematics. Indeed $E(|q|)-v\cdot q>0$ for every $q\ne0$ if $|v|<v_L$, and this difference is negative for some $q$ if $|v|>v_L$. Below threshold a finite sum of independent excitations cannot help, by adding the same inequalities.

At the roton momentum $p_r$ we obtain the upper bound $v_L\leq\Delta/p_r\simeq58.8$ m/s. Even in the quadratic approximation the exact tangent touches the curve to the right of $p_r$. For
\[
 E_r(p)=\Delta+\frac{(p-p_r)^2}{2m_r}
\]
the tangency equation $p E_r'(p)=E_r(p)$ gives
\[
 p=\sqrt{p_r^2+2m_r\Delta},\qquad
 v=\frac{2\Delta}{p_r+\sqrt{p_r^2+2m_r\Delta}} .
\]
This estimate concerns the assumed excitation branch. A flow in a real vessel can lose energy by producing vortices, and its critical velocity can depend very much on the vessel.

There is a connection here with the motivation for studying sound in the first place. In the long wave approximation a fluid moving against an incident sound can block that sound when its velocity reaches the sound speed. This is the kinematic idea behind the acoustic horizons of Unruh \cite{Un}. For the liquid in our table the one-excitation threshold is already well below the acoustic slope $238.3$ m/s. The construction of a stationary transonic flow in bulk helium would therefore require an analysis of stability. We will work near zero relative velocity.

\subsection*{Sublevels}

Here are our exact assumptions. They are intended to retain the geometry just described, with as little input as possible concerning the shape of the curve.

\begin{defn}
An admissible dispersion on $[0,R]$, or on $[0,\infty)$ when $R=\infty$, is a continuous function $E$ with $E(0)=0$ and $E'(0)=c>0$. There are momenta $0<p_m<p_r<R$ such that $E$ is strictly increasing up to $p_m$, strictly decreasing from $p_m$ to $p_r$, and strictly increasing afterwards. We require
\[
 0<\Delta=E(p_r)<\Lambda=E(p_m)<E(R),\qquad E(p)\geq v_*p
\]
for some $v_*>0$, with $E(R)=\infty$ in the unbounded case.
\end{defn}

We use the radial sublevel $A_e=\{p:E(p)\leq e\}$, disregarding isolated points in integrations. The following picture gives the possibilities. The colored intervals are occupied in the sublevel, with no reference to a quantum occupation number.

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=.91cm,font=\small]
\foreach \y/\lab in {3/{e<\Delta},2/{e=\Delta},1/{\Delta<e<\Lambda},0/{e=\Lambda}}{
\node[left] at (-.25,\y) {$\lab$};\draw[gray!65,->] (0,\y)--(8.7,\y) node[right] {$p$};}
\foreach \y/\b in {3/1.1,2/1.6,1/2.25,0/8}{
\draw[blue!70!black,line width=2.8pt] (0,\y)--(\b,\y);
\fill[blue!70!black] (\b,\y) circle (2pt);}
\fill[orange!75!black] (6.4,2) circle (2.5pt) node[above] {$p_r$};
\draw[orange!80!black,line width=2.8pt] (5.5,1)--(7.23,1);
\foreach \x/\i in {2.25/1,5.5/2,7.23/3}\node[below] at (\x,.98) {$p_\i$};
\fill[blue!70!black] (4.2,0) circle (2pt);\draw[blue!70!black] (4.2,0) circle (2pt) node[below] {$p_m$};
\end{tikzpicture}
\end{center}

Define a measure $\nu_j$ on the energy axis by transporting $p^{2j+2}dp$ through $E$. In integral notation this means
\[
 \int F(e)\,d\nu_j(e)=\int_0^R F(E(p))p^{2j+2}\,dp.
\]
Write $M_j(e)=\nu_j([0,e])$. The measure has no atoms because each level is finite. We will freely write $dM_j$ for $d\nu_j$. The cumulative functions satisfy
\[
 0\leq M_j(e)\leq\frac{(e/v_*)^{2j+3}}{2j+3}.
\]
This bound, including its behavior at zero, will justify the inversions below. It avoids any need to divide by a group velocity at a turning point.

\subsection*{The thermodynamic potential}

The simplest way of keeping track of the relative velocity is to put it in the statistical weight. Work in the frame of the superfluid. For an excitation making an angle $\theta$ with the direction of motion, set $t=\cos\theta$. The energy in the weight is $E(p)-wpt$. The assumption $|w|<v_*$ guarantees positivity for $p>0$. More generally we can use $|w|<v_L$.

Let $\beta=1/(k_BT)$, $A=1/(2\pi^2\hbar^3)$ and $f_\beta(e)=1/(\exp(\beta e)-1)$. For one mode, summing over the possible numbers of excitations gives the geometric series with ratio $\exp(-\beta(E(p)-wpt))$. We multiply over the modes and take the logarithm. The resulting potential per unit volume is
\[
 \Phi(\beta,w)=-\frac A\beta\int_0^R p^2\,dp
 \int_{-1}^1\log(1-e^{-\beta(E(p)-wpt)})\frac{dt}2 .
\]
The factor $A$ comes from $4\pi/(2\pi\hbar)^3$. There is one polarization. The thermodynamics of a relative motion in this frame is discussed by Andreev and Melnikovsky \cite{And}. Our sign convention gives $j_0=\Phi_w$.

At rest the Helmholtz free energy per unit volume in our model is
\[
 F(T,\rho)=F_0(\rho)-\Phi(\beta,0;\rho).
\]
Here the dependence on $\rho$ is through the dispersion, and $F_0$ is the ground state energy density. We have $P=\rho F_\rho-F$. Thus the pressure contribution of the excitations at zero drift is $\Phi-\rho\Phi_\rho$. In general we must know how $E$ depends on density in order to calculate it.

\subsection*{The derivatives at rest}

We use $S=-F_T$ and $C_V=T S_T$ for the entropy and heat capacity per unit volume. These are functions of $T$ at fixed mass density. The energy of the excitations above the ground state is $U=F-F_0+TS$. We obtain the following formulas.

\begin{prop}\label{responses}
For an admissible dispersion independent of $T$ at fixed density, the thermal energy and the first $2$ odd coefficients of the current are
\[
 \begin{split}
 U&= A\int e f_\beta(e)\,dM_0(e),\\
 \rho_n&=-\frac A3\int f_\beta'(e)\,dM_1(e),\\
 \chi_3&=-\frac A{30}\int f_\beta'''(e)\,dM_2(e),
 \end{split}
\]
where the primes indicate derivatives in energy. In particular
\[
 C_V=A k_B\int(\beta e)^2 f_\beta(e)(1+f_\beta(e))\,dM_0(e)
\]
for every positive temperature.
\end{prop}
\begin{proof}
The energy is $-\partial_\beta(\beta\Phi)$ at zero drift, giving the first formula. Differentiating with respect to temperature gives the last one. On the other hand
\[
 j_0=A\int_0^R p^3\,dp\int_{-1}^1 t f_\beta(E(p)-wpt)\frac{dt}2 .
\]
The linear and cubic terms involve the averages of $t^2$ and $t^4$, equal to $1/3$ and $1/5$. The factorial $3!$ supplies the remaining factor of $6$ in the denominator of $\chi_3$.

For justification, on compact drift intervals within $(-v_L,v_L)$ we have $E(p)-wpt\geq b p$ with $b>0$. Near zero the derivative $f_\beta^{(l)}(x)$ is $O(x^{-l-1})$. Each drift derivative supplies a factor $p$, leaving an integrable bound in the current. At infinity polynomial factors are absorbed by the exponential. The same argument applies to temperature derivatives on compact positive temperature intervals.
\end{proof}

The signs in these formulas are easy to remember. The Bose function is a sum of decreasing exponentials. Its odd derivatives are negative. In particular the ideal excitation model predicts a positive cubic coefficient at fixed temperature and density.

\begin{prop}
Define $D_j=\partial_w^{2j}\Phi(\beta,0)$ for $j\geq0$. Then
\[
 D_j=\frac{A}{2j+1}\sum_{r\geq1}(r\beta)^{2j-1}
 \int e^{-r\beta e}\,dM_j(e)
\]
for every $j$, including $D_0=\Phi(\beta,0)$, $D_1=\rho_n$ and $D_2=6\chi_3$.
\end{prop}
\begin{proof}
Expand the negative logarithm as $\sum_{r\geq1}\exp(-r\beta(E-wpt))/r$. After an even number of derivatives at zero the angular average is $1/(2j+1)$. The integration bound
\[
 \int e^{-se}\,dM_j(e)
 \leq\int_0^\infty p^{2j+2}e^{-s v_*p}\,dp
 =\frac{(2j+2)!}{(sv_*)^{2j+3}}
\]
gives a summable majorant proportional to $r^{-4}$. Alternatively the undifferentiated series converges locally uniformly for complex $w$ with $|Re(w)|<v_L$.
\end{proof}

There is an equilibrium interpretation of the fourth derivative. In a finite box omit the zero mode and let $\Pi$ be the component of the momentum of the excitations along the chosen axis. Relative to the ensemble at rest the statistical weights are multiplied by $\exp(\beta w\Pi)$. For a box of volume $V$ it follows by differentiation of the logarithm that
\[
 \rho_n=\frac{\beta}V\langle\Pi^2\rangle,\qquad
 6\chi_3=\frac{\beta^3}V
 \left(\langle\Pi^4\rangle-3\langle\Pi^2\rangle^2\right).
\]
These are the finite volume formulas. In the continuum limit the sums of the individual mode contributions become the integrals above. A fluctuation of the momentum of the entire vessel and liquid together would be a different observable.

\subsection*{2 limiting computations}

We can do all the integrals when $E(p)=cp$ on the half-line. Set $P_*=\pi^2/(90\hbar^3\beta^4c^3)$. Integration of the exponential series first in $p$ gives
\[
 \Phi(\beta,w)=\frac{2A\zeta(4)}{\beta^4}\int_{-1}^1
 \frac{dt}{2(c-wt)^3}=\frac{P_*}{(1-w^2/c^2)^2}.
\]
Consequently the values for one acoustic branch are
\[
 S=\frac{4P_*}T,\qquad C_V=\frac{12P_*}T,\qquad
 \rho_n=\frac{4P_*}{c^2},\qquad \chi_3=\frac{12P_*}{c^4}.
\]
For an admissible dispersion these are leading equivalents as $T\to0$. Indeed after the substitution $p=x/\beta$ we have $\beta E(x/\beta)\to cx$. The lower bound by $v_*x$ gives domination, with the logarithm in the entropy bounded near zero by a constant times $1+|\log x|$.

For a roton we must take some care with the word contribution. If the acoustic branch has a curvature correction, that correction can be larger than any exponentially small term at sufficiently low temperature. We therefore first restrict the momentum integral to a fixed small neighborhood of $p_r$.

\begin{prop}\label{roton}
Assume that $E$ is twice continuously differentiable near $p_r$ with $E''(p_r)=1/m_r>0$. For the contributions of this neighborhood put
\[
 B=A p_r^2\sqrt{2\pi m_r}\,e^{-\beta\Delta}.
\]
Then
\[
 \Phi_r\sim B\beta^{-3/2},\qquad
 \rho_{n,r}\sim \frac{p_r^2}3 B\beta^{1/2},\qquad
 \chi_{3,r}\sim\frac{p_r^4}{30}B\beta^{5/2}
\]
as $\beta\to\infty$, with $\Phi_r$ taken at zero drift.
\end{prop}
\begin{proof}
The terms $r\geq2$ in the exponential series are exponentially smaller than the first one on this neighborhood. For the latter put $p=p_r+x/\sqrt\beta$. The exponent after removing $\exp(-\beta\Delta)$ tends to $-x^2/(2m_r)$, and a Gaussian dominates the integrand if the neighborhood was chosen small enough. The powers of $p$ tend to the corresponding powers of $p_r$. Integrating the Gaussian gives the result.
\end{proof}

For example, after isolating these contributions one would have
\[
 \frac{3\rho_{n,r}}{\beta^2\Phi_r}\to p_r^2,\qquad
 \frac{\chi_{3,r}\Phi_r}{\rho_{n,r}^2}\to\frac3{10}.
\]
The last ratio is $3/4$ for the pure acoustic gas. This difference is one indication of the sensitivity of the cubic response to the distribution of momenta.

For comparison, in the dilute roton approximation of Andreev and Melnikovsky \cite{And} the angular average multiplies $\Phi_r$ by $\sinh x/x$, with $x=\beta p_r w$. Differentiation gives
\[
 \frac{j_{0,r}(w)}{\rho_{n,r}w}
 =\frac{3(x\cosh x-\sinh x)}{x^3}
 =1+\frac{x^2}{10}+O(x^4).
\]
This is the small velocity prediction associated with Khalatnikov in the experiments of Section 7. Its first correction agrees with $\chi_{3,r}/\rho_{n,r}\sim p_r^2\beta^2/10$ above.

\section{First and second sound}

Consider a uniform liquid at rest, of mass density $\rho$, pressure $P$ and temperature $T$. In this section $s=S/\rho$ denotes the entropy per unit mass, $c_v=C_V/\rho$ and $\mu$ is the chemical potential per unit mass. The linear equations of undamped two-fluid hydrodynamics are
\[
 \begin{split}
 \partial_t\delta\rho+div\,j&=0,\qquad
 \partial_t j+\nabla\delta P=0,\\
 \partial_t\delta(\rho s)+\rho s\,div\,v_n&=0,\qquad
 \partial_t v_s+\nabla\delta\mu=0 .
 \end{split}
\]
The first 3 are conservation of mass, momentum and entropy. The last equation describes the acceleration of the superfluid by a chemical potential gradient. We use $j=\rho v_s+\rho_n w$ with $w=v_n-v_s$, now a vector. To avoid a degeneracy we assume $0<\rho_n<\rho$, $c_v>0$ and positive isothermal compressibility.

Subtract $s$ times the first equation from the entropy equation. In the momentum equation use $d\mu=dP/\rho-s\,dT$. This gives
\[
 \partial_t\delta s=-\frac{\rho_s}\rho s\,div\,w,\qquad
 \rho_n\partial_t w=-\rho s\nabla\delta T .
\]
A further differentiation eliminates the velocities altogether. The result is a pair of wave equations
\[
 \partial_t^2\delta\rho=\nabla^2\delta P,\qquad
 \partial_t^2\delta s=\frac{\rho_s}{\rho_n}s^2\nabla^2\delta T .
\]
Although only $\delta P$ occurs on the right in the first equation and only $\delta T$ in the second, in general both variables depend on both $\rho$ and $s$.

\subsection*{The characteristic equation}

It is convenient to put
\[
 a_T=\left(\frac{\partial P}{\partial\rho}\right)_T,\qquad
 a_s=\left(\frac{\partial P}{\partial\rho}\right)_s,\qquad
 b=\frac{\rho_s}{\rho_n}\frac{T s^2}{c_v}.
\]
All 3 quantities have the dimensions of a squared velocity. We recall the standard formula, see for instance Hu, Yao and Liu \cite{Hu}, with the details needed for inversion.

\begin{prop}\label{quartic}
The squared speeds $u_1^2\geq u_2^2$ of the 2 longitudinal modes are the roots of
\[
 X^2-(a_s+b)X+a_T b=0 .
\]
They are real and positive for $s>0$ under the above hypotheses.
\end{prop}
\begin{proof}
For a plane wave with squared phase velocity $X$ the equations become
\[
 X\delta\rho=\delta P,\qquad
 X\delta s=\frac{\rho_s}{\rho_n}s^2\delta T .
\]
The trace of the matrix in $(\rho,s)$ is $a_s+b$ since $T_s|_\rho=T/c_v$. Its determinant is $\rho_s s^2/\rho_n$ times the Jacobian of $(P,T)$ with respect to $(\rho,s)$. Passing through $(\rho,T)$ gives precisely $a_T b$.

For the free energy per unit mass $f$ we have $df=-s\,dT+P\,d\rho/\rho^2$, hence $s_\rho|_T=-P_T|_\rho/\rho^2$. It follows that
\[
 a_s-a_T=\frac{T}{\rho^2c_v}\left(\frac{\partial P}{\partial T}\right)_\rho^2\geq0 .
\]
The discriminant is $(a_s-b)^2+4b(a_s-a_T)$. The sum and product of the roots are positive.
\end{proof}

If $P_T|_\rho=0$, the modes are decoupled. For $a_T>b$ the ordinary compression travels at $\sqrt{a_T}$ and the temperature wave travels at $\sqrt b$. This gives the approximation used in our numerical examples,
\[
 u_2^2\simeq\frac{\rho-\rho_n}{\rho_n}\frac{T S^2}{\rho C_V}.
\]
In practice the relevant question is how much the splitting of the roots is affected by the last term of the discriminant. Near a crossing of the uncoupled velocities even a small thermal expansion requires care.

We can see the size of the effect directly in the velocities. The product of the roots gives $u_1u_2=\sqrt{a_T b}$. Combining this with their sum we obtain
\[
 (u_1\pm u_2)^2=(\sqrt{a_T}\pm\sqrt b)^2+a_s-a_T .
\]
Thus at $b=a_T$ the separation is exactly $\sqrt{a_s-a_T}$. For example, if $a_s=1.01a_T$ at this point, the velocities differ by $0.1\sqrt{a_T}$.

\begin{center}
\begin{tikzpicture}[x=11cm,y=5cm,font=\small]
\draw[->] (.59,.57)--(1.47,.57) node[right] {$\sqrt{b/a_T}$};
\draw[->] (.59,.57)--(.59,1.47) node[above] {$u/\sqrt{a_T}$};
\foreach \a in {0.6,0.8,1,1.2,1.4}{
\draw (\a,.57)--(\a,.545) node[below] {\a};
\draw (.59,\a)--(.58,\a) node[left] {\a};}
\draw[black!55,dashed] (.60,1)--(1.4,1) (.60,.60)--(1.4,1.4);
\draw[blue!75!black,very thick,domain=.6:1.4,samples=81]
 plot (\x,{.5*(sqrt((1+\x)^2+.01)+sqrt((1-\x)^2+.01))});
\draw[teal!85!black,very thick,domain=.6:1.4,samples=81]
 plot (\x,{.5*(sqrt((1+\x)^2+.01)-sqrt((1-\x)^2+.01))});
\draw[orange!90!black,thick] (1,.951249)--(1,1.051249);
\foreach \a in {.951249,1.051249}{\fill[orange!90!black] (1,\a) circle (1.45pt);}
\node[blue!75!black] at (1.205,1.325) {$u_1/\sqrt{a_T}$};
\node[teal!85!black] at (1.26,.875) {$u_2/\sqrt{a_T}$};
\end{tikzpicture}
\end{center}

Here the dashed lines give the uncoupled velocities and the solid curves use $a_s/a_T=1.01$. This is an illustration of the characteristic equation. The horizontal axis is a ratio of speeds, and we have made no assumption that helium passes through the crossing.

\begin{prop}
Assume that the pressure at zero temperature satisfies $P_0'(\rho)=c^2>0$, where $c=E'(0)$. Suppose the thermal part of the free energy density and its first $2$ density derivatives are $O(T^4)$, with the mixed temperature and density derivative $O(T^3)$. Then
\[
 u_1\longrightarrow c,\qquad u_2\longrightarrow c/\sqrt3
\]
in the hydrodynamic equations as $T\downarrow0$.
\end{prop}
\begin{proof}
The phonon equivalents in Section 2 give $a_s-a_T=O(T^4)$ by the preceding calculation, and $a_T\to c^2$ by assumption. In the expression for $b$ substitute $S\sim4P_*/T$, $C_V\sim12P_*/T$, $\rho_n\sim4P_*/c^2$ and $\rho_s/\rho\to1$. We get $b\to c^2/3$. The 2 limiting roots are distinct.
\end{proof}

For the velocity $238.3$ m/s this gives about $137.6$ m/s for the limiting second sound. The value in the table at $0.6$ K is already much smaller. We will examine this point numerically without extrapolating a fit through the lambda transition.

\subsection*{An inverse use of the product}

There is an advantage to keeping both velocities. The product in Proposition \ref{quartic} uses the isothermal derivative, and the thermal expansion drops out of the formula.

\begin{prop}\label{acoustic}
At a fixed density, suppose $S,C_V,a_T$ and $u_1,u_2$ are known, with $S>0$. Then
\[
 \frac{\rho_n}{\rho}=
 \left(1+\frac{\rho C_V}{T S^2}\frac{u_1^2u_2^2}{a_T}\right)^{-1}
\]
at every temperature for which the two-fluid equations apply.
\end{prop}
\begin{proof}
The product of the roots gives $b=u_1^2u_2^2/a_T$. Substitute $\rho_s=\rho-\rho_n$ into the definition of $b$ and solve for $\rho_n/\rho$.
\end{proof}

The sum of the roots gives an independent check on the data. Eliminating $b$ between the sum and the product gives
\[
 a_s-a_T=\frac{(u_1^2-a_T)(a_T-u_2^2)}{a_T}.
\]
In particular $u_2^2\leq a_T\leq u_1^2$. If an isothermal compressibility and a pair of sound speeds fail this test at the same state of the liquid, no choice of the normal fraction will bring them into agreement with the equations.

We can also separate the errors in the 2 sound measurements from those in the thermodynamic data. Write $y=\rho_n/\rho$ and keep the latter data fixed. The formula for $y$ gives
\[
 dy=-2y(1-y)\left(\frac{du_1}{u_1}+\frac{du_2}{u_2}\right).
\]
Thus equal relative errors in the 2 velocities carry equal weight. For equal absolute errors the slower wave matters more. At $1$ K the ratio of the sensitivities is $u_1/u_2\simeq12.6$.

With vanishing residual entropy, $S(T)=\int_0^T C_V(t)\,dt/t$ at fixed density. Thus continuous calorimetric data, both sound speeds and an isothermal equation of state suffice to supply the normal density. If only a discrete set of values of $C_V$ is available this elementary integration requires additional information. We treat exact discrete data in Section~4.

The inverse use of sound in helium has a substantial history. Maynard \cite{May} used measurements of first, second and fourth sound over a large range of pressures and temperatures to determine thermodynamic properties of helium II. Fourth sound occurs in a geometry in which the motion of the normal component is impeded. The word fourth here refers to a type of wave. It has no connection with the fourth derivative of a statistical potential in Section 2.

\section{The inverse problem}

Let us fix the density and suppress it in the notation. We are given some functions of temperature and would like to know how much we can recover of $E$. There are 2 successive operations. First we must remove the Bose factors from the integrals of Section 2. We then have measures on the energy axis, and we must return to the momentum axis. Even perfect execution of the first operation need not solve the second problem.

\subsection*{A sequence of temperatures}

The arithmetic function $\mu$ in this section is the M\"obius function. Its value at $1$ is $1$, it vanishes on integers divisible by a square greater than $1$, and otherwise its value is $(-1)^l$ on a product of $l$ primes. In particular
\[
 \sum_{d\mid n}\mu(d)=
 \begin{cases}1&n=1,\\0&n>1.\end{cases}
\]
Using this identity to remove Bose factors is classical. See Chen \cite{Chen} and Ming et al.\ \cite{Ming} for the related inversion of the heat capacity. Our observations are taken at temperatures $T_0/n$, so that multiplication of the inverse temperature by any positive integer preserves the set of samples.

Define the Laplace integrals
\[
 H_0(s)=\int e^2\exp(-se)\,dM_0(e),\qquad
 H_j(s)=\int\exp(-se)\,dM_j(e)\quad(j\geq1).
\]
Here and below $e$ inside an integral is the energy variable. When the argument of a thermal observable is $\beta$, we evaluate it at $T=1/(k_B\beta)$.

\begin{thm}\label{mob}
For an admissible dispersion and $\beta>0$ we have
\[
 \begin{split}
 H_0(\beta)&=\frac1{A k_B\beta^2}
       \sum_{r\geq1}\frac{\mu(r)}r C_V(r\beta),\\
 H_j(\beta)&=\frac{2j+1}{A\beta^{2j-1}}
       \sum_{r\geq1}\mu(r) D_j(r\beta)\qquad(j\geq1).
 \end{split}
\]
Both series converge absolutely. For fixed $j$ the errors after $N$ terms are $O(\beta^{-5}N^{-3})$ for $H_0$ and $O(\beta^{-2j-3}N^{-3})$ for $H_j$.
\end{thm}
\begin{proof}
By Proposition \ref{responses} and the series of Section 2,
\[
 \frac{C_V(\beta)}{Ak_B\beta^2}=\sum_{l\geq1}l H_0(l\beta),\qquad
 \frac{(2j+1)D_j(\beta)}{A\beta^{2j-1}}=
 \sum_{l\geq1}l^{2j-1}H_j(l\beta).
\]
We have $H_j(s)=O(s^{-2j-3})$ for $j\geq1$. For $H_0$ use
$e^2\exp(-se)\leq C s^{-2}\exp(-se/2)$ and the corresponding bound for $dM_0$ to get $H_0(s)=O(s^{-5})$.

Both right hand sides are of the form $G(\beta)=\sum_l l^a H(l\beta)$ with $H(s)=O(s^{-a-4})$. Thus
\[
 \sum_{r\geq1}\mu(r) r^a G(r\beta)
 =\sum_{n\geq1} n^a H(n\beta)\sum_{r\mid n}\mu(r)=H(\beta).
\]
The absolute double sum is bounded by a constant times $\beta^{-a-4}\zeta(4)^2$. Restricting the first index to $r>N$ gives the stated estimates. Substitution of the 2 normalizations gives the formulas.
\end{proof}

It is instructive to follow a single term in this cancellation. Put $G(\beta)=C_V(\beta)/(A k_B\beta^2)$ and look for $H_0(6\beta)$ in the inverse sum. Only $4$ temperatures contribute. With $T=1/(k_B\beta)$ we have
\begin{center}
\begin{tabular}{c@{\qquad}c@{\qquad}r}
\toprule
Temperature&Term in the sum&Coefficient of $H_0(6\beta)$\\
\midrule
$T$&$G(\beta)$&$6$\\
$T/2$&$-2G(2\beta)$&$-6$\\
$T/3$&$-3G(3\beta)$&$-6$\\
$T/6$&$6G(6\beta)$&$6$\\
\bottomrule
\end{tabular}
\end{center}
Stopping at $T/3$ would have subtracted the same contribution twice. The last line adds it back once. This explains the appearance of products of distinct primes in a calculation about the heat capacity of a liquid.

There is no need to evaluate the functions at temperatures higher than $T_0$. To see why, put $\beta_0=1/(k_BT_0)$ and change the energy variable to $x=\exp(-\beta_0 e)$. The interval of values of $x$ is bounded even when the spectrum is unbounded.

\begin{thm}\label{haus}
For a fixed $T_0>0$ the data $C_V(T_0/n)$, $n\geq1$, determine $M_0$. For each $j\geq1$ the data $D_j(T_0/n)$ determine $M_j$. In both cases the recovery reduces to a Hausdorff moment problem on $[0,1]$.
\end{thm}
\begin{proof}
Let $\lambda_j$ be the image under $e\mapsto x$ of the finite measure
\[
 \exp(-\beta_0 e)b_j(e)\,dM_j(e),\qquad b_0(e)=e^2,\qquad b_j(e)=1\quad(j\geq1).
\]
Then the previous theorem gives all the numbers
\[
 \int_0^1 x^l\,d\lambda_j(x)=H_j((l+1)\beta_0),\qquad l\geq0 .
\]
Polynomials are dense in the continuous functions on $[0,1]$. Consequently these numbers determine the finite measure. We undo the change of variable and divide by the strictly positive weight on each compact subinterval of $(0,\infty)$. There is no atom at zero energy. Exhaustion therefore recovers $dM_j$ and hence $M_j$.
\end{proof}

This proof also gives a procedure. For a continuous test function $g$ on $[0,1]$, replace it by the polynomial
\[
 B_Ng(x)=\sum_{l=0}^N g(l/N)\binom{N}{l}x^l(1-x)^{N-l}.
\]
The integrals of these polynomials are finite sums of the known numbers. They converge to $\int g\,d\lambda_j$. Continuous ramps at the ends of an interval give its mass in the limit, because our measures have no atoms. For $j=0$ we first work away from zero energy before dividing out the weight. Large cancellations in the monomial expansion of $B_Ng$ are one obstacle to using the formula numerically.

In particular, exact samples of the heat capacity on the indicated sequence determine all of $M_0$. This recovers the entropy by the Bose integral, even if the integration in temperature after Proposition \ref{acoustic} is unavailable. With $a_T$ known at the samples, the 2 sound speeds can therefore replace the normal density in the preceding theorem, subject to the hydrodynamic assumption at each sample.

\subsection*{What a calorimeter can distinguish}

When $E$ is strictly increasing on its whole domain, $M_0(e)=p(e)^3/3$ up to the final energy, where $p(e)$ is the inverse function. For a curve with 2 turns the very same statement holds below $\Delta$. It leads to a small surprise.

\begin{prop}\label{analytic}
If $E$ is admissible and real analytic on the connected open momentum interval, the heat capacities at $T_0/n$ alone determine $E$ within this class, for a prescribed domain.
\end{prop}
\begin{proof}
For 2 candidate curves take energies strictly between zero and the smaller of the 2 roton energies. The common $M_0$ determines the common inverse there. Thus the curves agree on a nonempty open momentum interval. The identity principle and continuity at the endpoints finish the proof.
\end{proof}

In the smooth case the argument stops at the last sentence. We will construct smooth changes supported away from the turns. Before doing so it is worth seeing what survives even in the smooth case.

\begin{prop}\label{folds}
Suppose that $E$ is smooth, its only stationary points in the interior are the $2$ indicated turns, and both are nondegenerate. In the interior of the energy range the $2$ singularities of $M_0'$ locate $\Delta$ and $\Lambda$. At either turn of momentum $p_*$ and energy $e_*$ we have
\[
 \lim_{h\downarrow0}\frac{|M_j(e_*\pm h)-M_j(e_*)|}{\sqrt h}
 =2p_*^{2j+2}\sqrt{\frac{2}{|E''(p_*)|}},
\]
with $+$ at the minimum and $-$ at the maximum. In particular $M_0$ and $M_1$ determine both turning momenta and both curvatures.
\end{prop}
\begin{proof}
The 2 local solutions at a turn are $p_*\pm\sqrt{2h/|E''(p_*)|}+O(h)$ by Taylor expansion and inversion. The interval between them is either added or removed. Its weighted length gives the stated coefficient. The remaining endpoint moves by $O(h)$, and away from the turns all inverse functions are smooth. The quotient of the coefficients for $j=1$ and $j=0$ is $p_*^2$. The first coefficient then gives the curvature.
\end{proof}

Thus one can locate the roton minimum without yet knowing the descending branch. The singularity at the turn helps the inverse problem in this respect. At an ordinary energy between the turns the situation is different.

\section{Moments and reconstruction}

We forget about temperature for a while, and fix one energy. We have to find a set
\[
 A=[0,p_1]\cup[p_2,p_3],\qquad 0\leq p_1\leq p_2\leq p_3\leq R,
\]
from the numbers $M_j(A)=\int_A p^{2j+2}dp$. Sets which differ by finitely many endpoints are identified. We begin with $R<\infty$.

The fact that alternating intervals are well suited to moment problems is classical. In the notation of Cerf and Mariconda \cite{CM}, the vector measure has density $(1,t,t^2)$ with respect to $\sqrt t\,dt/2$, where $t=p^2$. The determinant condition in their representation theorem is a Vandermonde determinant. For the finite Markov problem with consecutive powers of endpoints see Gosse and Runborg \cite{GR}. In the present coordinates the powers of the radii are $3,5,7$. We give the inverse explicitly in terms of 2 scalar monotone equations.

\subsection*{Fixing the volume}

Use the volume coordinate $x=p^3/3$ and put
\[
 L=\frac{R^3}3,\qquad f(x)=(3x)^{2/3},\qquad
 F_j(x)=\int_0^x f(t)^jdt=\frac{(3x)^{(2j+3)/3}}{2j+3}.
\]
Thus $F_0(x)=x$. Write $m=M_0(A)$, $y=M_1(A)$, $z=M_2(A)$. The letter $m$ in this section denotes a radial volume. In the new coordinate there is a simple description of every candidate of volume $m$,
\[
 [0,u]\cup[u+h,m+h],\qquad
 0\leq u\leq m,\quad 0\leq h\leq H=L-m .
\]
Here $u$ is the volume of the inner ball and $h$ the volume of the empty interval. The 2 remaining equations are $Y(u,h)=y$ and $Z(u,h)=z$, with
\[
 \begin{split}
 Y(u,h)&=F_1(u)+F_1(m+h)-F_1(u+h),\\
 Z(u,h)&=F_2(u)+F_2(m+h)-F_2(u+h).
 \end{split}
\]

\begin{lem}\label{fiber}
Suppose $0<m<L$ and
\[
 F_1(m)<y<F_1(L)-F_1(L-m).
\]
There is a unique $u_*\in(0,m)$ with $Y(u_*,H)=y$. All solutions of the first equation are $(u,h(u))$ for $0\leq u\leq u_*$, with $h(u)>0$ strictly increasing. Along this curve
\[
 \frac{d}{du}Z(u,h(u))=(f(u+h)-f(u))(f(m+h)-f(u))>0 .
\]
The derivative at either endpoint is understood on the available side.
\end{lem}
\begin{proof}
Put $a=f(u)$, $b=f(u+h)$ and $d=f(m+h)$. We have
\[
 Y_u=a-b,\qquad Y_h=d-b,\qquad Z_u=a^2-b^2,\qquad Z_h=d^2-b^2 .
\]
The function $Y(u,H)$ decreases strictly between the stated bounds, while $Y(u,0)=F_1(m)$. For $u<m$ the derivative $Y_h$ is positive. These facts give the unique solution $h(u)$ and its domain. Differentiation gives
\[
 h'(u)=\frac{b-a}{d-b},\qquad
 Z_u+Z_hh'=(a-b)(a+b)+(d+b)(b-a)=(b-a)(d-a).
\]
All signs are strict under the hypotheses.
\end{proof}

This calculation also describes exactly the missing information when only $M_0,M_1$ are available. The inner volume can be varied over a whole interval and the remaining moment changes strictly with it.

\begin{thm}\label{image}
With $m,y$ as in Lemma \ref{fiber}, let $h_0$ be the solution of $Y(0,h_0)=y$. The admissible third coordinates are exactly
\[
 F_2(m+h_0)-F_2(h_0)\leq z\leq F_2(u_*)+F_2(L)-F_2(u_*+H).
\]
Every such triple determines a unique set of the prescribed form, up to null sets. In the strict interior both a ball and a shell of positive thickness occur, separated by a gap, and $p_3<R$.
\end{thm}
\begin{proof}
The bounds are $Z$ at the 2 ends of the interval of Lemma \ref{fiber}. By strict increase and continuity there is exactly one $u$ giving $z$, and the 3 radii are
\[
 p_1=(3u)^{1/3},\qquad p_2=(3(u+h))^{1/3},\qquad
 p_3=(3(m+h))^{1/3}.
\]
The strict inequalities follow from $0<u<u_*<m$ and $0<h<H$.
\end{proof}

If $m=0$ or $L$ the answer is the empty or the full interval. For fixed $m$, the smallest $y$ forces the initial interval of volume $m$, and the largest $y$ forces the terminal interval of that volume. This follows by moving all the mass as far left or as far right as possible, since $f$ is strictly increasing. In particular a ball can be recognized by the single equality $y=F_1(m)$. A disappearing shell has no uniquely located center at its disappearance.

When $R=\infty$ the result holds with no upper bound on $z$ for $y>F_1(m)$. Indeed for $u<m$ the first moment increases to infinity with $h$. On the shell the Cauchy-Schwarz inequality gives
\[
 Z(u,h(u))\geq\frac{(y-F_1(u))^2}{m-u}\longrightarrow\infty
 \qquad(u\uparrow m).
\]
In either case there is a bisection in $u$, and at each value of $u$ a bisection in $h$. One can find an upper bracket on the half-line by doubling.

\subsection*{An example}

Consider the 3 wave numbers obtained in Section 7 from a horizontal line at $0.9$ meV by linear interpolation. We use $k$ in inverse Angstroms as the momentum coordinate in this example. With the cutoff $R=2.4$ we get $m=1.72801266$ and $y=6.12877002$. Keeping just these 2 values, we obtain the following possibilities.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|r|r|r|r|r|}
\hline
$u$&$k_1$&$k_2$&$k_3$&$z$\\ \hline
$0$&$0$&1.60624&2.10506&22.22645\\
0.06366&0.57587&1.66281&2.12463&22.89961\\
0.25000&0.90856&1.81771&2.18557&24.73630\\
0.50000&1.14471&2.02232&2.28656&27.28982\\
0.70905&1.28607&2.20817&2.40000&29.78170\\ \hline
\end{tabular}
\end{center}
The change in the first wave number is considerable. The 2 outer ones have to move in a coordinated way to compensate for it. Here is the full interval of alternatives, with the point selected by the third moment marked in red.

\begin{center}
\begin{tikzpicture}[x=13cm,y=.46cm,font=\small]
\draw[->] (0,22)--(.76,22) node[right] {$u$};
\draw[->] (0,22)--(0,30.65) node[above] {$z$};
\foreach \x in {.1,.2,.3,.4,.5,.6,.7}{\draw (\x,22)--(\x,21.88) node[below] {$\x$};}
\foreach \y in {22,24,26,28,30}{\draw (0,\y)--(-.005,\y) node[left] {$\y$};}
\draw[thick,teal!85!black] plot coordinates {(0.000000,22.226448) (0.007090,22.305648) (0.014181,22.383013) (0.021271,22.459191) (0.028362,22.534446) (0.035452,22.608940) (0.042543,22.682786) (0.049633,22.756071) (0.056724,22.828862) (0.063814,22.901217) (0.070905,22.973181) (0.077995,23.044797) (0.085086,23.116099) (0.092176,23.187120) (0.099266,23.257887) (0.106357,23.328426) (0.113447,23.398761) (0.120538,23.468913) (0.127628,23.538902) (0.134719,23.608746) (0.141809,23.678463) (0.148900,23.748069) (0.155990,23.817579) (0.163081,23.887008) (0.170171,23.956370) (0.177261,24.025677) (0.184352,24.094943) (0.191442,24.164180) (0.198533,24.233398) (0.205623,24.302611) (0.212714,24.371828) (0.219804,24.441059) (0.226895,24.510317) (0.233985,24.579610) (0.241076,24.648948) (0.248166,24.718341) (0.255257,24.787798) (0.262347,24.857329) (0.269437,24.926943) (0.276528,24.996648) (0.283618,25.066454) (0.290709,25.136369) (0.297799,25.206403) (0.304890,25.276563) (0.311980,25.346859) (0.319071,25.417298) (0.326161,25.487889) (0.333252,25.558641) (0.340342,25.629562) (0.347432,25.700661) (0.354523,25.771945) (0.361613,25.843424) (0.368704,25.915106) (0.375794,25.986999) (0.382885,26.059111) (0.389975,26.131451) (0.397066,26.204029) (0.404156,26.276851) (0.411247,26.349928) (0.418337,26.423267) (0.425428,26.496878) (0.432518,26.570769) (0.439608,26.644950) (0.446699,26.719429) (0.453789,26.794216) (0.460880,26.869320) (0.467970,26.944750) (0.475061,27.020516) (0.482151,27.096627) (0.489242,27.173094) (0.496332,27.249926) (0.503423,27.327132) (0.510513,27.404725) (0.517603,27.482713) (0.524694,27.561107) (0.531784,27.639919) (0.538875,27.719158) (0.545965,27.798836) (0.553056,27.878965) (0.560146,27.959555) (0.567237,28.040619) (0.574327,28.122168) (0.581418,28.204215) (0.588508,28.286772) (0.595599,28.369852) (0.602689,28.453467) (0.609779,28.537631) (0.616870,28.622358) (0.623960,28.707661) (0.631051,28.793554) (0.638141,28.880051) (0.645232,28.967168) (0.652322,29.054920) (0.659413,29.143321) (0.666503,29.232388) (0.673594,29.322136) (0.680684,29.412583) (0.687774,29.503746) (0.694865,29.595641) (0.701955,29.688287) (0.709046,29.781701)
};
\draw[red!80!black,dashed] (0,22.89961)--(.063656,22.89961)--(.063656,22);
\fill[red!80!black] (.063656,22.89961) circle (2pt);
\node[right] at (.084,22.7) {$z=22.89961$};
\end{tikzpicture}
\end{center}

\subsection*{A test with one more moment}

Suppose the real sublevel has a more complicated structure. Could its first 3 moments still look like those of a ball and a shell? There is a rather complete answer to this question. This is a weighted version of Markov's $L$-problem, treated in the theory of moments of Krein and Nudelman \cite{KN}. The next proposition is the canonical interval representation and its extremal property in our coordinates. We give a proof using the 2 monotone equations above. We allow a measurable occupation $0\leq g(p)\leq1$ and define $M_j(g)$ by replacing the indicator of the set by $g$.

\begin{prop}\label{canonical}
On a bounded interval every such $g$ has a representative $A$ of the above form with the same $M_0,M_1,M_2$. For this representative
\[
 M_3(g)\geq M_3(A)
\]
with equality only when $g$ is the indicator of $A$ almost everywhere.
\end{prop}
\begin{proof}
For fixed volume the bounds on $y$ follow by comparison with the initial and terminal intervals. For example subtract the value of $f$ at the endpoint of the initial interval before integrating the difference of the occupations. Both sides of the endpoint give the same sign. The extremal cases follow at once.

For an intermediate $y$ the lower candidate in Theorem \ref{image} is a shell. Write $\alpha,\beta$ for the squared radii of this shell. With $t=p^2$ the polynomial $(t-\alpha)(t-\beta)$ is negative in the shell and positive outside. Multiplication by $g-1_{\rm shell}$ gives a function with values greater than or equal to zero. Integrating with $p^2dp$ cancels the 2 lower moments and proves the lower bound on $z$. For the upper candidate the occupied set is outside the gap, and the same polynomial formed with the ends of the gap gives the opposite inequality. Theorem \ref{image} gives $A$.

Finally take $P(t)=\prod_{i=1}^3(t-p_i^2)$ for this $A$. Its sign is negative on the occupied intervals and positive on their complement, away from its roots. Therefore
\[
 M_3(g)-M_3(A)=\int_0^R |P(p^2)|\,|g(p)-1_A(p)|\,p^2dp.
\]
Repeated roots cause no problem, and the last integral vanishes only in the stated case.
\end{proof}

Thus at a single energy 3 moments will reconstruct a candidate even if there are additional turns. The fifth-order term of the relative current would give access to $M_3$ by Theorem \ref{haus}. We will make this test quantitative in Section 6.

\subsection*{Following the endpoints}

The first question is whether the sets reconstructed at different energies are compatible. A spectrum gives an increasing family of sublevels, whereas solving a separate moment problem for every $e$ makes no use of this order.

Write $t_i=p_i^2$ and let $\sigma_1=1,\sigma_2=-1,\sigma_3=1$. At an energy with 3 distinct positive radii the differential of the moment map is
\[
 \begin{pmatrix}dM_0\\dM_1\\dM_2\end{pmatrix}
 =
 \begin{pmatrix}1&1&1\\t_1&t_2&t_3\\t_1^2&t_2^2&t_3^2\end{pmatrix}
 \begin{pmatrix}p_1^2\,dp_1\\-p_2^2\,dp_2\\p_3^2\,dp_3\end{pmatrix}.
\]
Its determinant in the coordinates $p_i$ is $-p_1^2p_2^2p_3^2\prod_{i<j}(t_j-t_i)$. Thus the local inverse is smooth in the strict interior. There is also a sign test for the derivatives.

\begin{prop}\label{nested}
On an open energy interval let the $3$ moment functions be continuously differentiable and strictly interior in Theorem \ref{image}. The reconstructed sublevels are nested if and only if
\[
 \frac{M_2'-(t_j+t_k)M_1'+t_jt_kM_0'}{(t_i-t_j)(t_i-t_k)}\geq0
\]
for each $i$, with $\{i,j,k\}=\{1,2,3\}$. Strict inequalities give regular inverse branches.
\end{prop}
\begin{proof}
Apply the quadratic Lagrange polynomial which is $1$ at $t_i$ and $0$ at the other nodes to the preceding matrix identity. The quotient is $\sigma_i p_i^2p_i'$. Locally the 2 occupied intervals are separated, so inclusion requires $p_1,p_3$ to increase weakly and $p_2$ to decrease weakly. These conditions also suffice on the whole interval.
\end{proof}

For the reconstruction of a known admissible curve the compatibility holds automatically. A useful way to finish the inversion without conventions about singletons is the following.

\begin{thm}\label{recovery}
On a prescribed momentum domain an admissible dispersion is uniquely determined by $C_V,\rho_n,\chi_3$ at the temperatures $T_0/n$, $n\geq1$. On every regular range with $3$ solutions the inverse is obtained by the $2$ scalar equations above after recovering the measures of Section 4.
\end{thm}
\begin{proof}
Theorem \ref{haus} gives $M_0,M_1,M_2$ at every energy since $D_2=6\chi_3$. Theorem \ref{image} and the boundary cases following it give the sublevels up to radial null sets. This also applies at a turn, where an isolated point could be lost.

For 2 candidate curves, use all positive rational energies simultaneously. Off a single null set the indicators of their sublevels agree at every such energy. Rational numbers separate distinct real numbers, so the curves agree there. Continuity gives equality everywhere. This proves the first assertion of Theorem \ref{introB}.
\end{proof}

The proof works as well with the acoustic replacement of $\rho_n$ following Theorem \ref{haus}. The extra input $a_T$ is essential for that formula. The 2 sound velocities without thermodynamic information do not give the entries of the hydrodynamic matrix separately.

\subsection*{Which moments do we need?}

The calculation with consecutive moments has the advantage of giving a simple algorithm. For uniqueness alone there is considerable freedom in choosing the powers.

\begin{prop}\label{anypowers}
Let $N=2q+1$ and let $X,Y$ each consist of an initial interval followed by at most $q$ bounded intervals. For any integers $0\leq j_1<\ldots<j_N$, the equalities
\[
 M_{j_l}(X)=M_{j_l}(Y),\qquad 1\leq l\leq N
\]
imply equality of $X,Y$ up to a null set.
\end{prop}
\begin{proof}
Ignore the zero intervals of $g=1_X-1_Y$. There are at most $N-1$ changes of sign, since one endpoint starts the disagreement, each reversal uses an endpoint of each set, and one endpoint ends the disagreement. We count endpoints at zero if necessary.

If there are $d$ changes, choose a positive value of $t=p^2$ between each successive pair of opposite signs, allowing a common boundary. Take a nonzero combination of $t^{j_1},\ldots,t^{j_{d+1}}$ vanishing at these $d$ points. A combination of $d+1$ distinct powers has at most $d$ positive zeros counted with multiplicity. Indeed divide by the lowest power, differentiate and apply Rolle's theorem inductively. Thus all the chosen roots are simple and there are no others. Up to sign this polynomial $Q$ agrees in sign with $g$ wherever $g$ is nonzero, apart from endpoints. The integral of $Q(p^2)g(p)p^2$ vanishes by hypothesis, giving the result.
\end{proof}

In particular the first 3 odd coefficients of the current at $T_0/n$ suffice by Theorem \ref{haus}, since they yield $M_1,M_2,M_3$. The same proof by rational levels as in Theorem \ref{recovery} gives the dispersion. A calorimeter is unnecessary in this version. We have used here the Chebyshev property of distinct powers on the positive half-line.

\subsection*{The invisible changes of a curve}

How can we vary a whole curve while keeping the sublevels nested? We use the third moment as a coordinate.

\begin{thm}\label{freedom}
Let $E$ be a smooth admissible dispersion. Choose a compact interval $I$ of positive length between the turning energies on which all $3$ inverse branches are regular. For every smooth function $b$ supported in the interior of $I$, sufficiently small in $C^1$, there exists a smooth admissible dispersion $\widetilde E$ such that
\[
 \widetilde M_0=M_0,\qquad \widetilde M_1=M_1,\qquad
 \widetilde M_2=M_2+b .
\]
It agrees with $E$ off the $3$ momentum intervals lying above $I$.
\end{thm}
\begin{proof}
The ordered triples of endpoints over $I$ form a compact subset of the strict interior. In the unbounded case we can use a large fixed cutoff for these levels. The smooth inverse of the moment map exists on a neighborhood of the compact image, by the determinant formula and uniqueness.

Apply this inverse to $(M_0,M_1,M_2+b)$. The resulting branches are close in $C^1$ to the initial ones. All $3$ strict derivative signs persist, since the original derivatives are separated from zero on $I$. Near the ends of $I$ the new and old branches agree. We invert each perturbed branch on its momentum interval and leave the rest of the curve alone. This gives a smooth function. Its sublevels have precisely the prescribed moments, including those outside $I$. The positive linear lower bound persists by compactness away from the origin.
\end{proof}

Here is a concrete starting curve if desired. Use dimensionless coordinates and take
\[
 E(p)=\frac{p^3}3-\frac{3p^2}2+2p,\qquad p\geq0 .
\]
Its derivative is $(p-1)(p-2)$, its local maximum at $1$ has height $5/6$, and its local minimum at $2$ has height $2/3$. The quotient $E(p)/p$ has positive minimum $5/16$ at $9/4$. We can use any closed interval strictly between $2/3$ and $5/6$ in the theorem. The starting curve is analytic, whereas the nonzero compactly supported changes take us out of that class.

\begin{cor}\label{invisible}
There are infinitely many smooth dispersion families with the same equilibrium free energy, normal density and both sound velocities throughout a common range of temperatures and densities. This holds even when the acoustic slope is required to agree with the ground state sound velocity.
\end{cor}
\begin{proof}
Start with a smooth family in $\rho$ and a small closed density interval on which the choice of $I$ works uniformly. The construction in Theorem \ref{freedom} is smooth in $\rho$, and the perturbation may be multiplied by a smooth cutoff in density. The common $M_0$ yields the same $\Phi(\beta,0;\rho)$ as a function of both variables. Use the same $F_0$, so that all derivatives entering $a_s,a_T,s,c_v$ agree. The common $M_1$ gives the same $\rho_n$. Apply Proposition \ref{quartic} wherever its hypotheses hold.

For explicit existence one can take the preceding polynomial independent of density and $F_0(\rho)=c^2\rho\log(\rho/\rho_*)$ with $c=2$ and $\rho_*>0$. Then $\rho F_0''=c^2$ and $\rho_n<\rho$ on a common low temperature range bounded away from vacuum. The construction leaves the slope unchanged. This proves Theorem \ref{introA}.
\end{proof}

The freedom in this argument is a freedom of the excitation model. We have no assertion that each of the perturbed curves can be produced by changing a microscopic pair potential. Such a restriction could be important in applying the result to a specified liquid.

\section{Stability of reconstruction}

If the 3 positive momenta stay in a compact interval and a fixed distance apart and away from zero, the determinant in Section 5 gives local Lipschitz stability. Close to a turn this reasoning breaks down. There is also a problem with the formulation. At the instant a new shell is born its thickness is zero. Its location cannot be found from the moments at this one energy.

We will use
\[
 D(A,B)=\int_{A\mathbin{\triangle} B}p^2\,dp
\]
on a fixed interval $[0,R]$ with $R<\infty$. This quantity measures the volume put in the wrong place, up to the factor $4\pi$. All radii are expressed in one fixed unit. It is convenient to consider an arbitrary odd number $N$ of endpoints, including the case $N=3$ of helium.

\subsection*{A polynomial estimate}

A set with $N=2q+1$ endpoints will mean
\[
 [0,p_1]\cup[p_2,p_3]\cup\ldots\cup[p_{2q},p_{2q+1}]
\]
with weakly increasing endpoints. Write $t=p^2$ and $\omega(t)=\sqrt t/2$. The measure $p^2dp$ becomes $\omega(t)dt$. We need the classical theorem of Korkine and Zolotareff \cite{KZ} on polynomials of least integral norm. We include the proof to keep track of the optimal constant.

\begin{lem}\label{cheb}
Among monic real polynomials $P$ of degree $d$ on $[0,1]$ one has
\[
 \min\int_0^1 |P(x)|\,dx=4^{-d}.
\]
A minimizing polynomial is $4^{-d}U_d(2x-1)$, where $U_d$ is the Chebyshev polynomial of the second kind.
\end{lem}
\begin{proof}
Put $2x-1=\cos\theta$. The identity
\[
 U_d(\cos\theta)=\frac{\sin((d+1)\theta)}{\sin\theta}
\]
gives the claimed leading coefficient by the recurrence for the sine. Direct integration gives $\int_0^1|U_d(2x-1)|dx=1$. The sign of this polynomial is orthogonal to all polynomials of degree less than $d$. Indeed after substitution the functions to be tested against the sign of $\sin((d+1)\theta)$ are linear combinations of $\sin(l\theta)$ for $1\leq l\leq d$. Their integrals vanish by odd extension to $[-\pi,\pi]$ and the period $2\pi/(d+1)$ of the sign. Integrating an arbitrary monic polynomial against this same sign gives $4^{-d}$, proving minimality.
\end{proof}

The following way of using the classical extremal polynomial allows an arbitrary common part of the 2 sets. Think of removing this common part and closing up all the empty intervals.

\begin{lem}\label{compress}
Suppose $\nu$ on $[0,R^2]$ has density between $0$ and $R/2$ and mass $D$. For any $r_1,\ldots,r_d$ in this interval,
\[
 \int\prod_{i=1}^d|t-r_i|\,d\nu(t)\geq\frac{D^{d+1}}{(2R)^d}.
\]
The bound holds also for repeated roots.
\end{lem}
\begin{proof}
The distribution function $H(t)=\nu([0,t])$ has Lipschitz constant at most $R/2$. It carries $\nu$ to Lebesgue measure on $[0,D]$, as follows by taking the last point of each level of $H$. Thus
\[
 \int\prod_i|t-r_i|\,d\nu(t)
 \geq(2/R)^d\int_0^D\prod_i|x-H(r_i)|\,dx .
\]
Rescaling Lemma \ref{cheb} gives the assertion, including the trivial case $D=0$.
\end{proof}

\subsection*{A sharp inequality}

We use $\delta_j=M_j(A)-M_j(B)$, with the convention that a set with fewer endpoints can be completed by repeated endpoints.

\begin{thm}\label{sharp}
For sets $A,B$ with $N$ endpoints as above, put $d=N-1$. Then
\[
 D(A,B)^N\leq [2R(1+R^2)]^d\max_{0\leq j\leq d}|\delta_j|.
\]
If $\delta_j=0$ for $0\leq j<d$, we have the stronger estimate
\[
 D(A,B)^N\leq(2R)^d|\delta_d|.
\]
Both constants are optimal for each odd $N$, even if the endpoints within each set must be distinct.
\end{thm}
\begin{proof}
Consider $1_A-1_B$ in the variable $t$ and ignore intervals on which it is zero. It has at most $d$ changes of sign. In fact to go from a positive value to a negative one or conversely requires a boundary of each set. One further boundary is used to start the difference and another to finish it, counting endpoints at $0$ or $R$ if necessary. There are $2N$ boundaries in total.

Choose one root between successive opposite signs and pad the list to length $d$ with zeros. Up to an overall sign the monic polynomial $P(t)$ with these roots has the sign of the difference on its support. Apply Lemma \ref{compress} to the measure with density
\[
 |1_A(\sqrt t)-1_B(\sqrt t)|\,\omega(t).
\]
Writing $P(t)=\sum_{j=0}^d c_j t^j$ we obtain
\[
 \frac{D^N}{(2R)^d}\leq\left|\sum_j c_j\delta_j\right|
 \leq\prod_i(1+r_i)\max_j|\delta_j| .
\]
The upper bound follows from $r_i\leq R^2$. If the lower moments agree, only the leading coefficient contributes. This proves both inequalities.

We prove sharpness. The case $N=1$ is immediate. Write $T=R^2$, and on $[T-a,T]$ put $t=T-a+ax$ with $0\leq x\leq1$. We will arrange $d$ sign changes on this short interval. Start with the roots of $U_d(2x-1)$, and move them slightly to $\alpha_i(a)$ so that
\[
 \int_0^1 \sigma_a(x)x^j W(t)\,dx=0\qquad(0\leq j<d),\qquad
 \sigma_a(x)=sign\prod_i(x-\alpha_i(a)).
\]
For the first inequality take $W(t)=(1+t)\omega(t)$, and for the second take $W(t)=\omega(t)$. At $a=0$ the equations hold by Lemma \ref{cheb}. As functions of the ordered switch points their left sides are smooth, being sums of integrals with variable endpoints. The derivative in the $i$-th point has entries $\pm2 W(T)\alpha_i(0)^j$ with one sign throughout the column. This is an invertible Vandermonde matrix up to column factors. The implicit function theorem supplies the desired points for small positive $a$.

Both sets occupy the whole interval below $T-a$. In the short interval give each piece to $A$ when the sign is positive and to $B$ when it is negative. The difference is $\sigma_a$. Since $d$ is even, one set has the $d$ switches and the final endpoint $T$, and the other the initial endpoint $T-a$ and the $d$ switches. Taking square roots gives legal sets in the momentum coordinate.

Put $r_i=T-a+a\alpha_i(a)$ and $P(t)=\prod_i(t-r_i)$. Then
\[
 D\sim a\omega(T),\qquad
 \int_{T-a}^T|P(t)|\omega(t)\,dt\sim a^N\omega(T)4^{-d}
\]
by continuity and Lemma \ref{cheb}. With the first weight the orthogonality conditions say $\delta_j+\delta_{j+1}=0$ for $j<d$, because $t$ is affine in $x$. Thus the last integral equals $|\delta_0|\prod_i(1+r_i)$. With the second weight it equals $|\delta_d|$, the earlier moments being equal. Since $\omega(T)=R/2$, the ratios tend to the 2 claimed constants.
\end{proof}

In particular this proves Theorem \ref{introC}. The exponent $1/N$ cannot be increased in either estimate, since the discrepancies tend to zero in the sharpness examples. For $N=3$ the 2 switches in the limiting picture on the short interval are $1/4$ and $3/4$.
\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.66cm,font=\small]
\draw[gray] (-2.4,0)--(8,0) (-2.4,1)--(8,1);
\draw[blue!75!black,line width=3pt] (-2.4,1)--(2,1) (6,1)--(8,1);
\draw[red!75!black,line width=3pt] (-2.4,0)--(0,0) (2,0)--(6,0);
\foreach \x/\q in {0/0,2/{1/4},6/{3/4},8/1}{\draw[gray,dashed] (\x,1.42)--(\x,-.4) node[below,black] {$\q$};}
\node[left] at (-2.4,1) {$A$};\node[left] at (-2.4,0) {$B$};
\node at (1,1.67) {$+$};\node at (4,1.67) {$-$};\node at (7,1.67) {$+$};
\end{tikzpicture}
\end{center}

On the unit interval the positive and negative parts have the same length and the same center of mass. This explains the cancellation against $1$ and $x$.

The short interval must be placed near $R^2$ to approach both factors $R/2$ and $1+R^2$ in the first estimate. For instance the construction with $N=3$, $R=1$ and $a=0.01$ gives a ratio of about $0.990$ of the left side to the right side, as checked by \texttt{inverse.py}.

We have 2 consequences of the estimate. First, for the representative of Proposition \ref{canonical} the last integral in its proof and Lemma \ref{compress} with $d=3$ give
\[
 \left(\int_0^R |g-1_A|p^2dp\right)^4\leq 8R^3(M_3(g)-M_3(A)).
\]
The excess of the fourth moment gives a quantitative check on the reconstructed set, even if the true occupation has many intervals.

Second, an estimate for the actual dispersion follows by integrating in energy. For $I=[l,h]$ write $[E]_I=\max(l,\min(E,h))$ and $\delta(e)=\max_{j\leq2}|M_j(e)-\widetilde M_j(e)|$. By Fubini and H\"older we have
\[
 \begin{split}
 \int_0^R |[E]_I-[\widetilde E]_I|p^2dp
 &=\int_I D(A_e,\widetilde A_e)\,de\\
 &\leq[2R(1+R^2)|I|]^{2/3}\left(\int_I\delta(e)\,de\right)^{1/3}.
 \end{split}
\]
Indeed at fixed $p$ the indicators differ for just the levels between the 2 energies. The clipping restricts these levels to $I$. If both spectra are unbounded, take $R$ large enough to contain their sublevels up to $h$.

\subsection*{Returning to the temperature data}

The previous estimates start with moment errors. Even a very small error in the original thermal data can have a much larger effect on the moments. There is a direct proof in our model which keeps 2 entire response functions unchanged.

\begin{thm}\label{ill}
Let $I$ be as in Theorem \ref{freedom}, and let $J$ be a compact interval of positive temperatures. With $C_V$ and $\rho_n$ fixed, no estimate
\[
 \|\widetilde M_2-M_2\|_{\infty,I}
 \leq C\|\widetilde\chi_3-\chi_3\|_{\infty,J}^{\alpha}
\]
with $\alpha>0$ holds in any $C^r$ neighborhood of the given dispersion for finite $r\geq1$. Moreover any finite list of exact values of $\chi_3$ leaves infinitely many possible smooth curves.
\end{thm}
\begin{proof}
For the change $b$ of Theorem \ref{freedom}, integration by parts gives exactly
\[
 \widetilde\chi_3(T)-\chi_3(T)=\frac A{30}\int_I f_\beta^{(4)}(e)b(e)\,de .
\]
There are no boundary terms. Every energy derivative of the kernel is bounded on $I\times J$. Choose a smooth function $\psi$ supported inside $I$ and equal to $1$ on a smaller interval. In fixed energy units put $b_n(e)=n^{-r-1}\psi(e)\sin(ne)$. These changes tend to zero in $C^r$. The reconstructed curves also converge in $C^r$ by smooth inversion on the fixed regular intervals. For all large $n$ we have $\|b_n\|_\infty=n^{-r-1}$ if $0\leq\psi\leq1$.

After $l$ integrations by parts the response difference is bounded by $C_l n^{-r-1-l}$ uniformly on $J$. Taking $l$ with $\alpha(r+1+l)>r+1$ gives a contradiction. Finally a finite list of temperatures imposes finitely many linear conditions on $b$ in the infinite dimensional space of smooth functions supported inside $I$. Take small elements of the common kernel and apply the same construction.
\end{proof}

This proves Theorem \ref{introD}. The oscillations are placed well away from the maxon and the roton. Thus the loss of stability in the thermal step is present even in a region where the algebraic moment map has an excellent local inverse.

\section{Experimental data and numerical reconstruction}

There are 2 ways to check the proposed reconstruction. One can start with a dispersion curve, calculate the responses, and ask how well the original curve can be recovered. One can also supply responses obtained independently and compare the inferred spectrum with neutron measurements. The distinction is important for helium because some of the most useful tables of thermal quantities were themselves computed from neutron data.

\subsection*{A horizontal section of the neutron spectrum}

We use the low temperature dispersion at saturated vapor pressure of Godfrin et al.\ \cite{God}. Their Tables II, III and V give the acoustic slope and the parameters of the turns. Table VI gives a recommended dispersion. Its low wave number end uses sound measurements, and the neutron data supply the region of the maxon and the roton. The scattering measurements were performed below $0.1$ K. In the following calculations we use $k=p/\hbar$ in inverse Angstroms, and energies in meV. Thus the moments printed in the tables are $M_j/\hbar^{2j+3}$ in the corresponding powers of inverse Angstroms.

Let us start with just 6 entries of Table VI. The energy $0.9000$ lies between the 2 entries in each of the 3 columns. For ease of inspection we include the quoted errors.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$k$&$E$&$k$&$E$&$k$&$E$\\ \hline
0.55&$0.8701(15)$&1.65&$0.9113(15)$&2.10&$0.8637(15)$\\
0.60&$0.9279(16)$&1.70&$0.8672(15)$&2.15&$0.9374(16)$\\ \hline
\end{tabular}
\end{center}
Interpolation along the first chord, for instance, gives
\[
 k_1=0.55+0.05\frac{0.9000-0.8701}{0.9279-0.8701}=0.575865\ldots
\]
The middle chord is descending, so both differences in the fraction for $k_2$ are negative. Using all 3 chords and the alternating powers gives the following table. The last 2 columns are an exercise in sensitivity to the input decimals.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|l|r|r|r|}
\hline
Quantity&Central values&Lower endpoint&Upper endpoint\\ \hline
$k_1$&0.575865&0.574525&0.577210\\
$k_2$&1.662812&1.661111&1.664512\\
$k_3$&2.124627&2.123577&2.125679\\
$M_0/\hbar^3$&1.728013&1.718126&1.737910\\
$M_1/\hbar^5$&6.128770&6.094228&6.163361\\
$M_2/\hbar^7$&22.899610&22.767100&23.032449\\ \hline
\end{tabular}
\end{center}
We varied the energies independently between the 2 ends of their quoted ranges, keeping the wave numbers fixed. Throughout this box each pair continues to straddle $0.9$. Each interpolated root is monotone in each of its 2 input energies. Each moment is in turn monotone in each root with the indicated alternating signs. Thus checking the $64$ corners is sufficient. The program \texttt{helium\_slice.py} uses rational arithmetic up to the final printing. The endpoints have been rounded. These ranges contain no allowance for interpolation errors, common calibration errors or experimental covariances.

\subsection*{The thermal tables}

We next compare 2 calculations of second sound. Tables VII and VIII of Godfrin et al.\ \cite{God} contain values of the entropy, heat capacity and normal density computed from a spectrum. The tables of Donnelly and Barenghi \cite{DB} contain recommended sound velocities based on the sound experiments. We use the small thermal expansion approximation from Section 3 with molar quantities $S_m,C_{V,m}$, and molar mass $M=0.00400260325$ kg/mol. In these units the formula reads
\[
 u_{\rm est}^2=\left(\frac{\rho}{\rho_n}-1\right)\frac{T S_m^2}{M C_{V,m}} .
\]
The next table gives the inputs, the estimate and the reference second velocity. The entropy and heat capacity are in J/(mol K), both densities are in kg/m$^3$, and velocities are in m/s.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|r|r|r|r|r|r|}
\hline
$T$ (K)&$S_m$&$C_{V,m}$&$\rho$&$\rho_n$&$u_{\rm est}$&$u_2$\\ \hline
0.6&0.005736&0.01837&145.14&0.005939&81.00&83.85\\
0.8&0.01774&0.08812&145.13&0.1316&28.04&29.28\\
1.0&0.06397&0.4018&145.12&1.002&19.13&18.93\\
1.2&0.2022&1.256&145.12&3.945&18.69&18.51\\ \hline
\end{tabular}
\end{center}
The discrepancies in the last 2 columns run from about $-4.2\%$ to $+1.1\%$. In particular the large fall in the velocity below $1$ K can be followed by a calculation with a low temperature spectrum. We have used rounded entries at 4 points on the saturated vapor pressure curve. The calculation in \texttt{second\_sound.py} makes no adjustment of the spectrum to improve the agreement.

\subsection*{What happened to the cubic response?}

Kojima, Veith, Guyon and Rudnick \cite{Koj} used fourth sound to look for a change in superfluid density in the presence of a persistent current. In the vortex-free regime they resolved no change at the level of $2$ parts in $10^5$.

There is an interesting experiment of Hess \cite{Hess} from 1978. The velocity of the normal component was approximately zero and the frequency of a superfluid Helmholtz resonator was measured as the amplitude changed. Hess reported a depression of the superfluid density with velocity, consistent within the experimental and calibration errors with the prediction of Khalatnikov. Mishra and Bedell \cite{MB} subsequently treated the velocity dependence with a theory of interacting rotons.

For an ideal static experiment define $\rho_s^{\,*}(v)=j(v)/v$ in a frame where $v_n=0$. By Section 1 we have
\[
 -\left.\frac{\partial\rho_s^{\,*}}{\partial(v^2)}\right|_{v=0,T,\rho}
 =\chi_3(T).
\]
In a resonator there is a further distinction between a steady velocity and an oscillation. For example, for $v=V\cos(\omega t)$ the cubic current contains the factor
\[
 v^3=\frac{V^3}4\left(3\cos(\omega t)+\cos(3\omega t)\right).
\]
Even with an instantaneous local relation the coefficient of the fundamental is modified. Converting a frequency shift into a current coefficient requires the equation of motion and the calibration of the velocity field. The trigonometric identity by itself does not perform that conversion.

There is also a thermodynamic correction. If the temperature and density along the experiment have the form $T+a v^2+o(v^2)$ and $\rho+b v^2+o(v^2)$, the observed quadratic term of $j(v)/v$ becomes
\[
 -\chi_3+a\,\partial_T\rho_s+b\,\partial_\rho\rho_s.
\]
A specification of what is held fixed is therefore part of the definition of the inverse data. We have not extracted a fixed-density curve $\chi_3(T)$ from the resonator measurements. The experiment establishes the interest of looking for this dependence. The interpretation of the resulting function in terms of a third spectral measure requires the independent excitation hypothesis.

\subsection*{From moments to radii}

We discuss the 2 steps of the inverse problem in reverse order. First we give ourselves the exact moments of a prescribed set and check the recovery of the radii. Then we give ourselves thermal data generated by a prescribed curve and investigate how much of the spectral information survives the thermal transform.

The curve drawn in the introduction uses $23$ knots, including the origin and the 2 fitted turns. The list is in \texttt{curve.py}. We stop at $2.4$ inverse Angstroms with energy $1.2914$ meV, above the maxon. This is a convenient finite interval for a numerical example. The neutron spectrum extends beyond this cutoff.

We use 2 interpolations. The first is by chords. The second uses a cubic on each interval, with the values and the first derivatives prescribed at both ends. At a turn the derivative is zero. At an ordinary interior knot, for adjacent lengths $h_-,h_+$ and slopes $d_-,d_+$ of the same sign, use the weighted harmonic mean
\[
 d=\frac{w_-+w_+}{w_-/d_-+w_+/d_+},\qquad
 w_-=2h_++h_-,\quad w_+=h_++2h_- .
\]
The initial slope is $\hbar c$ in wave number units with $c=238.3$ m/s, and the last slope is that of the last chord. The interpolation is a guide through selected entries, with different resolution in different regions.

For completeness, on a segment with the endpoint values scaled to $0$ and $1$, the normalized derivatives in the code belong to $[0,3]$. This suffices for monotonicity of the Hermite cubic. In fact at a point $x\in[0,1]$ its derivative is affine in the 2 endpoint derivatives. At the 4 corners of the square the possible derivatives are
\[
 6x(1-x),\qquad 3x^2,\qquad 3(1-x)^2,\qquad 3(2x-1)^2 .
\]
They are all positive or zero, giving the assertion throughout the square. No extra turns are introduced.

Here are the results of \texttt{inverse.py}. In each row we find the roots separately on the 3 branches, form the 3 moments, discard the roots and solve the 2 bisection problems of Section 5. The displayed numbers are the recovered wave numbers.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|r|r|r|r|r|r|}
\hline
&\multicolumn{3}{c|}{Chords}&\multicolumn{3}{c|}{Cubics}\\
$e$ (meV)&$k_1$&$k_2$&$k_3$&$k_1$&$k_2$&$k_3$\\ \hline
0.8&0.49747&1.78453&2.03337&0.49717&1.78004&2.04299\\
0.9&0.57587&1.66281&2.12463&0.57519&1.66269&2.12597\\
1.0&0.67066&1.54987&2.19013&0.66964&1.54988&2.19015\\
1.1&0.79973&1.40816&2.25469&0.79957&1.40992&2.25303\\ \hline
\end{tabular}
\end{center}
In these 8 examples the largest discrepancy between the input and the recovered roots before rounding was below $2\cdot10^{-13}$ inverse Angstroms. The difference between the 2 interpolation rules can be almost $0.01$ in the same units. It is the latter scale which deserves attention in working with a sparse tabulation. The small inversion error only checks the algebra and the implementation.

The same program checks the limiting example of Theorem \ref{sharp} for $N=3$ with $R=1$ and the first 2 moments equal. We use the interval $[1-a,1]$ in the variable $t=p^2$. The middle piece is chosen to carry half the radial mass and half its first moment in $t$. The next table gives the ratios.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|r|r|r|r|r|}
\hline
$a$&0.20&0.10&0.05&0.02&0.01\\ \hline
$D^3/(4|\delta_2|)$&0.900003&0.950000&0.975000&0.990000&0.995000\\ \hline
\end{tabular}
\end{center}
Making $a$ extremely small in this test eventually gives a difference of nearly equal floating point numbers. The proof of optimality uses the rescaled integral.

\subsection*{How large is the third response?}

We use the cubic interpolation above at fixed density $145.14$ kg/m$^3$ to calculate the integrals of Section 2 in SI units. The program \texttt{thermal.py} integrates separately on the $22$ intervals by Gauss-Legendre quadrature. On the first interval we make the substitution $k=k_{\rm right}x^2$ to handle the logarithm in the entropy. For the cubic coefficient one can use the positive integrand given by
\[
 -f_\beta'''(e)=\beta^3 B(1+6B),\qquad B=f_\beta(e)(1+f_\beta(e)).
\]
The next table gives the heat capacity in J/(m$^3$ K), the normal fraction, and $\chi_3$ in kg s$^2$/m$^5$. The last column gives the ratio of cubic to linear current as a percentage, with the normalization $w=1$ m/s.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|r|r|r|r|}
\hline
$T$ (K)&$C_V$&$\rho_n/\rho$&$\chi_3$&$100\chi_3 w^2/\rho_n$\\ \hline
0.6&650&$3.977\cdot10^{-5}$&$2.347\cdot10^{-5}$&0.407\\
0.8&3171&$8.968\cdot10^{-4}$&$4.226\cdot10^{-4}$&0.325\\
1.0&14435&$6.824\cdot10^{-3}$&$2.133\cdot10^{-3}$&0.215\\
1.2&44359&$2.650\cdot10^{-2}$&$5.829\cdot10^{-3}$&0.152\\ \hline
\end{tabular}
\end{center}
The velocity in the last column sets a scale for the Taylor coefficient. We make no assumption that a particular cell can sustain this flow without vortices. The small absolute size of the effect is one practical obstacle to the inverse problem.

The second sound estimates from this sparse spectrum are $79.94,27.72,19.12,18.89$ m/s in order of increasing temperature. They differ a little from the ones computed with the published thermodynamic tables. The calculation with $32$ and $64$ quadrature nodes per segment agrees to better than $10^{-10}$ in relative value for the integrated quantities. The larger differences concern the choice of spectrum. In particular Godfrin et al.\ \cite{God} use a longer momentum range and discuss the effects of the temperature dependence of the excitations above about $1.3$ K.

There is a useful way to see what the powers of the momentum are doing. Split each integral at the maxon, and compute the fraction coming from wave numbers at or above $1.103$ inverse Angstroms. This includes the descending branch as well as the roton and its right side. The entries are percentages.
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{|c|r|r|r|r|}
\hline
$T$ (K)&Entropy&Heat capacity&Normal density&Cubic response\\ \hline
0.6&2.59&11.18&67.23&99.61\\
0.8&27.21&56.65&95.40&99.92\\
1.0&60.67&80.72&98.44&99.95\\
1.2&77.79&88.32&99.06&99.94\\ \hline
\end{tabular}
\end{center}

\begin{center}
\begin{tikzpicture}[x=.092cm,y=.73cm,font=\small]
\foreach \y/\q/\lab in {3/2.59/Entropy,2/11.18/Heat capacity,1/67.23/Normal density,0/99.61/Cubic response}{
\fill[blue!12] (0,\y) rectangle (100,\y+.57);
\fill[teal!85!black] (0,\y) rectangle (\q,\y+.57);
\node[left] at (0,\y+.285){\lab};
\node[right] at (100,\y+.285){$\q\%$};}
\node at (50,-.64){Contribution above the maxon momentum at $0.6$ K};
\end{tikzpicture}
\end{center}

At $0.6$ K our interpolation gives a heat capacity within $0.2\%$ of that of a linear unbounded branch of slope $238.3$ m/s. This closeness is accidental. The value $0.01837$ J/(mol K) from Godfrin et al.\ \cite{God} is about $2.4\%$ above the same acoustic value. More than $11\%$ of our heat capacity comes from the high momentum part of our curve. Agreement of one integral with an acoustic formula can result from cancellation of changes in different parts of the spectrum. At the same temperature the cubic coefficient is about $194$ times its acoustic value. This gives a physical reason to ask for this particular extra measurement.

\subsection*{From temperatures to Laplace integrals}

As a last test we use $T_0=1$ K and simulate the data at $T_0/r$ on the same fixed curve. We compute $H_j(\beta_0)$ directly by quadrature and compare with the sums of Theorem \ref{mob} truncated at $r=N$. The entries are absolute relative errors. The calculation of \texttt{lattice.py} uses the exponential of the negative energy to avoid overflow at the lowest temperatures.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|c|c|c|}
\hline
$N$&$H_0$&$H_1$&$H_2$\\ \hline
1&$1.46\cdot10^{-2}$&$1.38\cdot10^{-3}$&$9.93\cdot10^{-4}$\\
4&$2.40\cdot10^{-4}$&$1.95\cdot10^{-5}$&$4.42\cdot10^{-7}$\\
16&$2.79\cdot10^{-6}$&$2.33\cdot10^{-7}$&$5.53\cdot10^{-9}$\\
64&$1.28\cdot10^{-8}$&$1.08\cdot10^{-9}$&$2.62\cdot10^{-11}$\\ \hline
\end{tabular}
\end{center}

We have stopped at the Laplace integrals for a reason. To recover the moments of a sublevel we must still resolve very small values of $x$ in Theorem \ref{haus}. For the energy used in our first example,
\[
 x=\exp\left(-\frac{0.9\ {\rm meV}}{k_B\cdot1\ {\rm K}}\right)
 \simeq 2.91\cdot10^{-5}.
\]
The whole 3-branch region is compressed into approximately $[9.95\cdot10^{-7},1.83\cdot10^{-4}]$. The Bernstein procedure described in Section 4 samples its test function on a mesh of width $1/N$. Even a mesh of width $x$ in the example would require $N$ of order $34000$. This is a feature of that elementary procedure. It gives no universal lower bound on the number of measurements.

In particular the high precision of the reconstruction from 3 supplied radial moments and the apparent ease of the arithmetic inversion do not give a high precision reconstruction of a neutron spectrum from temperature measurements. The intervening step is the difficult one.

\subsection*{What one measurement can rule out}

There is a useful exception to the difficulty we have just encountered. In comparing 2 proposed curves we may know the sign of the change in the third moment. This can be checked directly from the proposed inverse branches.

\begin{prop}
Consider a change as in Theorem \ref{freedom}, supported in energy on $I=[l,h]$, with $b=\widetilde M_2-M_2$ of constant weak sign. Take $R$ large enough to contain both sublevels at $h$. At any one temperature $T>0$ we have
\[
 \left(\int_0^R |E(p)-\widetilde E(p)|p^2\,dp\right)^3
 \leq \frac{120 R^2 |I|^2}{A f_\beta^{(4)}(h)}
       |\chi_3(T)-\widetilde\chi_3(T)|.
\]
In particular equality of the cubic responses at that temperature forces equality of the curves.
\end{prop}
\begin{proof}
The kernel $f_\beta^{(4)}(e)=\beta^4\sum_{n\geq1}n^4\exp(-n\beta e)$ is positive and decreasing. The integral formula in the proof of Theorem \ref{ill} therefore gives
\[
 \frac A{30}f_\beta^{(4)}(h)\int_I |b(e)|\,de
 \leq |\chi_3(T)-\widetilde\chi_3(T)|.
\]
The curves differ only where both energies lie in $I$. Integrate the second inequality of Theorem \ref{sharp} for $N=3$ as in Section 6, using H\"older's inequality. This gives the factor $4R^2|I|^2$ multiplying the integral of $|b|$ and proves the result.
\end{proof}

For example, take $l=0.8$ and $h=1.1$ in meV. At $1$ K the kernel at the lower end is about $32.6$ times its value at the upper end. At $0.6$ K the factor is already $331$. Thus even without cancellation the position of a change within the 3-branch region matters a great deal.

\section{Finitely many temperatures}

Suppose we are interested only in the roton minimum. We want its energy $\Delta$, its momentum $p_r$ and the curvature $\kappa=E''(p_r)$. Proposition \ref{folds} recovers all 3 numbers from the heat capacity and the normal density, given the infinite sequence of exact measurements of Theorem \ref{haus}. What can we say if the experiment stops after a million temperatures?

\subsection*{Changing the minimum}

We can even include the cubic response in the list of measurements. The device we need is a way of correcting a small error made in each entry of the list, by changing the spectrum far from the minimum.

\begin{lem}\label{repair}
Fix finitely many distinct positive temperatures and a closed interval $I$ of positive length inside $(\Delta,\Lambda)$ on which the $3$ inverse branches of a smooth admissible dispersion are regular. Arbitrary sufficiently small changes of all the values of $C_V,\rho_n,\partial_T\rho_n,\chi_3$ at these temperatures can be made by a smooth admissible dispersion agreeing with the original one outside the $3$ momentum intervals above $I$.
\end{lem}
\begin{proof}
Write the $3$ measurements in Proposition \ref{responses} as $\int K_j(\beta,e)\,dM_j(e)$, with
\[
 K_0=A k_B(\beta e)^2 f_\beta(1+f_\beta),\qquad
 K_1=-\frac A3 f_\beta',\qquad
 K_2=-\frac A{30}f_\beta''' .
\]
The proof of Theorem \ref{freedom} in Section 5 applies to simultaneous changes $M_j\mapsto M_j+b_j$ for $j=0,1,2$. Indeed the inverse of the moment map is smooth in all $3$ coordinates. For smooth $b_j$ supported in the interior of $I$ and sufficiently small in $C^1$, all the strict derivative signs persist. The change in measurement $j$ is exactly
\[
 -\int_I \partial_e K_j(\beta,e)b_j(e)\,de .
\]
For each $j$ the functions $\partial_e K_j(\beta,e)$ at the given inverse temperatures are linearly independent on $I$. A relation would continue by analyticity to $e>0$. As $e\to\infty$ the leading term of each derivative is a nonzero constant times $\exp(-\beta e)$, with the extra factor $e^2$ for $j=0$. For the enlarged middle block include also $\partial_T\partial_e K_1$ at every temperature. Differentiating the exponential supplies a factor of $e$ with a nonzero coefficient at each $\beta$. Starting with the smallest $\beta$, first eliminate the term with this extra factor and then the original one. This proves independence for each block, with the same $b_1$ controlling both $\rho_n$ and its derivative.

Thus the linear map from the smooth test functions $b_j$ onto the corresponding list of changes is surjective, since a linear functional annihilating the image would give such a relation. Choose preimages of the coordinate vectors once and take linear combinations. Their $C^1$ norms tend to zero with the prescribed changes.
\end{proof}

In particular the correction can be chosen using the original branches over $I$, even when a first operation has already changed the curve at lower energies.

\begin{thm}\label{finite}
Let $E$ be smooth and admissible with $2$ nondegenerate turns and no other interior stationary points. Prescribe any finite set of positive temperatures. For every $0<d\leq\Delta$ and every $k>0$ there is a smooth admissible dispersion with the same $C_V,\rho_n,\partial_T\rho_n,\chi_3$ at these temperatures and with
\[
 \widetilde E(p_r)=d,\qquad \widetilde E'(p_r)=0,\qquad
 \widetilde E''(p_r)=k .
\]
The new curve agrees with $E$ near the origin and the maxon. Its minimum can also be placed at any momentum sufficiently close to $p_r$ with the same prescribed energy and curvature.
\end{thm}
\begin{proof}
Reserve an interval $I$ as in Lemma \ref{repair}. Take a smooth even function $\eta$ supported in $(-1,1)$, equal to $1$ near zero and decreasing weakly on the positive half-line. Replace $E$ by
\[
 E_h(p)=E(p)-(\Delta-d)\eta((p-p_r)/h).
\]
For small $h$ the affected energies are below $I$. The change reinforces the signs of the derivative on both sides of $p_r$ and leaves the curvature there unchanged.

Within the same interval $(p_r-h,p_r+h)$ reparametrize the momentum by a smooth increasing diffeomorphism $\phi$ equal to the identity outside, fixing $p_r$ and having derivative $\sqrt{k/\kappa}$ there. For example take the time-one map of the vector field
\[
 \frac12\log(k/\kappa)(p-p_r)\eta((p-p_r)/h).
\]
This gives the desired curvature for $E_h\circ\phi$. To move the minimum slightly, precompose once more with a diffeomorphism supported in that interval which is a translation near the minimum. A cutoff times a sufficiently small translation added to the identity works.

For fixed $d>0$ all measurement kernels are bounded on the affected energy range. The error in every integral is therefore $O_d(h)$, independently of the size of the new curvature. The $3$ branches over $I$ are untouched. Lemma \ref{repair} now cancels the errors exactly for small enough $h$. The modified curve remains positive away from zero and all changes are on compact intervals away from zero, so a positive linear lower bound persists.
\end{proof}

The construction preserves the fixed entropy coefficient of Section 10 at the same temperatures as well. Thus even a positive lower bound for the gap requires additional information. The constant $v_*$ in admissibility can depend on the curve. A known common value would already give $\Delta\geq v_*p_r$. The freedom to prescribe the curvature at fixed gap comes from the absence of a common scale over which the curvature has to persist.

\subsection*{What one reading can tell us}

Suppose we know that $|E''(p_r+x)-\kappa|\leq H|x|^\alpha$ for $|x|\leq h_0$, with $0<\alpha\leq1$ and the interval inside the momentum domain. Let $C^+$ be an upper error limit for the heat capacity at inverse temperature $\beta$. For every $0<h\leq h_0$ we have
\[
 C^+\geq
 \left(2hp_r^2+\frac{2h^3}3\right)
 K_0\left(\beta,\Delta+\frac{\kappa h^2}2+
             \frac{Hh^{2+\alpha}}{(1+\alpha)(2+\alpha)}\right).
\]
Indeed integrating the curvature bound twice gives the indicated upper bound on the energy throughout the interval. The kernel $K_0=A k_B(\beta e/(2\sinh(\beta e/2)))^2$ decreases with energy. Keep only the contribution of the interval and integrate $p^2dp$. This excludes a region of possible values of the 3 parameters without any subtraction of an acoustic background. With a lower bound for $p_r$ and an upper bound for $\kappa$, one can invert this inequality for $\Delta$ and take the best lower bound over $h$ and the temperatures available.

\subsection*{Bounds which shrink with the errors}

We give a convergence result under uniform assumptions. Fix units, a finite cutoff $R$, an exponent $0<\alpha\leq1$ and a common bound for the $C^{2,\alpha}$ norm on $[0,R]$. Assume common positive lower bounds for
\[
 p_m,\quad p_r-p_m,\quad R-p_r,\quad \Delta,\quad \Lambda-\Delta,\quad E(R)-\Lambda .
\]
Finally suppose that, for a fixed $b>0$,
\[
 |E'(p)|\geq b\min(|p-p_m|,|p-p_r|).
\]
These conditions give lower bounds for both absolute curvatures and a common linear lower bound for $E$. In fact the derivative is bounded below near zero and the remaining energies are bounded away from zero. Constants below can depend on these assumptions and on $T_0$.

We use the weighted cumulative functions from the proof of Theorem \ref{haus}. Put $\beta_0=1/(k_BT_0)$ and
\[
 W_0(e)=e^2\exp(-\beta_0 e),\qquad W_1(e)=\exp(-\beta_0 e),\qquad
 L_j(e)=\int_0^e W_j(u)\,dM_j(u).
\]
The weights keep us from having to divide by a small number at the acoustic end.

\begin{prop}\label{finitefold}
If $2$ curves in this class satisfy $\|L_j-\widetilde L_j\|_\infty\leq\epsilon$ for $j=0,1$, then
\[
 |\Delta-\widetilde\Delta|\leq C\epsilon^2,\qquad
 |p_r-\widetilde p_r|+|\kappa-\widetilde\kappa|
 \leq C\epsilon^{\alpha/(1+\alpha)}
\]
with a uniform constant $C$.
\end{prop}
\begin{proof}
Both functions are uniformly H\"older of exponent $1/2$. Indeed split the middle branch at the midpoint of the $2$ turns. On each of the resulting $4$ intervals a length $l$ costs at least $bl^2/2$ in energy by integration of the derivative bound. All weights in momentum space are bounded.

Below and up to $\Delta$ the cumulative functions are uniformly Lipschitz, since the first branch stays a fixed distance from the maxon there. Just above $\Delta$ the argument of Proposition \ref{folds} gives the uniform expansion
\[
 L_j(\Delta+h)-L_j(\Delta)=a_j\sqrt h+O(h^{(1+\alpha)/2}),
 \qquad
 a_j=2W_j(\Delta)p_r^{2j+2}\sqrt{2/\kappa}.
\]
Indeed at energy $\Delta+h$ the $2$ new endpoints lie at distance $O(\sqrt h)$ from $p_r$. Taylor's formula with error $O(|p-p_r|^{2+\alpha})$ gives their distances as $\sqrt{2h/\kappa}+O(h^{(1+\alpha)/2})$. Variation of the weights and motion of the first endpoint contribute $O(h)$. Both coefficients are bounded above and away from zero.

Suppose $\Delta<\widetilde\Delta$. Take $h$ equal to the smaller of $\widetilde\Delta-\Delta$ and a fixed sufficiently small constant. On $[\Delta,\Delta+h]$ the increment of $L_0$ exceeds that of $\widetilde L_0$ by at least $c\sqrt h$, with $c>0$. It is at most $2\epsilon$ larger. This proves the gap estimate for small $\epsilon$, and boundedness handles the rest.

Compare now the increments of length $h$ starting at the respective minima. The change of starting point costs $O(\epsilon)$ by the gap estimate and the H\"older bound. Hence
\[
 |a_j-\widetilde a_j|\leq C(\epsilon/\sqrt h+h^{\alpha/2}).
\]
Take $h=\epsilon^{2/(1+\alpha)}$ for small positive $\epsilon$. The identities $p_r^2=\Delta^2 a_1/a_0$ and $\kappa=8W_0(\Delta)^2p_r^4/a_0^2$ finish the proof by uniform positivity.
\end{proof}

For errors in the cumulative functions both powers in Proposition \ref{finitefold} are optimal, the second one for the combined error in momentum and curvature. To see this take a fixed smooth curve satisfying the hypotheses with room in the bounds. Lower its minimum as in Theorem \ref{finite}, by $h^{2+\alpha}$ on scale $h$, omitting the correction of the readings. The $C^{2,\alpha}$ norms stay bounded by scaling. Both here and below one may multiply the perturbation by a small fixed constant to fit the prescribed bounds. The sublevel at $e$ lies between the old sublevels at $e$ and $e+h^{2+\alpha}$, and the change in the weights is $O(h^{2+\alpha})$. Thus $\epsilon=O(h^{1+\alpha/2})$ suffices for this pair.

For the other power use $E\circ\phi_h$ with
\[
 \phi_h(p)=p+h^{1+\alpha}\psi((p-p_r)/h),
\]
where $\psi$ is smooth, supported in $(-1,1)$, with $\psi(0)\psi'(0)\ne0$. For small $h$ the map is increasing. The new minimum is at $q=\phi_h^{-1}(p_r)$ with curvature $\kappa\phi_h'(q)^2$. Since $(q-p_r)/h=O(h^\alpha)$, the changes in momentum and curvature are asymptotic to $-\psi(0)h^{1+\alpha}$ and $2\kappa\psi'(0)h^\alpha$, respectively. On the affected interval $E'=O(h)$, so the change in the second derivative is $O(h^\alpha)$ with Lipschitz constant $O(h^{\alpha-1})$. This gives the required uniform H\"older bound by splitting distances at $h$. Both examples retain a common derivative lower bound by uniform curvature near the minimum and compactness away from the turns. Here each sublevel endpoint moves by at most $O(h^{1+\alpha})$ and the weights change by $O(h^{2+\alpha})$, giving $\epsilon=O(h^{1+\alpha})$.

\subsection*{How much accuracy do we gain by cooling?}

We now return to the errors in the readings themselves. The answer involves a logarithm. Its power depends on which of the $3$ parameters we want to know. The reason is visible already in the square root at the minimum. Moving the turn shifts the onset of a whole shell. Changing the curvature only alters the coefficient of the square root. To find the momentum we can compare the $2$ weights on the same shell.

\begin{thm}\label{finiteerrors}
Suppose $2$ curves in the above class have values of $C_V,\rho_n$ differing by at most $\delta$ at $T_0/n$ for $1\leq n\leq N$. Put $L=\log(2+\min(N,1/\delta))$, with $1/0=\infty$. Then
\[
 |\Delta-\widetilde\Delta|\leq C L^{-1-\alpha/2},\qquad
 |p_r-\widetilde p_r|\leq C L^{-(1+\alpha)/2},\qquad
 |\kappa-\widetilde\kappa|\leq C L^{-\alpha/2}
\]
with a uniform constant $C$. The first bound uses only $C_V$.
\end{thm}
\begin{proof}
We can take $L$ large. Put
\[
 x=\exp(-\beta_0 e)=(1+\cos\theta)/2,\qquad 0\leq\theta\leq\pi,
 \qquad m=[L/32],\quad s=[\exp(L/4)].
\]
Write $\nu_j$ for the image of $W_j\,dM_j$ in the variable $\theta$, for $j=0,1$. By Theorem \ref{haus} the moments in $x$ of orders $0,\ldots,2m$ are the values of $H_j$ at $n\beta_0$ for $1\leq n\leq 2m+1$. Truncate the sums of Theorem \ref{mob} at $s$. We have $(2m+1)s\leq N$. The differences of corresponding moments are bounded by $C(s\delta+s^{-3})$, by summing the errors in the readings and bounding the tails.

As a polynomial in $x$, $\cos(k\theta)$ has sum of absolute coefficients at most $7^k$, by the recurrence with multiplier $2(2x-1)$. Thus the integrals of any even trigonometric polynomial of degree at most $2m$ and supremum norm at most $2$ differ by at most
\[
 C7^{2m}(s\delta+s^{-3})\leq C\exp(-L/2),
\]
since each cosine coefficient is bounded by $4$.

We locate the turn first to within $O(1/m)$. Every interval of length $u$ has $\nu_j$ mass at most $C\sqrt u$, by Proposition \ref{finitefold} and its proof, since $e$ is Lipschitz in $\theta$ on the bounded energy range. Convolve the periodic indicator of $[-z,z]$, $0\leq z\leq\pi$, with the Fej\'er kernel
\[
 \frac1m\left(\frac{\sin(mt/2)}{\sin(t/2)}\right)^2
 \leq C\min(m,1/(mt^2)),\qquad |t|\leq\pi .
\]
This is the squared modulus of a geometric sum divided by $m$, so its integral against $dt/(2\pi)$ is $1$. A translation by $t$ changes the indicator only within $|t|$ of its ends. Integrating the resulting error $C\sqrt{|t|}$ against the kernel costs $O(m^{-1/2})$. The convolution is an allowed polynomial. This gives the same bound on the differences of cumulative functions, and the proof of Proposition \ref{finitefold} using $L_0$ alone gives $|\Delta-\widetilde\Delta|\leq C/m$.

For a closer look write $a=\theta(\Delta)$ and let $z$ be the smaller of the $2$ turning angles at the minima. Both angles stay uniformly away from $0,\pi$. Put $h=1/k$ with $k$ a positive integer at most $m$. Use the test
\[
 J_k(\theta-z)+J_k(\theta+z),\qquad
 J_k(t)=\left(\frac{\sin(kt/2)}{k\sin(t/2)}\right)^4.
\]
This too is an allowed polynomial. On $[0,\pi]$ it equals $K((\theta-z)/h)+O(h^2)$, where $K(v)=(\sin(v/2)/(v/2))^4$. Indeed the reflected term is $O(h^4)$ and the other acquires a factor $1+O((\theta-z)^2)$.

Denote the integral of the test against $\nu_j$ by $I_j(h)$. For $0\leq a-z\leq h$ we claim
\[
 I_j(h)=A_j\sqrt h\,P((a-z)/h)+O(h^{(1+\alpha)/2}),\qquad
 P(t)=\int_0^\infty K(v+t)\frac{dv}{2\sqrt v},
\]
where $A_j=a_j/\sqrt{\theta'(\Delta)}$ with $a_j$ as in Proposition \ref{finitefold}. Indeed at $\theta=a+u$ the cumulative function differs from its value at $a$ by $A_j\sqrt{u_+}+O(|u|^{(1+\alpha)/2})$ on both sides. Integrate the leading term directly and the remainder by parts, using $|K|+|K'|\leq C(1+|v|)^{-4}$. The tails for the integral with $K$ outside a fixed neighborhood cost $O(h^4)$.

We have $P(0)>0$ and $P'(0)<0$. For the latter, subtract $1$ from $K$ and integrate by parts to get $\int_0^\infty(K(v)-1)\,dv/(4v^{3/2})$. Take $k=2[m/(2D)]$ with $D$ a large fixed constant. By the preliminary bound the $2$ arguments $(a-z)/h$ are $0$ and a small $t\geq0$. Compare the curves at widths $h,2h$, dividing each reading by the square root of its width. Subtracting these comparisons for $j=0$ eliminates the contribution at $0$, giving
\[
 c t\leq |P(t)-P(t/2)|\leq C h^{\alpha/2}
\]
by uniform positivity of the amplitudes. This gives the asserted gap bound. Comparing at width $h$ alone now gives $|A_j-\widetilde A_j|\leq C h^{\alpha/2}$ and hence the curvature bound by the formulas in Proposition \ref{finitefold}.

For the momentum use $B_j=I_j(h)-I_j(2h)/2$. The leading term for $B_0/\sqrt h$ stays positive since $(1-1/\sqrt2)P(0)>0$. Put $r=p_r^2/\Delta^2$. The first branch of $\nu_1-r\nu_0$ has uniformly Lipschitz density near $a$, so it contributes $O(h^2)$ to $B_1-rB_0$ since $K(v)-K(v/2)/2$ has integral zero. The new shell has cumulative contribution $O(u^{1+\alpha/2})$ at $a+u$. Indeed its integrand
\[
 p^2\exp(-\beta_0 E(p))(p^2-rE(p)^2)
\]
vanishes at $p_r$. The linear part cancels on the symmetric interval of radius $\sqrt{2u/(\kappa\theta'(\Delta))}$, whose endpoints differ from the actual ones by $O(u^{(1+\alpha)/2})$. The quadratic remainder costs $O(u^{3/2})$. Integration by parts as above therefore gives
\[
 |B_1-rB_0|\leq C h^{1+\alpha/2},\qquad
 B_1/B_0=r+O(h^{(1+\alpha)/2}).
\]
The exponentially small errors in comparing the $B_j$ remain negligible after division by $B_0$. Use the gap bound and uniform positivity of $p_r$ to finish.
\end{proof}

For example, take $\alpha=1$ and suppose we have enough temperatures for $1/\delta\leq N$. What do we gain by doubling the number of accurate decimal places? Replacing $\delta$ by $\delta^2$ then nearly doubles $L$, provided the longer list of temperatures is available as well. The factors in the bounds of Theorem \ref{finiteerrors} change as follows.

\begin{center}
\begin{tabular}{lcc}
\toprule
Quantity&Factor in the bound&Ratio at $2L$ and $L$\\
\midrule
Energy of the minimum&$L^{-3/2}$&$1/(2\sqrt2)$\\
Momentum at the minimum&$L^{-1}$&$1/2$\\
Curvature at the minimum&$L^{-1/2}$&$1/\sqrt2$\\
\bottomrule
\end{tabular}
\end{center}

These ratios compare the bounds for each quantity separately. The constants can be quite different from one row to the next. To halve the factor in the last row one would have to multiply the number of accurate decimal places by about $4$.

\subsection*{Can one improve the powers of the logarithm?}

A change near the minimum affects the measurements through rapidly oscillating integrals. We will use the first branch to cancel what remains of these integrals against a finite list of polynomials. Here the first branch itself must be allowed to vary. We prove optimality of the powers with respect to the noise. We leave open the dependence on $N$ alone when all readings are exact.

\begin{thm}\label{gaplower}
Suppose the class above contains a smooth curve with room in all the uniform bounds, in particular satisfying the derivative bound with a larger constant than $b$. None of the $3$ powers of $L$ in Theorem \ref{finiteerrors} can be increased. This holds even with $C_V,\rho_n,\chi_3$ given to accuracy $\delta$ at every $0<T\leq T_0$, taking $L=\log(2+1/\delta)$.
\end{thm}
\begin{proof}
Fix such a curve and a small closed interval $I$ about $\Delta$ in $(0,\Lambda)$. Take $\eta>0$, $n$ a large integer, $\omega=n^{1/2+\eta}$ and $d=c\omega^{-2-\alpha}$ with $c>0$ small. In the coordinate $y=\sqrt n(p-p_r)$ make the $2$ changes
\[
 E_\pm(p)=E(p)\pm d\psi(y)\cos(n^\eta y)
\]
with $\psi$ smooth, compactly supported and equal to $1$ near zero. The changes through derivative order $l\leq3$ are $O(d\omega^l)$, so their $C^{2,\alpha}$ norms are $O(c)$ by splitting distances at $1/\omega$. Local convexity persists. The minima stay at $p_r$, with gap difference $2d$ and curvature difference $2d\omega^2$. For the momentum use sine instead. The minima move by $\mp d\omega/\kappa+o(d\omega)$ by the mean value theorem. The common derivative bound persists by strict curvature near the turns and the room in the bounds elsewhere.

We want the differences of $M_0,M_1,M_2$, supported in $I$, to annihilate all polynomials of degree at most $n$. First we show that they almost do so. For such a polynomial $Q$ of $L^2(I)$ norm $1$ we use
\[
 \|Q\|_\infty\leq Cn,\qquad
 \|Q^{(l)}\|_\infty\leq C_l n^{2l+1},
 \qquad \|Q^{(l)}\|_{\infty,I'}\leq C_l n^{l+1}
\]
where $I'$ is any fixed closed interior interval. Indeed after an affine rescaling write $Q(\cos t)$ as a trigonometric polynomial. Its norm at height $v$ is at most $\exp(n|v|)$ times its real norm by the maximum principle applied after multiplication by $\exp(\pm int)$. Cauchy's estimates give a factor $C_l n^l$ for derivatives in $t$. Dividing the first derivative by $\sin t$ costs at most $Cn^2$ times the original norm in total, since the numerator vanishes at $0,\pi$. Thus $|Q|$ stays above half its maximum on an interval of length at least $c'/n^2$. This gives the first estimate, iteration gives the second and the change of variable away from the endpoints gives the third.

For $F'=Q$, Fubini gives the integral of $Q(M_{j,+}-M_{j,-})$ as the integral in $p$ of
\[
 p^{2j+2}\big(F(E_-(p))-F(E_+(p))\big).
\]
Replace the phase $n^\eta y$ by an independent variable $t$. The integrand $H(y,t)$ has mean zero in $t$ since shifting by $\pi$ reverses its sign. It has fixed compact support in $y$, and every fixed $y$ derivative is $O_l(n)$ by the interior estimates above. Indeed all positive $y$ derivatives of the energies at fixed phase are $O_l(1/n)$ by stationarity at the minimum of the original curve. If $U_t=H$ with periodic mean-zero primitive, then
\[
 \int H(y,n^\eta y)\,dy=-n^{-\eta}\int U_y(y,n^\eta y)\,dy .
\]
Iteration gives $O_l(n^{-l})$ for every $l$, uniformly in $Q$ and for either choice of phase.

To correct these small errors we first make the same change on the first branch of both curves. Replace its squared radius on $I$ by
\[
 w=p_1(e)^2+n^{-13}\cos(n^4e),
\]
cutting off the perturbation smoothly slightly outside $I$. This tends to the original squared radius in $C^3$. For triples of polynomials of degree at most $n$ use the joint $L^2(I)$ norm and put $U_Q=Q_0+wQ_1+w^2Q_2$. Choose a smooth cutoff $0\leq\zeta\leq1$ supported inside $I$, equal to $1$ except within $n^{-3}$ of its ends, with derivatives $O_l(n^{3l})$. We claim
\[
 \int_I\zeta U_Q^2\,de\geq c' n^{-52}\|Q\|^2 .
\]
Take $\|Q\|=1$ and expand in harmonics of $n^4e$. The average of $U_Q^2$ over the phase $t$ is at least $c' n^{-52}\sum_j Q_j(e)^2$. Indeed passing from coefficients in $1,w,w^2$ to those in $1,\cos t,\cos^2t$ has inverse norm $O(n^{26})$ by substitution, and the latter functions have positive definite Gram matrix. The cutoff loses at most $O(n^{-1})$ of the squared norm. For every other harmonic integrate by parts $60$ times. The polynomial and cutoff estimates give $O(n^{2+180-240})$, proving the claim.

Finally on just one first branch change the volume coordinate $x=w^{3/2}/3$ to $x+\zeta U_Q$. Test the resulting changes of $M_j$, namely $F_j(x+\zeta U_Q)-F_j(x)$ in the notation of Section 5, against polynomial triples $P$. The derivative of this map to the dual space at zero is the form $\int_I\zeta U_Q U_P\,de$ since $F_j'(x)=w^j$. Its inverse has norm $O(n^{52})$. The second derivative has norm $O(n^3)$ for $\|Q\|\leq n^{-2}$ since $\|U_Q\|_\infty\leq Cn\|Q\|$ and $x$ stays away from zero. Thus we can cancel the errors exactly with $\|Q\|=O_l(n^{-l})$ for every $l$. Indeed apply the inverse derivative to the target minus the nonlinear remainder. On the ball of radius twice the norm of the linear solution this maps into itself with Lipschitz constant less than $1/2$ for large $n$. The correction tends to zero in $C^3$ since differentiation costs only powers of $n$. Hence inversion of the regular branch preserves the required bounds.

The differences of the $3$ cumulative functions $M_j$ now annihilate all polynomials through degree $n$. On a fixed complex disk about $\Delta$ of radius less than $\Delta$, the derivatives $\partial_e K_j$ of Lemma \ref{repair} are uniformly bounded for $\beta\geq\beta_0$, by exponential decay. Taking $I$ inside a smaller disk, their Taylor polynomials give errors $O(\exp(-c'n))$. Integration by parts gives this same bound for all $3$ measurement differences. Thus we may take $L$ of order $n$. For the gap, the momentum and the curvature the respective examples give separations of orders
\[
 n^{-(1/2+\eta)(2+\alpha)},\qquad
 n^{-(1/2+\eta)(1+\alpha)},\qquad
 n^{-(1/2+\eta)\alpha}.
\]
Given any proposed increase of an exponent, choose $\eta>0$ small enough to contradict the resulting bound.
\end{proof}

Even the gap alone therefore has no uniform bound by a positive power of the error in the readings. The logarithmic powers describe worst cases over a class of curves. A comparison of $2$ specified spectra is a different question.

\section{Ballistic heat transport}

There is a way of distinguishing the 3 momenta which uses a linear measurement. Consider a plane in the liquid. A slow excitation spends a long time in a thin layer about this plane, but has little chance of crossing it in the next instant. We will count the energy crossing the plane. The group velocity which enters this count cancels the factor coming from the density of states.

We make an idealization here. On the 2 sides of a small opening let the incident excitations have their equilibrium distributions at temperatures $T_1,T_2$, with the same fixed dispersion and zero drift. We assume free flight through the opening, with unit transmission in every direction. We consider the energy transported by the excitations alone, with the incident distributions prescribed. A change of pressure, a flow set up by the temperature difference and scattering at the walls would all require further analysis.

\subsection*{Counting crossings}

Take an admissible dispersion, piecewise continuously differentiable on compact momentum intervals. At energies other than the turning values and the cutoff energy put
\[
 B(e)=\sum_{E(p)=e}p^2 .
\]
An empty sum is zero. In the 3-branch region we have $B(e)=p_1^2+p_2^2+p_3^2$. The middle sign deserves some attention. For this branch the momentum of a particle crossing from left to right points towards the left. Tucker and Wyatt \cite{TW} observed the corresponding backward refraction in quantum evaporation, giving direct evidence for opposite momentum and velocity on this branch.

\begin{prop}
The energy current per unit area from left to right is $J(T_1)-J(T_2)$, where
\[
 J(T)=\frac A4\int_0^\infty e f_\beta(e) B(e)\,de,\qquad
 G(T)=J'(T)=\frac{A k_B}4\int_0^\infty
 (\beta e)^2 f_\beta(e)(1+f_\beta(e)) B(e)\,de .
\]
Thus $G(T)$ is the thermal conductance per unit area at equal temperatures, in the ideal model above.
\end{prop}
\begin{proof}
Write $t$ for the cosine of the angle between the momentum and the normal pointing to the right. With $x_+=\max(x,0)$, the contribution from the left reservoir is
\[
 A\int_0^R p^2 E(p) f_\beta(E(p))
 \int_{-1}^1 (E'(p)t)_+\frac{dt}2\,dp
 =\frac A4\int_0^R p^2 E(p) f_\beta(E(p)) |E'(p)|\,dp .
\]
Indeed the thickness of the layer of incident particles which can reach the opening in unit time is the positive part of the normal velocity. For a positive derivative we integrate over the hemisphere $t>0$. For a negative derivative we integrate over $t<0$. In either case the angular factor is
\[
 \frac12\int_0^1 t\,dt=\frac14.
\]
We can now use $e=E(p)$ on each branch. On the descending branch the endpoints of the integral change order. This takes care of the minus sign in $|E'(p)|=-E'(p)$ and leaves a positive term $p_2^2$ in $B$. Adding the contributions gives $J$. The particles from the right give the same formula with the opposite sign.

Since $0\leq B(e)\leq 3(e/v_*)^2$, the integrals converge, and differentiation under the integral is justified locally uniformly at positive temperature. Now use $\partial_T f_\beta(e)=k_B\beta^2 e f_\beta(e)(1+f_\beta(e))$.
\end{proof}

There is an interesting difference between $B$ and the functions $M_j$. When a shell appears in a sublevel, it initially has zero volume. On the other hand, as soon as the 2 new momenta are distinct they both contribute to the flux. We get
\[
 B(\Delta+)-B(\Delta-)=2p_r^2,\qquad
 B(\Lambda+)-B(\Lambda-)=-2p_m^2 .
\]
These are jumps of the spectral weight. The measured function $G$ is smooth. As a check on the normalization, for the acoustic law $E(p)=cp$ on the half-line we obtain $J=cU/4$ and $G=cC_V/4$.

To picture the difference, let us replace the sublevel by a ball of the same volume. Its radius is $(3M_0)^{1/3}$. For a single crossing the square of this radius is precisely $B$. Here are the 2 quantities for the cubic interpolation of Section 7, expressed in units of squared wave number.

\begin{center}
\begin{tikzpicture}[x=14cm,y=.58cm,font=\small]
\draw[->] (.50,0)--(1.335,0) node[right] {$e$ (meV)};
\draw[->] (.50,0)--(.50,9.05) node[above] {\AA$^{-2}$};
\foreach \y in {2,4,6,8}{
\draw[gray!24] (.50,\y)--(1.28,\y);
\draw (.493,\y)--(.50,\y) node[left,xshift=-2pt] {\y};}
\foreach \x in {.5,.6,.8,.9,1,1.1,1.2}{
\draw (\x,0)--(\x,-.12) node[below] {\x};}
\foreach \x/\name in {.7418/\Delta,1.191/\Lambda}{
\draw[gray,dashed] (\x,0)--(\x,8.35) node[above,black] {$\name$};}
\draw[black!75,very thick] plot coordinates {(0.500000,0.093553) (0.506717,0.096080) (0.513433,0.098641) (0.520150,0.101235) (0.526867,0.103863) (0.533583,0.106525) (0.540300,0.109222) (0.547017,0.111953) (0.553733,0.114720) (0.560450,0.117523) (0.567167,0.120363) (0.573883,0.123239) (0.580600,0.126153) (0.587317,0.129104) (0.594033,0.132095) (0.600750,0.135124) (0.607467,0.138193) (0.614183,0.141302) (0.620900,0.144453) (0.627617,0.147645) (0.634333,0.150880) (0.641050,0.154158) (0.647767,0.157481) (0.654483,0.160848) (0.661200,0.164262) (0.667917,0.167722) (0.674633,0.171230) (0.681350,0.174788) (0.688067,0.178395) (0.694783,0.182053) (0.701500,0.185764) (0.708217,0.189529) (0.714933,0.193348) (0.721650,0.197224) (0.728367,0.201158) (0.735083,0.205151) (0.741800,0.209205)};
\draw[teal!80!black,very thick] plot coordinates {(0.741800,7.566653) (0.741877,7.566059) (0.742108,7.565645) (0.742492,7.565419) (0.743030,7.565389) (0.743721,7.565562) (0.744565,7.565949) (0.745561,7.566561) (0.746708,7.567411) (0.748006,7.568513) (0.749453,7.569886) (0.751049,7.571550) (0.752793,7.573531) (0.754683,7.575859) (0.756718,7.578572) (0.758897,7.581717) (0.761218,7.585353) (0.763679,7.589558) (0.766280,7.594436) (0.769018,7.599901) (0.771891,7.603431) (0.774897,7.604930) (0.778035,7.604846) (0.781301,7.603382) (0.784695,7.600597) (0.788213,7.596475) (0.791853,7.592969) (0.795613,7.590814) (0.799490,7.589622) (0.803481,7.589157) (0.807584,7.589266) (0.811796,7.589844) (0.816113,7.590811) (0.820534,7.592106) (0.825055,7.593677) (0.829672,7.595482) (0.834383,7.597482) (0.839185,7.599637) (0.844074,7.601910) (0.849047,7.604258) (0.854100,7.606633) (0.859230,7.608977) (0.864434,7.611201) (0.869707,7.612497) (0.875047,7.613288) (0.880449,7.613868) (0.885911,7.614318) (0.891427,7.614685) (0.896995,7.614996) (0.902610,7.615257) (0.908269,7.615465) (0.913968,7.615652) (0.919703,7.616168) (0.925470,7.617103) (0.931265,7.618487) (0.937084,7.620363) (0.942923,7.622577) (0.948778,7.624869) (0.954645,7.627236) (0.960521,7.629677) (0.966400,7.632190) (0.972279,7.634777) (0.978155,7.637440) (0.984022,7.640170) (0.989877,7.642858) (0.995716,7.645457) (1.001535,7.647929) (1.007330,7.650352) (1.013097,7.652804) (1.018832,7.655306) (1.024531,7.657765) (1.030190,7.660151) (1.035805,7.662196) (1.041373,7.664061) (1.046889,7.666194) (1.052351,7.668599) (1.057753,7.671240) (1.063093,7.674089) (1.068366,7.677131) (1.073570,7.680359) (1.078700,7.683786) (1.083753,7.687449) (1.088726,7.691428) (1.093615,7.695896) (1.098417,7.701229) (1.103128,7.707613) (1.107745,7.713184) (1.112266,7.718912) (1.116687,7.724960) (1.121004,7.731254) (1.125216,7.737727) (1.129319,7.744314) (1.133310,7.750953) (1.137187,7.757580) (1.140947,7.764126) (1.144587,7.770518) (1.148105,7.776674) (1.151499,7.782496) (1.154765,7.787865) (1.157903,7.792626) (1.160909,7.796570) (1.163782,7.799390) (1.166520,7.800595) (1.169121,7.799287) (1.171582,7.795499) (1.173903,7.792740) (1.176082,7.790957) (1.178117,7.789932) (1.180007,7.789494) (1.181751,7.789505) (1.183347,7.789851) (1.184794,7.790439) (1.186092,7.791188) (1.187239,7.792030) (1.188235,7.792907) (1.189079,7.793768) (1.189770,7.794570) (1.190308,7.795272) (1.190692,7.795843) (1.190923,7.796252) (1.191000,7.796475)};
\draw[blue!75!black,very thick] plot coordinates {(0.741800,0.209205) (0.741877,0.315828) (0.742108,0.407896) (0.742492,0.491712) (0.743030,0.570069) (0.743721,0.644521) (0.744565,0.716052) (0.745561,0.785342) (0.746708,0.852892) (0.748006,0.919089) (0.749453,0.984252) (0.751049,1.048648) (0.752793,1.112517) (0.754683,1.176078) (0.756718,1.239546) (0.758897,1.303135) (0.761218,1.367071) (0.763679,1.431607) (0.766280,1.497031) (0.769018,1.563329) (0.771891,1.626687) (0.774897,1.687326) (0.778035,1.746320) (0.781301,1.804367) (0.784695,1.861999) (0.788213,1.919634) (0.791853,1.975054) (0.795613,2.027651) (0.799490,2.078199) (0.803481,2.127206) (0.807584,2.175030) (0.811796,2.221943) (0.816113,2.268154) (0.820534,2.313835) (0.825055,2.359132) (0.829672,2.404171) (0.834383,2.449069) (0.839185,2.493934) (0.844074,2.538874) (0.849047,2.583997) (0.854100,2.629417) (0.859230,2.675259) (0.864434,2.721647) (0.869707,2.767571) (0.875047,2.812034) (0.880449,2.855292) (0.885911,2.897644) (0.891427,2.939329) (0.896995,2.980544) (0.902610,3.021463) (0.908269,3.062246) (0.913968,3.102998) (0.919703,3.143526) (0.925470,3.183885) (0.931265,3.224193) (0.937084,3.264576) (0.942923,3.304901) (0.948778,3.344911) (0.954645,3.384652) (0.960521,3.424171) (0.966400,3.463515) (0.972279,3.502732) (0.978155,3.541874) (0.984022,3.580991) (0.989877,3.620104) (0.995716,3.659261) (1.001535,3.698518) (1.007330,3.737843) (1.013097,3.777208) (1.018832,3.816562) (1.024531,3.855719) (1.030190,3.894625) (1.035805,3.933150) (1.041373,3.971204) (1.046889,4.008520) (1.052351,4.045165) (1.057753,4.081235) (1.063093,4.116820) (1.068366,4.152007) (1.073570,4.186886) (1.078700,4.221557) (1.083753,4.256135) (1.088726,4.290764) (1.093615,4.325648) (1.098417,4.361102) (1.103128,4.397432) (1.107745,4.434002) (1.112266,4.469931) (1.116687,4.505122) (1.121004,4.539631) (1.125216,4.573508) (1.129319,4.606794) (1.133310,4.639529) (1.137187,4.671747) (1.140947,4.703485) (1.144587,4.734777) (1.148105,4.765662) (1.151499,4.796184) (1.154765,4.826395) (1.157903,4.856367) (1.160909,4.886196) (1.163782,4.916032) (1.166520,4.946117) (1.169121,4.976914) (1.171582,5.008335) (1.173903,5.038371) (1.176082,5.067052) (1.178117,5.094499) (1.180007,5.120802) (1.181751,5.146030) (1.183347,5.170239) (1.184794,5.193473) (1.186092,5.215768) (1.187239,5.237155) (1.188235,5.257659) (1.189079,5.277304) (1.189770,5.296108) (1.190308,5.314089) (1.190692,5.331264) (1.190923,5.347649) (1.191000,5.363257)};
\draw[black!75,very thick] plot coordinates {(1.191000,5.363257) (1.195045,5.378013) (1.199091,5.392946) (1.203136,5.408053) (1.207182,5.423326) (1.211227,5.438758) (1.215273,5.454341) (1.219318,5.470066) (1.223364,5.485923) (1.227409,5.501900) (1.231455,5.517987) (1.235500,5.534171) (1.239545,5.550438) (1.243591,5.566774) (1.247636,5.583166) (1.251682,5.599598) (1.255727,5.616055) (1.259773,5.632523) (1.263818,5.648987) (1.267864,5.665431) (1.271909,5.681842) (1.275955,5.698204) (1.280000,5.714505)};
\foreach \x/\y in {.7418/7.566653,1.191/7.796475}{
\draw[teal!80!black,thick,fill=white] (\x,\y) circle (1.85pt);}
\foreach \x/\y in {.7418/.209205,1.191/5.363257}{
\fill[blue!75!black] (\x,\y) circle (1.9pt);}
\node[teal!80!black] at (.948,6.45) {$B/\hbar^2$};
\node[blue!75!black] at (1.086,1.65) {$(3M_0)^{2/3}/\hbar^2$};
\end{tikzpicture}
\end{center}

Along the black portions of the graph the 2 curves coincide. At the roton minimum the new shell has vanishing thickness but a substantial radius. The jump of the upper curve is about $7.36$ inverse square Angstroms. At the maxon the inner gap closes and the upper curve drops by about $2.43$ in the same units.

\subsection*{Inverting the conductance}

The Bose kernel in $G$ is the one in the heat capacity. There is a change of measure, from $dM_0(e)$ to $B(e)\,de$, and the 2 measures give quite different information.

\begin{thm}\label{ballistic}
For an admissible dispersion as above, on a fixed momentum domain, the exact data
\[
 C_V(T),\qquad \rho_n(T),\qquad G(T),\qquad T=T_0/n,\quad n=1,2,\ldots
\]
determine the whole curve for any $T_0>0$. In particular they determine $M_2$ and the cubic current coefficient.
\end{thm}
\begin{proof}
Write $\beta_0=1/(k_BT_0)$ and set
\[
 K(s)=\int_0^\infty e^2\exp(-se)B(e)\,de .
\]
Expanding the Bose factor and using the bound on $B$ gives
\[
 \frac{4G(T)}{A k_B\beta^2}=\sum_{l\geq1}lK(l\beta),
 \qquad K(s)\leq\frac{72}{v_*^2s^5}.
\]
Thus the same absolutely convergent inversion as in Theorem \ref{mob} gives
\[
 K(\beta)=\frac4{A k_B\beta^2}
 \sum_{r\geq1}\frac{\mu(r)}r G(T/r).
\]
In particular we know $K(n\beta_0)$ for every $n\geq1$. These are the moments of orders $n-1$ of the image of $e^2\exp(-\beta_0 e)B(e)\,de$ under $e\mapsto\exp(-\beta_0 e)$. This finite measure on $[0,1]$ is determined by its moments. We recover $B$ almost everywhere, hence also its one-sided limits.

By Theorem \ref{haus} the other measurements give $M_0,M_1$. Fix an energy with an initial interval and a shell, and use $m=M_0(e)$ and $y=M_1(e)$ as in Section 5. Along the family of solutions of these 2 equations the ballistic measurement gives
\[
 B(e)=f(u)+f(u+h(u))+f(m+h(u)),\qquad f(x)=(3x)^{2/3}.
\]
By Lemma \ref{fiber}, $h(u)$ is strictly increasing, so each of the 3 terms increases strictly. This gives a unique $u$, which can be found by bisection. The same argument applies on the half-line by the extension in Section 5.

An initial interval alone is recognized by $y=F_1(m)$ and its endpoint is $(3m)^{1/3}$. Thus the sublevels agree up to null sets for almost every energy. Different continuous curves would differ strictly on a momentum interval, with a whole interval of energies separating them there. This proves uniqueness.
\end{proof}

We can quantify this last step on precisely the families giving the ambiguity in Theorem \ref{freedom}. Take 2 curves with the same $M_0,M_1$ and denote quantities for the second curve by a tilde. At a common 3-branch energy the 3 radii move in the same direction. Consequently
\[
 \sum_{i=1}^3 |p_i^2-\widetilde p_i^2|=|B(e)-\widetilde B(e)|.
\]
For any upper bound $P$ on the 6 radii we deduce
\[
 D(A_e,\widetilde A_e)\leq \frac P2 |B(e)-\widetilde B(e)|,\qquad
 |M_2(e)-\widetilde M_2(e)|\leq\frac{P^5}2|B(e)-\widetilde B(e)|.
\]
Indeed the symmetric difference is covered by the intervals joining corresponding endpoints, and in the variable $t=p^2$ the volume element is $\sqrt t\,dt/2$. Multiplication by $p^4$ gives the second estimate. We may take $P=e/v_*$ with a common lower speed bound. These estimates start with errors in $B$. The inversion of the temperature measurements is still a moment problem.

\subsection*{More than one minimum}

Suppose there are $q$ local minima, with alternating strictly monotone branches starting and ending with an increasing branch. Keep the assumptions at the origin and at infinity, the same regularity, and the bound $E(p)\geq v_*p$. In the bounded case suppose the last energy is above all the local maxima. The calculation of $G$ still applies, with $3$ replaced by $N=2q+1$ in the bound on $B$.

\begin{prop}\label{ballisticmany}
For $q\geq1$ any $N-1$ distinct functions among $M_0,M_1,\ldots$, together with $B$, determine the dispersion on its prescribed domain. Thus, with the ideal conductance available, the highest order of the relative current needed at the temperatures $T_0/n$ drops from $4q-1$ to $4q-3$.
\end{prop}
\begin{proof}
Compare 2 different sublevels at an energy away from all turning values and cutoff energies, with the same $N-1$ chosen moments. A full interval maximizes each chosen moment strictly up to null sets, so we consider 2 sets $X,Y$ each starting at $0$ and ending before the cutoff. Each has at most $N$ positive endpoints.

The function $g=1_X-1_Y$ must change sign at least $N-1$ times, ignoring the intervals where it vanishes. Otherwise the argument of Proposition \ref{anypowers} supplies a combination of the chosen powers of $p^2$ agreeing in sign with $g$. Its integral against $g(p)p^2dp$ would be strictly positive, contrary to the moment equalities.

List all the endpoints together, counting a common endpoint twice. The intervals on which the indicators differ run from the 1st to the 2nd entry, from the 3rd to the 4th, and so on. There must therefore be exactly $2N$ entries, giving $N$ intervals of positive length with alternating signs. Suppose the first endpoint belongs to $X$. Between consecutive intervals of disagreement both indicators must change value, so one endpoint of each set intervenes. Thus after each odd entry we have passed one more endpoint of $X$ than of $Y$, and after each even entry we have passed at least as many of $X$ as of $Y$.

In particular the $i$-th endpoint of $X$ never exceeds the $i$-th endpoint of $Y$, with strict inequality for the first. The sum of the squares is strictly smaller for $X$. This proves the assertion about $B$. For the consecutive choice starting at $M_0$, Theorem \ref{haus} shows that $M_{N-2}$ uses the derivative of order $2(N-2)$ of the potential, hence order $2N-5$ of the current.
\end{proof}

In particular, $M_1,M_2,B$ suffice in the case of helium. This proves the last assertion of Theorem \ref{introF}. The transmission assumption matters in this argument. For instance, Adamenko, Nemchenko and Tanatarov \cite{ANT} describe phonons and rotons crossing an interface between helium and a solid. In the flux incident from helium one must weight each direction by its transmission probability. If this probability on branch $i$ is $D_i(e,s)$, with $s$ the squared momentum parallel to the interface, the angular integration replaces $B$ by
\[
 B_D(e)=\sum_i\int_0^{p_i^2}D_i(e,s)\,ds .
\]
Indeed $s=p_i^2(1-t^2)$ on the incident hemisphere. For $3$ branches and known, temperature independent weights strictly positive on the relevant intervals, the same bisection works, since all 3 upper limits increase together. An unknown transmission law gives another inverse problem.

\subsection*{Stability with the additional measurement}

The argument with signs has a useful quantitative consequence. It explains a difference between the moment supplied by the cubic current and the weight supplied by heat transport. The latter counts both sides of a narrow shell with the same sign. We continue to use fixed momentum units.

\begin{thm}\label{ballisticbound}
At a common regular energy away from the cutoff values, let $X,Y$ be the sublevels of $2$ curves as in Proposition \ref{ballisticmany}, in the same domain. Take $P$ large enough to contain both sublevels in $[0,P]$. Put
\[
 b=|B_X-B_Y|,\qquad
 \delta=\max_{0\leq j\leq N-2}|M_j(X)-M_j(Y)|.
\]
Then the following bound holds for every odd $N=2q+1\geq3$,
\[
 D(X,Y)\leq\max\left\{\delta,\frac P2 b,
 \left([2P(1+P^2)]^{N-2}\delta\right)^{1/(N-1)}\right\}.
\]
In particular for $N=3$ we obtain a square root estimate, and its exponent is optimal even for $b=0$.
\end{thm}
\begin{proof}
If one sublevel fills the domain the difference has constant sign, so $D\leq\delta$. Otherwise, if there are $N-1$ changes of sign, the ordering argument in Proposition \ref{ballisticmany} shows that all corresponding endpoints move in the same direction. Covering the symmetric difference by the intervals between these endpoints gives $D\leq Pb/2$ as before.

There remain at most $N-2$ changes of sign. Choose a polynomial in $t=p^2$ of degree $N-2$ whose sign agrees with the difference on its support, using one root between successive opposite signs and padding with roots at zero. Choose the leading coefficient to be $1$ or $-1$. As in Theorem \ref{sharp}, Lemma \ref{compress} and the sum of the absolute coefficients give
\[
 \frac{D^{N-1}}{(2P)^{N-2}}\leq(1+P^2)^{N-2}\delta .
\]

For sharpness take a fixed $a>0$ and use the following endpoints in the variable $t$, with $h>0$ small,
\[
 X:\quad a,\ a+2h,\ a+4h,\qquad
 Y:\quad a+h,\ a+2h,\ a+3h .
\]
Both sets begin at $0$. The sums of their endpoints in $t$ coincide. The difference of the indicators is $-1$ on $[a,a+h]$ and $1$ on $[a+3h,a+4h]$, up to endpoints, and vanishes elsewhere. Thus $D\sim\sqrt a\,h$, whereas each moment difference is $O(h^2)$ by the mean value theorem for $t^j\sqrt t/2$ near $a$. These triples are possible at a regular energy. For example, on a sufficiently large fixed domain start with a smooth curve having $3$ regular crossings and reparametrize momentum by an increasing smooth diffeomorphism taking the prescribed radii to those crossings.
\end{proof}

The exponent improves from $1/3$ to $1/2$ in the problem with 3 endpoints. This concerns the errors at one energy, after inversion of the thermal data. It gives no comparison of the experimental errors in measuring $G$ and $\chi_3$.

\subsection*{Selecting transverse momenta}

There is a way of obtaining all the moments by linear measurements alone in a larger class of ideal experiments. Suppose we could choose the transmission as a function of $s$ independently of the branch. For example, fix $\lambda>0$ with units of inverse squared momentum and take the $N$ transmission laws
\[
 D_l(s)=\exp(-l\lambda s),\qquad 1\leq l\leq N .
\]
Each gives a known kernel in the angular integral and a different unknown weight $B_l$ in the energy integral. It is the latter weight which we recover from the thermal data.

\begin{prop}
For a dispersion as in Proposition \ref{ballisticmany}, the $N$ conductances corresponding to these transmission laws at all $T_0/n$ determine the entire dispersion. No equilibrium moments have to be supplied.
\end{prop}
\begin{proof}
Since $0\leq B_l\leq B$, the inversion in Theorem \ref{ballistic} gives each $B_l$ almost everywhere. At a common regular energy take the list of all positive solutions of $E(p)=e$, padded with zeros to length $N$. The angular integration gives
\[
 B_l(e)=\sum_{i=1}^N\frac{1-\exp(-l\lambda p_i^2)}{l\lambda}.
\]
Thus $N-l\lambda B_l(e)$ is the $l$-th power sum of the $N$ numbers $\exp(-\lambda p_i^2)$. Newton's identities give the monic polynomial with precisely these roots, counted with multiplicity. Discard its roots equal to $1$ and take logarithms to find the positive momenta. For energies above a finite cutoff energy the list is empty and the sublevel is full. At all other regular energies we recover the sublevel by alternating membership from the origin. Continuity finishes the proof.
\end{proof}

This example specifies what the angular dependence alone could accomplish. It assumes that the same prescribed law applies at each temperature and to every incident branch. The realization of such a family of filters in helium is open.

\section{A nonlinear resonator}\label{resonatorsection}

Suppose that an oscillation slows down a little when we increase its amplitude. How do we know whether the change comes from the liquid or from the spring? The experiment of Hess \cite{Hess}, discussed in Section 7, suggests looking at this question. We will consider an idealized resonator and ask what we gain by recording the shape of the oscillation as well as its period.

Imagine 2 chambers connected by a short channel of cross section $\sigma$. Write $q$ for the mass transferred from one chamber to the other, counted from equilibrium, and $v$ for the superfluid velocity in the channel, positive in the direction of transfer. We assume a uniform flow, with the normal component at rest. At the prescribed temperature and density the mass balance reads
\[
 \frac{dq}{dt}=\sigma j(v),\qquad
 j(v)=\rho_s v-\chi_3 v^3+O(v^5).
\]
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[blue!5] (0,0)--(3.5,0)--(3.5,.75)--(6.6,.75)--(6.6,0)--(10.1,0)--(10.1,2.4)--(6.6,2.4)--(6.6,1.65)--(3.5,1.65)--(3.5,2.4)--(0,2.4)--cycle;
\draw[thick,black!75] (0,0)--(3.5,0)--(3.5,.75)--(6.6,.75)--(6.6,0)--(10.1,0)--(10.1,2.4)--(6.6,2.4)--(6.6,1.65)--(3.5,1.65)--(3.5,2.4)--(0,2.4)--cycle;
\node at (1.75,1.2) {$M-q$};
\node at (8.35,1.2) {$M+q$};
\draw[->,very thick,blue!75!black] (3.85,1.2)--(6.25,1.2);
\node[above,blue!75!black] at (5.05,1.65) {$v$};
\node[below] at (5.05,.75) {$v_n=0$};
\end{tikzpicture}
\end{center}

The arrow fixes the positive direction of $v$ and $M$ denotes the mass in either chamber at equilibrium. Thus $q$ is a mass, whereas $\sigma j(v)$ is the mass passing through the channel per unit time.

The chambers supply a restoring force. We take them to be identical and assume that $dv/dt$ is an odd function of $q$ beginning with $-Kq$, with $K>0$. We neglect dissipation and follow a free oscillation. Put
\[
 \omega_0^2=K\sigma\rho_s,\qquad \tau=\omega_0t,\qquad z=\frac{Kq}{\omega_0}.
\]
Thus $z$ has the units of velocity. In a fixed velocity unit our equations become
\[
 v'=-f(z),\qquad z'=g(v),\qquad
 f(z)=z+\eta z^3+O(z^5),\qquad
 g(v)=\frac{j(v)}{\rho_s}=v-\alpha v^3+O(v^5),
\]
where the prime means differentiation in $\tau$. We assume that $f,g$ are odd and of class $C^5$ near zero. We want to find $\alpha=\chi_3/\rho_s$ without knowing the cubic coefficient $\eta$ of the restoring force.

\subsection*{At the maximum of the velocity}

Start the motion at $v(0)=a>0$, $z(0)=0$. There is an instant at which the whole nonlinear part of the spring disappears from our calculation. Indeed
\[
 v''=-f'(z)g(v),\qquad -v''(0)=g(a).
\]
At this instant the velocity is at a local maximum for small $a$. Thus by measuring the curvature of the velocity trace at its maximum we could in principle read off the current at every small velocity. The difficulty with this prescription is that it asks for 2 differentiations of the data.

Instead let $\Omega$ be the angular frequency in the time $\tau$, write $\theta=\Omega\tau$ and denote by $u(\theta)$ the velocity over a period. We use 2 ordinary integrals
\[
 V=\frac1\pi\int_0^{2\pi}u(\theta)\cos\theta\,d\theta,\qquad
 H=\frac1\pi\int_0^{2\pi}u(\theta)\cos(3\theta)\,d\theta.
\]
In particular $H$ has a sign, fixed by our choice of the origin of time.

\begin{thm}\label{resonator}
For the resonator above the small motions are periodic. Their frequency and third harmonic satisfy
\[
 \Omega=1-\frac38(\alpha-\eta)V^2+O(V^4),\qquad
 H=-\frac{\alpha+3\eta}{32}V^3+O(V^5).
\]
In particular the combination
\[
 -2\,\frac{\Omega-1}{V^2}-8\,\frac{H}{V^3}
 =\frac{\chi_3}{\rho_s}+O(V^2)
\]
eliminates the unknown cubic term of the spring.
\end{thm}

\begin{proof}
The conserved quantity
\[
 \int_0^v g(x)\,dx+\int_0^z f(x)\,dx
\]
has a strict minimum at the origin, with quadratic part $(v^2+z^2)/2$. Its small positive levels are closed curves since the radial derivative is positive on each small punctured ray. On the curve through $(a,0)$ the angular velocity is
\[
 \frac{vg(v)+zf(z)}{v^2+z^2}=1+O(a^2).
\]
This gives periodicity and $\Omega=1+O(a^2)$. Reversing time and changing the sign of $z$ gives the same solution, so $u$ is even.

In the variable $\theta$ the equations differ from those of a uniform rotation by $O(a^3)$ along this orbit. Integrating the error against the rotation matrix over $[0,2\pi]$ gives
\[
 u(\theta)=a\cos\theta+O(a^3),\qquad
 z(\theta/\Omega)=a\sin\theta+O(a^3).
\]
In particular $V=a+O(a^3)$ and we can use $V$ in place of $a$ on the right. From the equation for $v''$ we now obtain, uniformly over the period,
\[
 \begin{split}
 \Omega^2 u''(\theta)+u(\theta)
 &=V^3\big(\alpha\cos^3\theta-3\eta\cos\theta\sin^2\theta\big)+O(V^5)\\
 &=\frac{V^3}4\big(3(\alpha-\eta)\cos\theta
                 +(\alpha+3\eta)\cos(3\theta)\big)+O(V^5).
 \end{split}
\]
The first and third cosine coefficients on the left are $(1-\Omega^2)V$ and $(1-9\Omega^2)H$. This gives both expansions and the stated cancellation.
\end{proof}

For example, when $\alpha=\eta$ the quadratic frequency shift vanishes altogether. The third harmonic is then $-\alpha V^3/8$ to leading order. A measurement of the period alone would miss this effect.

\subsection*{How small an amplitude?}

Using a smaller velocity reduces the error from the neglected terms in the current. At the same time it makes the third harmonic harder to see. We give an estimate which also allows us to replace the integrals by a small number of observations.

\begin{prop}\label{resonatorerror}
Take $m\geq7$ measurements at the phases $\theta_k=2\pi k/m$, $0\leq k<m$, with velocity errors at most $\varepsilon$. Compute $\widehat V,\widehat H$ by replacing the integrals with the corresponding sums with weight $2/m$. If $|\widehat\Omega-\Omega|\leq\delta$, then
\[
 \left|-2\,\frac{\widehat\Omega-1}{\widehat V^2}
       -8\,\frac{\widehat H}{\widehat V^3}-\frac{\chi_3}{\rho_s}\right|
 \leq C(T)\left(V^2+\frac{\delta}{V^2}+\frac{\varepsilon}{V^3}\right)
\]
for sufficiently small $V>0$ and $\varepsilon\leq V/8$, uniformly in $m$.
\end{prop}

\begin{proof}
Subtract $V\cos\theta+H\cos(3\theta)$ from $u$ and call the difference $r$. The equation in the proof above gives $\Omega^2r''+r=O(V^5)$. Since $r'(0)=0$, variation of constants gives
\[
 r(\theta)=r(0)\cos(\theta/\Omega)+O(V^5)
\]
on $[0,2\pi]$. Its first cosine coefficient vanishes, and that of $\cos(\theta/\Omega)$ tends to $1$. Thus $r=O(V^5)$ uniformly. The sums are exact on the 2 displayed harmonics by discrete orthogonality. Both coefficient errors are therefore bounded by $2\varepsilon+O(V^5)$.

In particular $\widehat V\geq V/2$. Changing the numerators costs at most a constant times $\delta/V^2+\varepsilon/V^3+V^2$. Since $\Omega-1=O(V^2)$ and $H=O(V^3)$, changing the denominators costs $O(\varepsilon/V+V^4)$. Theorem \ref{resonator} gives the result.
\end{proof}

For small errors one can take $V$ of order $\max(\delta^{1/4},\varepsilon^{1/5})$, giving an error of order $\delta^{1/2}+\varepsilon^{2/5}$. The constants can be taken uniform over a temperature interval with common $C^5$ bounds on a fixed neighborhood of zero in the scaled equations. To recover $\chi_3$ we need in addition a measurement of $\rho_s$. The small amplitude frequency enters the calibration of $\Omega$, and an error in the phase of a sample contributes to its velocity error.

\subsection*{What must be calibrated?}

There is an instructive difficulty even with a perfect clock. Suppose the instrument reports $v+\kappa v^3+O(v^5)$ in place of $v$. The measured fundamental changes by $3\kappa V^3/4+O(V^5)$ and the third harmonic by $\kappa V^3/4+O(V^5)$. The limiting answer becomes $\alpha-2\kappa$. An independent calibration of the velocity to cubic order is therefore essential.

\subsection*{Which current have we measured?}

There is a second calibration problem, this time in the liquid. The cancellation in Theorem \ref{resonator} removes the spring coefficient for any instantaneous odd current law of the indicated regularity. It returns the cubic coefficient \emph{along the path of the experiment}. For a discussion of thermal effects in actual helium resonators, including the motion of the normal fluid, see Backhaus et al.\ \cite{Back}.

First keep $\rho$ fixed. The entropy per unit volume is now
\[
 S(T,\rho,w)=\partial_T\Phi(T,\rho,w)
 =S(T,\rho,0)+\frac12(\partial_T\rho_n)w^2+O(w^4).
\]
Here we display $T$ in place of $\beta$ as an argument of the potential. With the normal fluid at rest there is no entropy flux in the ideal nondissipative equations of Section 3. In a thermally insulated channel this suggests holding $S$ fixed. The opposite limit is good thermal contact with a bath at fixed $T$. Our 2 calculations are local and assume instantaneous equilibration.

Write $\chi_3^S(T)$ for the cubic coefficient of $j_0$ when $S$ and $\rho$ are fixed at their values at $(T,\rho,0)$. Thus for the channel with $w=-v$ the total current is $\rho_s v-\chi_3^S v^3+O(v^5)$ along this path. The correction need not be small.

\begin{thm}\label{entropybound}
For an admissible dispersion at fixed density and any $T>0$ we have
\[
 \chi_3^S=\chi_3-\frac{T(\partial_T\rho_n)^2}{2C_V},\qquad
 -\frac23<\frac{\chi_3^S}{\chi_3}<1 .
\]
Both constants are optimal over smooth admissible dispersions, even on a common bounded momentum interval.
\end{thm}
\begin{proof}
Since $S_T=C_V/T>0$, the temperature on the constrained path is
\[
 T(w)=T-\frac{T\,\partial_T\rho_n}{2C_V}w^2+O(w^4).
\]
Insert this in $\rho_n(T(w))w+\chi_3(T(w))w^3+O(w^5)$. This gives the identity, which only uses the thermodynamic potential and its derivatives.

For the bounds put $x=\beta E(p)$, $f=1/(\exp x-1)$, $g=f(1+f)$ and $h=1+2f$. Define
\[
 I_0=\int p^2 x^2 g\,dp,\quad
 I_1=\int p^4 g(xh-1)\,dp,\quad
 I_2=\int p^6 g(1+6g)\,dp .
\]
Differentiation of the integral for $\rho_n$ at fixed dispersion gives
\[
 C_V=A k_B I_0,\qquad
 \partial_T\rho_n=\frac{A\beta}{3T}I_1,\qquad
 \chi_3=\frac{A\beta^3}{30} I_2 .
\]
In particular $\chi_3^S/\chi_3=1-5I_1^2/(3I_0I_2)$. Since $h=\coth(x/2)>1/x$ and $h^2=1+4g$, Cauchy-Schwarz gives
\[
 0<I_1^2\leq I_0\int p^6g(h-1/x)^2\,dp<I_0I_2 .
\]
This proves the strict inequalities.

To see sharpness we must allow for the acoustic part of the curve. Use units with $\beta=1$ and put
\[
 D(p)=1+(p-2)^2(p+1/4),\qquad 0\leq p\leq3 .
\]
This polynomial starts at $2$, has its local maximum at $1/2$, its minimum at $2$ and ends above the local maximum. Choose a smooth weakly decreasing cutoff $\psi$ on $[0,\infty)$, with $\psi(0)=1$, $\psi'(0)<0$ and $\psi=0$ from $1$ onwards. For $\gamma>0$ put
\[
 d=\exp(-\gamma L),\qquad E_L(p)=L\big(D(p)-2\psi(p/d)\big).
\]
For large $L$ this is admissible, since the cutoff only strengthens the increase on the initial branch. On $[0,d]$ the energy is bounded above and below by positive multiples of $Lp/d$. Substitution of $u=Lp/d$ shows that the contributions to $I_0,I_1,I_2$ have respective orders
\[
 (d/L)^3,\qquad (d/L)^5,\qquad (d/L)^7 .
\]
Indeed near $u=0$ the singular factors $g$ and $g(1+6g)$ cost at most $u^{-2}$ and $u^{-4}$ respectively, and for large $u$ there is exponential decay. Restricting to $1\leq u\leq2$ gives the lower bounds.

On $[d,3]$ the Gaussian argument of Proposition \ref{roton} gives the respective equivalents
\[
 \sqrt{\frac{4\pi}{9L}}\exp(-L)
 \left(2^2 L^2,\ 2^4 L,\ 2^6\right).
\]
For $\gamma=1$ these dominate all 3 integrals, giving $I_1^2/(I_0I_2)\to1$. For $\gamma=1/4$ only $I_0$ is dominated by the acoustic part, giving $I_1^2/(I_0I_2)\to0$. This proves both optimality assertions.
\end{proof}

By continuity in $\gamma$ every intermediate ratio occurs. The limiting argument varies the spectrum. For a \emph{fixed} admissible curve at sufficiently low temperature the acoustic contribution dominates instead. For the linear law of Section 2 we can even keep the full dependence on $w$. At initial temperature $T$ we obtain
\[
 T(w)=T(1-w^2/c^2)^{2/3},\qquad
 j_0(T(w),w)=\rho_n(T)w(1-w^2/c^2)^{-1/3}.
\]
Thus $\chi_3^S/\chi_3=1/9$. This is the low temperature limit for each fixed admissible curve, by the rescaling of Section 2 applied to the 3 integrals above. If we keep only a neighborhood of a nondegenerate roton minimum in all 3 integrals, the same Gaussian calculation gives $-2/3$ in the limit. The entropy constraint must be imposed on the whole liquid before interpreting either number.

\subsection*{Recovering the isothermal coefficient}

The change of sign might suggest that the inverse problem has become more difficult. There is a simple reason why we lose no information with exact data.

\begin{cor}\label{entropyrecovery}
The data $C_V,\rho_n,\chi_3^S$ at $T_0/n$, $n\geq1$, determine the admissible dispersion on a prescribed momentum domain. In fact if $2$ dispersions have the same $C_V$ and $\rho_n$ on the sequence $T_0/n$, then
\[
 \widetilde\chi_3^S-\chi_3^S=\widetilde\chi_3-\chi_3
\]
at every positive temperature.
\end{cor}
\begin{proof}
Theorem \ref{haus} gives $M_0,M_1$, hence $C_V,\rho_n$ and $\partial_T\rho_n$ at every temperature by the direct integrals. The subtracted terms in Theorem \ref{entropybound} therefore coincide. Adding back this common correction at the sample temperatures gives the data of Theorem \ref{recovery}.
\end{proof}

The negative result of Theorem \ref{gaplower} also survives if we measure both cubic coefficients. Indeed the bound on the complex disk in that proof applies to $\partial_T\partial_e K_1$ as well. Thus the differences of $\partial_T\rho_n$ are exponentially small uniformly in $0<T\leq T_0$. On our uniform class, $C_V\geq cT^3$ and $|\partial_T\rho_n|\leq CT^3$. For the first bound keep $0\leq p\leq c'T$ with $c'$ small, and for the second rescale $p$ by $T$ in $I_1$, using the common linear lower bound. On this range the function $(x,y)\mapsto Ty^2/(2x)$ has bounded derivatives throughout the cone $x>0$, $|y|\leq C'x$. Hence the differences in the entropy correction are exponentially small too.

There is even a direct way to compute the derivative from the normal density readings. Set $F(s)=\rho_n(T_0/s)/s$ for $s>0$. By the Bose expansion in Section 4 we have $F(s)=\int_0^1 x^{s-1}d\nu(x)$, where $\nu$ is the sum over $l\geq1$ of the images of
\[
 \frac{A\beta_0}3 l\exp(-l\beta_0 e)\,dM_1(e)
 \quad\hbox{under}\quad x=\exp(-l\beta_0 e).
\]
It has finite mass $F(1)$. Expanding $-\log x$ in powers of $1-x$ gives
\[
 -F'(n)=\sum_{k\geq1}\frac1k\sum_{j=0}^k(-1)^j\binom{k}{j}F(n+j),
 \qquad
 \partial_T\rho_n(T_0/n)=-\frac{n^2}{T_0}\big(F(n)+nF'(n)\big).
\]
The inner sums are integrals of $x^{n-1}(1-x)^k$, so monotone convergence applies. For $0<a<n$ one can differentiate under the integral using $F(a)$. Cutting the series after $m$ terms and allowing errors at most $\delta$ in the readings costs at most
\[
 C_{a,n} F(a)m^{-(n-a)}+2^{m+1}\delta
\]
in $F'(n)$. Indeed $x^{n-a}(1-x)^k\leq((n-a)/k)^{n-a}$ and the sum of the binomial coefficients is $2^k$. For instance we can use $a=1/2$ and $m$ the integer part of $\log(1/\delta)/(2\log 2)$ in fixed units. This avoids numerical differentiation of an interpolated temperature curve.

\subsection*{Allowing the density to change}

Consider a separate, steady example. Use the potential per volume
\[
 {\cal F}=F_0-\Phi(T,\rho,w),\qquad
 \mu=\partial_\rho{\cal F},\qquad P=\rho\mu-{\cal F},
\]
with smooth density dependence. Suppose the normal component is at rest, $T$ is fixed, and we prescribe the Bernoulli condition $\mu+v^2/2=\mu(T,\rho,0)$ along a streamline. Write $\rho(v)=\rho+bv^2+O(v^4)$. Then
\[
 b\,\partial_\rho\mu+\frac12(1-\partial_\rho\rho_n)=0,\qquad
 b=-\frac{\rho\,\partial_\rho\rho_s}{2a_T},
\]
where $a_T=\rho\,\partial_\rho\mu$ at rest as in Section 3. Thus the cubic coefficient in $j(v)=\rho_sv-\chi_3^{T,B}v^3+O(v^5)$ becomes
\[
 \chi_3^{T,B}=\chi_3+\frac{\rho}{2a_T}(\partial_\rho\rho_s)^2 .
\]
In fact the total pressure change is $-\rho_s v^2/2+O(v^4)$. Dividing it by $a_T$ to find the density change would miss the term $(\rho_n-\rho\partial_\rho\rho_n)v^2/2$ in $P$ at fixed $T,\rho$.

The same calculation works at fixed entropy density. Take the partial Legendre transform $\mathcal F+TS$ with $S=-\mathcal F_T$. Its derivatives in $\rho,w$ are still $\mu,-j_0$ at the corresponding state. Its quadratic term in $w$ is $-\rho_n w^2/2$ and its quartic term is $-\chi_3^S w^4/4$. Thus imposing the same constant Bernoulli quantity gives
\[
 \chi_3^{S,B}=\chi_3^S+
 \frac{((\partial_\rho\rho_s)_S)^2}{2(\partial_\rho\mu)_S},
 \qquad (\partial_\rho\mu)_S=\frac{a_T}{\rho}
              +\frac{T(\partial_\rho S)^2}{C_V}>0 .
\]
Here $\partial_\rho S$ on the right is at fixed $T$. Keeping entropy per unit mass fixed would be a different condition.

Both examples need information at neighboring densities. A steady Bernoulli condition is an additional hypothesis and does not follow from the oscillator equations. A phase lag in heat exchange or a nonuniform velocity in the channel would also require its own dynamics. Applying the harmonic calculation to the experiment of Hess \cite{Hess} would require a model of that instrument and a measurement of the signed harmonic as well as the frequency shift.

\section{Distinguishing 2 spectra}

Suppose that we have 2 candidates for the spectrum of the liquid. They agree near the origin, the maxon and the roton. Even a very good local measurement of the roton mass will leave us undecided. How accurately must we measure the conductance or the cubic coefficient in order to choose between them?

\subsection*{2 curves with the same heat capacity and normal density}

We return to the piecewise cubic of Section 7. We will preserve $C_V$ and $\rho_n$ at every temperature by preserving the first 2 moments at every energy. We again work with wave numbers in inverse Angstroms, energies in meV and moments in wave number units. For $0.8\leq e\leq1.1$ put
\[
 x=k_1^3/3,\quad y=k_2^3/3,\quad z=k_3^3/3,\qquad
 u=0.003\sin^2\left(\pi\frac{e-0.8}{0.3}\right).
\]
Outside this interval we leave the dispersion unchanged. Within the interval we replace the volume coordinates by
\[
 \widetilde x=x+u,\qquad \widetilde y=y+u+v,\qquad \widetilde z=z+v.
\]
Thus $x-y+z$ stays fixed. We choose $v$ by keeping $F_1(x)-F_1(y)+F_1(z)$ fixed as well, where $F_1(t)=(3t)^{5/3}/5$. This is the bisection of Section 5. At $e=0.95$ for instance the change is
\[
 (0.62006,1.60714,2.15824)\quad\longrightarrow\quad
 (0.62777,1.60953,2.15892)
\]
in the 3 wave numbers. Here are the displacements, magnified by a factor of $1000$ in these units.
\begin{center}
\begin{tikzpicture}[x=29cm,y=.39cm,font=\small]
\draw[->] (.8,0)--(1.13,0) node[right] {$e$ (meV)};
\draw[->] (.8,0)--(.8,9.45);
\foreach \x in {0.8,0.85,0.9,0.95,1,1.05,1.1}{\draw (\x,0)--(\x,-.15) node[below] {\x};}
\foreach \y in {2,4,6,8}{\draw[gray!25] (.8,\y)--(1.1,\y);\node[left] at (.8,\y){\y};}
\draw[blue!72!black,very thick] plot coordinates {(0.800,0.000000) (0.805,0.032773) (0.810,0.128868) (0.815,0.284468) (0.820,0.495175) (0.825,0.756086) (0.830,1.061870) (0.835,1.406847) (0.840,1.785072) (0.845,2.190416) (0.850,2.616645) (0.855,3.057496) (0.860,3.506753) (0.865,3.958316) (0.870,4.406264) (0.875,4.844838) (0.880,5.268578) (0.885,5.672492) (0.890,6.052003) (0.895,6.402995) (0.900,6.721832) (0.905,7.005387) (0.910,7.251051) (0.915,7.456741) (0.920,7.620897) (0.925,7.742475) (0.930,7.820954) (0.935,7.856314) (0.940,7.848656) (0.945,7.798470) (0.950,7.706680) (0.955,7.574625) (0.960,7.404042) (0.965,7.197043) (0.970,6.956085) (0.975,6.683943) (0.980,6.383674) (0.985,6.058985) (0.990,5.714377) (0.995,5.353612) (1.000,4.980516) (1.005,4.598977) (1.010,4.212898) (1.015,3.826154) (1.020,3.442555) (1.025,3.065794) (1.030,2.699871) (1.035,2.349246) (1.040,2.016412) (1.045,1.703616) (1.050,1.412947) (1.055,1.146290) (1.060,0.905291) (1.065,0.691329) (1.070,0.505490) (1.075,0.348546) (1.080,0.220936) (1.085,0.122753) (1.090,0.053723) (1.095,0.013177) (1.100,0.000000)};
\draw[teal!83!black,very thick] plot coordinates {(0.800,0.000000) (0.805,0.009811) (0.810,0.038024) (0.815,0.082958) (0.820,0.143039) (0.825,0.216740) (0.830,0.302543) (0.835,0.398929) (0.840,0.504362) (0.845,0.617293) (0.850,0.736162) (0.855,0.859404) (0.860,0.985457) (0.865,1.112792) (0.870,1.240353) (0.875,1.367075) (0.880,1.491570) (0.885,1.612473) (0.890,1.728475) (0.895,1.838338) (0.900,1.940904) (0.905,2.035106) (0.910,2.119975) (0.915,2.194688) (0.920,2.258595) (0.925,2.311070) (0.930,2.351604) (0.935,2.379815) (0.940,2.395473) (0.945,2.398628) (0.950,2.389318) (0.955,2.367682) (0.960,2.333984) (0.965,2.288607) (0.970,2.232051) (0.975,2.164925) (0.980,2.087944) (0.985,2.001932) (0.990,1.907821) (0.995,1.806595) (1.000,1.699304) (1.005,1.587052) (1.010,1.470988) (1.015,1.352289) (1.020,1.232168) (1.025,1.111844) (1.030,0.992528) (1.035,0.875448) (1.040,0.761738) (1.045,0.652480) (1.050,0.548735) (1.055,0.451518) (1.060,0.361783) (1.065,0.280413) (1.070,0.208208) (1.075,0.145878) (1.080,0.094034) (1.085,0.053185) (1.090,0.023727) (1.095,0.005943) (1.100,-0.000000)};
\draw[orange!85!black,very thick] plot coordinates {(0.800,0.000000) (0.805,0.005394) (0.810,0.020377) (0.815,0.043371) (0.820,0.073004) (0.825,0.108047) (0.830,0.147370) (0.835,0.189924) (0.840,0.234727) (0.845,0.280854) (0.850,0.327434) (0.855,0.373647) (0.860,0.418723) (0.865,0.461961) (0.870,0.503128) (0.875,0.542139) (0.880,0.578554) (0.885,0.611946) (0.890,0.641940) (0.895,0.668216) (0.900,0.690507) (0.905,0.708598) (0.910,0.722331) (0.915,0.731667) (0.920,0.736745) (0.925,0.737591) (0.930,0.734269) (0.935,0.726886) (0.940,0.715609) (0.945,0.700766) (0.950,0.682602) (0.955,0.661368) (0.960,0.637339) (0.965,0.610813) (0.970,0.582101) (0.975,0.551530) (0.980,0.519434) (0.985,0.486160) (0.990,0.452067) (0.995,0.417494) (1.000,0.382777) (1.005,0.348258) (1.010,0.314273) (1.015,0.281123) (1.020,0.249098) (1.025,0.218456) (1.030,0.189422) (1.035,0.162202) (1.040,0.136947) (1.045,0.113801) (1.050,0.092829) (1.055,0.074062) (1.060,0.057515) (1.065,0.043182) (1.070,0.031035) (1.075,0.021029) (1.080,0.013095) (1.085,0.007145) (1.090,0.003070) (1.095,0.000739) (1.100,-0.000000)};
\foreach \i/\y/\col in {1/7.6/blue!72!black,2/5.6/teal!83!black,3/3.6/orange!85!black}{
\draw[\col,very thick] (1.116,\y)--(1.138,\y) node[right] {$1000\,\delta k_{\i}$};}
\end{tikzpicture}
\end{center}

We check that the new branches really define a dispersion. The following bounds can be checked by evaluation at the ends of the energy interval and by taking the extrema of the quadratic derivatives of the cubics on the segments met by each branch.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|c|c|c|}
\hline
Branch&$1$&$2$&$3$\\ \hline
$k_i$ & $[0.49,0.80]$ & $[1.40,1.79]$ & $[2.04,2.26]$\\
$|de/dk|$ & $[0.45,1.65]$ & $[0.52,0.92]$ & $[0.47,1.62]$\\ \hline
\end{tabular}
\end{center}
Write $f=F_1'$. At $v=0$ the loss of first moment is between $0$ and $1.79^2u$, by integrating $f(y+t)-f(x+t)$ from $0$ to $u$ and using $f(x)\geq0.49^2$. Up to $v=0.014$ the derivative with respect to $v$ is
\[
 f(\widetilde z)-f(\widetilde y)\geq
 2.04^2-(1.79^3+3\cdot0.017)^{2/3}>0.93 .
\]
This proves existence and uniqueness in that range. The 3 new wave numbers are still ordered and below the cutoff. For the derivative in energy we have
\[
\begin{split}
 (f(\widetilde z)-f(\widetilde y))v'
  ={}&(f(x)-f(\widetilde x))x'+(f(\widetilde y)-f(y))y'\\
   &+(f(z)-f(\widetilde z))z'+(f(\widetilde y)-f(\widetilde x))u'.
\end{split}
\]
Here $|u'|\leq0.01\pi$, $f'(t)=2/(3t)^{1/3}$ and $|x'|=k_1^2/|de/dk|$ on the first branch, with the analogous formulas on the other 2. Inserting the bounds in the table gives $|v'|<0.46$. In particular $\widetilde x',-\widetilde y',\widetilde z'$ are strictly positive. Both $u,v$ and their first derivatives vanish at the ends. This produces a second $C^1$ dispersion, with the same cutoff and the same turns as the first one.

\subsection*{What precision would we need?}

Write $\delta$ for the second value minus the first one. Inside the interval $\delta B$ and $\delta M_2$ are positive by Sections 9 and 5, respectively. On returning to momentum and energy in SI units the differences are given by
\[
\begin{split}
 \delta G&=\frac{A k_B}4\int(\beta e)^2 f_\beta(e)(1+f_\beta(e))\delta B(e)\,de,\\
 \delta\chi_3&=\frac A{30}\int f_\beta^{(4)}(e)\delta M_2(e)\,de .
\end{split}
\]
The second formula is the integration by parts of Section 6. There is no cancellation between different energy intervals in either integral. In particular a single exact value of either response at any positive temperature would separate this pair.

We give $G$ per unit area in $\mathrm{W}/(\mathrm{m}^2\,\mathrm{K})$. The next column gives the percentage of $G$ from $k\geq1.103$ inverse Angstroms. The last 2 columns are relative changes in parts per million.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|r|r|r|r|}
\hline
$T$ (K)&$G$&High $k$ (\%)&$10^6\delta G/G$&$10^6\delta\chi_3/\chi_3$\\ \hline
$0.6$&$37474$&$3.74$&$13.2$&$244.9$\\
$0.8$&$124727$&$31.76$&$175.6$&$334.5$\\
$1.0$&$449729$&$63.00$&$439.7$&$379.7$\\
$1.2$&$1312599$&$78.05$&$618.4$&$394.3$\\ \hline
\end{tabular}
\end{center}
At $0.6$ K almost all the conductance comes from the low momentum branch, whereas the high momentum region supplies over $99\%$ of $\chi_3$. Upon warming, the ordering of the relative changes reverses. This gives a reason to consider both measurements even though either suffices in the exact reconstruction theorem.

Suppose the absolute error of a reading is at most $\varepsilon$ and both predictions are exact. The 2 intervals of possible readings are disjoint precisely when the predicted separation exceeds $2\varepsilon$. Thus at $1$ K the tolerances for this pair, relative to the first prediction, are about $220$ and $190$ parts per million respectively. These numbers pertain to $G$ and $\chi_3$ themselves. For example, at a velocity scale of $1$ m/s the difference of the cubic terms, relative to the linear superfluid current with $v_n=0$, is only about $5.6\cdot10^{-9}$ at $1$ K. In an experiment one must include uncertainties in the reference spectrum and in the apparatus.

The program \texttt{transport.py} integrates the original conductance in wave number and the differences in energy, splitting at every intervening knot. Changing from $24$ to $48$ Gauss-Legendre nodes per panel changes the integrals by less than $10^{-9}$ in relative value. The comparison tests quadrature on this prescribed pair. Neither member is intended as a second fit to the neutron observations.

How plausible is free flight at these temperatures? To give an order of magnitude, the roton-roton contribution to the linewidth in the fit of F{\aa}k et al.\ \cite{FK} gives at $1$ K
\[
 \Gamma/k_B\simeq49.6\cdot1.06\exp(-8.622)\ {\rm K}
 \simeq 0.0095\ {\rm K}.
\]
With their effective mass $0.144$ times the atomic mass, $\sqrt{k_BT/m_r}$ is about $120$ m/s. Multiplying by $\hbar/\Gamma$ gives a length of order $0.1$ micron. This is a scale inferred from a spectral width. The transport mean free path and the transmission of a particular opening require further information. The higher temperature entries above are ideal flux predictions. On cooling, scattering by thermal rotons decreases rapidly but the separation in $G$ falls to $13$ parts per million at $0.6$ K.

\subsection*{A change of sign}

We now impose the entropy constraint of Section 10 on the original interpolated curve. Here are the results of \texttt{constraint.py}, with both coefficients in $\mathrm{kg}\,\mathrm{s}^2/\mathrm{m}^5$. For comparison the last column uses the steady density correction at fixed $T$, taking $\partial_\rho\rho_s=1$ and $a_T=c^2$ with $c=238.3$ m/s. This column only gives a scale. Our spectrum at a single density cannot supply these derivatives.

\begin{center}
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{|c|r|r|r|r|}
\hline
$T$ (K)&$\chi_3$&$\chi_3^S$&$\chi_3^S/\chi_3$&$\rho/(2c^2\chi_3)$\\ \hline
$0.6$&$2.347\cdot10^{-5}$&$1.862\cdot10^{-5}$&$0.793$&$54.44$\\
$0.8$&$4.226\cdot10^{-4}$&$8.488\cdot10^{-5}$&$0.201$&$3.02$\\
$1.0$&$2.133\cdot10^{-3}$&$-1.229\cdot10^{-4}$&$-0.058$&$0.60$\\
$1.2$&$5.829\cdot10^{-3}$&$-5.390\cdot10^{-4}$&$-0.092$&$0.22$\\ \hline
\end{tabular}
\end{center}

Between $0.8$ and $1$ K the initial slope of $j(v)/v$ as a function of $v^2$ changes sign at fixed $S,\rho$. For this interpolation we find a zero at approximately $0.922$ K. The dashed line shows the acoustic value $1/9$ of the ratio.

\begin{center}
\begin{tikzpicture}[x=10.4cm,y=3.45cm,font=\small]
\draw[->] (.2,-.113)--(.2,1.08) node[above] {$\chi_3^S/\chi_3$};
\draw[->] (.2,0)--(1.265,0) node[right] {$T$ (K)};
\foreach \x in {0.2,0.4,0.6,0.8,1,1.2}{\draw (\x,0)--(\x,-.021) node[below,yshift=-8pt] {\x};}
\foreach \y in {0,0.5,1}{\draw[gray!25] (.2,\y)--(1.2,\y);\node[left] at (.2,\y){\y};}
\draw[orange!85!black,thick,dashed] (.2,.1111111)--(1.2,.1111111);
\draw[teal!85!black,very thick] plot coordinates {(0.200,0.1099134) (0.210,0.1099565) (0.220,0.1100088) (0.230,0.1100741) (0.240,0.1101644) (0.250,0.1103128) (0.260,0.1106031) (0.270,0.1112259) (0.280,0.1125806) (0.290,0.1154383) (0.300,0.1211756) (0.310,0.1320442) (0.320,0.1513565) (0.330,0.1833025) (0.340,0.2319909) (0.350,0.2995183) (0.360,0.3837789) (0.370,0.4777973) (0.380,0.5718638) (0.390,0.6572710) (0.400,0.7289309) (0.410,0.7855965) (0.420,0.8285572) (0.430,0.8601672) (0.440,0.8828734) (0.450,0.8987680) (0.460,0.9094693) (0.470,0.9161547) (0.480,0.9196439) (0.490,0.9204841) (0.500,0.9190229) (0.510,0.9154644) (0.520,0.9099121) (0.530,0.9024018) (0.540,0.8929256) (0.550,0.8814523) (0.560,0.8679427) (0.570,0.8523630) (0.580,0.8346948) (0.590,0.8149443) (0.600,0.7931484) (0.610,0.7693786) (0.620,0.7437437) (0.630,0.7163888) (0.640,0.6874931) (0.650,0.6572658) (0.660,0.6259395) (0.670,0.5937638) (0.680,0.5609971) (0.690,0.5278993) (0.700,0.4947241) (0.710,0.4617130) (0.720,0.4290892) (0.730,0.3970543) (0.740,0.3657850) (0.750,0.3354316) (0.760,0.3061181) (0.770,0.2779423) (0.780,0.2509775) (0.790,0.2252743) (0.800,0.2008630) (0.810,0.1777561) (0.820,0.1559508) (0.830,0.1354315) (0.840,0.1161719) (0.850,0.0981378) (0.860,0.0812884) (0.870,0.0655781) (0.880,0.0509584) (0.890,0.0373785) (0.900,0.0247867) (0.910,0.0131313) (0.920,0.0023610) (0.930,-0.0075745) (0.940,-0.0167240) (0.950,-0.0251345) (0.960,-0.0328511) (0.970,-0.0399169) (0.980,-0.0463729) (0.990,-0.0522577) (1.000,-0.0576080) (1.010,-0.0624581) (1.020,-0.0668405) (1.030,-0.0707855) (1.040,-0.0743216) (1.050,-0.0774754) (1.060,-0.0802718) (1.070,-0.0827340) (1.080,-0.0848837) (1.090,-0.0867413) (1.100,-0.0883254) (1.110,-0.0896539) (1.120,-0.0907430) (1.130,-0.0916081) (1.140,-0.0922635) (1.150,-0.0927224) (1.160,-0.0929972) (1.170,-0.0930995) (1.180,-0.0930402) (1.190,-0.0928292) (1.200,-0.0924759)};
\fill[red!75!black] (.9223036,0) circle (1.7pt);
\draw[red!75!black,thin] (.93,.025)--(1.02,.34) node[above] {$0.922$ K};
\end{tikzpicture}
\end{center}

As a check, we solved the entropy equation directly by Newton iteration with the angular distributions of Section 2. For $Q(w)=(j_0(T(w),w)/w-\rho_n)/w^2$ the combination $(4Q(w)-Q(2w))/3$ cancels the first error term. With $w=0.25$ m/s, $16$ angular nodes and $64$ nodes per momentum panel, the discrepancy at all 4 temperatures is below $10^{-6}\chi_3$.

At $1$ K and $V=1$ m/s, the leading term of $H/V$ for a linear spring is $-4.62\cdot10^{-7}$ at fixed temperature and $+2.66\cdot10^{-8}$ at fixed entropy density. By Corollary \ref{entropyrecovery} the absolute separation of the 2 cubic coefficients in our comparison is unchanged, even at a zero of $\chi_3^S$. At $1$ K the entire error budget for distinguishing the curves is about $4.05\cdot10^{-7}$ in the units of the table. This must also cover any uncertainty in converting the measurement to fixed $T,\rho$.

\subsection*{A check on the resonator}

For a separate test, choose velocity units in which $\alpha=1$ in Section 10. Take the exact polynomials $f(z)=z+\eta z^3$, $g(v)=v-v^3$. For peak velocity $a$ we integrate from $(a,0)$ to the first zero of $v$, which gives a quarter period by symmetry. Compute the Fourier coefficients from the orbit and put
\[
 d=\frac{\Omega-1}{V^2},\qquad h=\frac{H}{V^3},\qquad
 \widehat\alpha=-2d-8h .
\]
The first 2 numerical columns below are for $a=0.05$. The last 3 give the recovered coefficient as we halve the peak velocity twice.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|c|r|r|r|r|r|}
\hline
 & & &\multicolumn{3}{c|}{$\widehat\alpha$}\\
$\eta$&$d$&$h$&$a=0.10$&$a=0.05$&$a=0.025$\\ \hline
$-1$&$-0.75012$&$0.06265$&$0.996220$&$0.999061$&$0.999766$\\
$0$&$-0.37515$&$-0.03130$&$1.002828$&$1.000704$&$1.000176$\\
$1$&$-0.00187$&$-0.12459$&$1.001976$&$1.000475$&$1.000118$\\
$2$&$0.36973$&$-0.21723$&$0.994104$&$0.998402$&$0.999593$\\ \hline
\end{tabular}
\end{center}
At $\eta=1$ the information comes almost entirely from the third harmonic. At $\eta=2$ the frequency shift even has the opposite sign from that with the linear spring. The program \texttt{resonator.py} uses 4th order Runge-Kutta integration, bisection for the quarter period and equally spaced phases. Doubling the number of steps per quarter from $256$ to $512$ changes the numbers before rounding by less than $10^{-7}$. This calculation concerns the ideal instrument with noiseless readings.

\section{Interacting excitations}

We return to the physical meaning of the inverse problem. Suppose that a sufficiently accurate resonator has been built and that the coefficient of the cubic term of the relative current is known at fixed density. How much does it tell us about the spectrum of a single excitation?

\subsection*{An ambiguity in the potential}

Consider the potential $\Phi$ of Section 2 with an additional term
\[
 \Phi_{\rm int}(T,\rho,w)=\frac14\lambda(T,\rho)w^4.
\]
At rest this term vanishes with all its temperature and density derivatives, and it contributes nothing to $\rho_n$. Both linear sound speeds are unchanged. Its contribution to $\chi_3$ is exactly $\lambda$. For any 2 of the families in Corollary \ref{invisible} we may take $\lambda$ equal to the difference of the cubic coefficients and make this last measurement agree as well.

This is a statement about the freedom in a thermodynamic function. Whether a microscopic interaction could give the required correction is quite another matter. For example, Mishra and Bedell \cite{MB} use a theory of interacting rotons to calculate the velocity dependence of the superfluid density. There are also interactions between rotons and phonons. The measurements of F{\aa}k, Keller, Zhitomirsky and Chernyshev \cite{FK} show that even the position and the width of the roton peak have different temperature dependences.

There is one useful mathematical distinction here. An error which is small compared with the contribution of a single roton can still hide changes higher up the descending branch. An error which has a sufficiently high activation energy cannot do this. We make the distinction precise for the inverse problem of Section 4.

\subsection*{The first energy at which 2 curves disagree}

We will use an elementary fact about moments of a signed measure. Cancellations are allowed, even infinitely many sign changes near the end of the support.

\begin{lem}\label{support}
Let $\nu$ be a finite real signed measure on $[0,1]$ with moments $a_n$. If
\[
 \limsup_{n\to\infty}|a_n|^{1/n}\leq r
\]
for some $0\leq r<1$, then $\nu$ is supported on $[0,r]$.
\end{lem}
\begin{proof}
For $|z|>1$ we have
\[
 \int\frac{d\nu(x)}{z-x}=\sum_{n\geq0}\frac{a_n}{z^{n+1}}.
\]
The right hand side is analytic for $|z|>r$ and real for $z>r$. By analytic continuation from the upper half-plane the imaginary part on the left at $z=t+i\varepsilon$ tends uniformly to zero on compact subintervals of $t>r$ as $\varepsilon\downarrow0$. Multiply its negative by $\varphi(t)/\pi$ for a continuous function supported on such an interval and integrate. The result is the integral against $\nu$ of the convolution of $\varphi$ with
\[
 \frac1\pi\frac{\varepsilon}{t^2+\varepsilon^2}.
\]
This convolution converges uniformly to $\varphi$, by splitting at any fixed distance from zero and using uniform continuity. Thus the integral of $\varphi$ against $\nu$ vanishes. We can take the test interval across $1$ as well.
\end{proof}

Set $\beta_n=n\beta_0$, $\beta_0>0$. We compare the ideal responses of 2 curves. In the following statement the observables are again regarded as functions of inverse temperature.

\begin{thm}\label{activation}
Take $D>0$ and choose one of the pairs
\[
 (Y,M)=(C_V,M_0),\quad(\rho_n,M_1),\quad(\chi_3,M_2)
\]
for $2$ admissible dispersions. Then $M$ and $\widetilde M$ agree for $0\leq e<D$ if and only if
\[
 \limsup_{n\to\infty}|Y(\beta_n)-\widetilde Y(\beta_n)|^{1/n}
 \leq\exp(-\beta_0D).
\]
In particular polynomial factors in $\beta_n$ multiplying an error of order $\exp(-\beta_nD)$ do not affect the conclusion.
\end{thm}
\begin{proof}
Suppose the moments agree below $D$. In the integrals of Proposition \ref{responses} only energies at least $D$ remain. For $\beta\geq\beta_0$ all Bose denominators written in terms of $\exp(-\beta e)$ are bounded away from zero there. We can bound the integrands in absolute value by a constant times
\[
 (1+\beta^3)(1+e^2)\exp(-\beta_0 e)\exp(-(\beta-\beta_0)D)
\]
against the sum of the 2 positive measures. The energy integral is finite by the linear lower bounds on the dispersions. Taking roots gives the estimate.

Conversely, for every $0<d<D$ the measurement differences are bounded by $C_d\exp(-n\beta_0d)$. Apply Theorem \ref{mob} to their difference, remembering that $D_2=6\chi_3$. The sums over multiples of $n$ are bounded by a constant times
\[
 \sum_{l\geq1}\exp(-ln\beta_0d)=
 \frac{\exp(-n\beta_0d)}{1-\exp(-n\beta_0d)} .
\]
Thus the same exponential bound holds for the differences of $H_j(n\beta_0)$. These are the moments of order $n-1$ of the difference of the measures in Theorem \ref{haus}. By Lemma \ref{support} their difference is supported on $[0,\exp(-\beta_0d)]$. Undo the positive weight and the change of variables on $0<e<d$. The measures $dM,d\widetilde M$ agree there and have no atom at zero. Let $d$ increase to $D$.
\end{proof}

For example, suppose the first 2 responses are known in the independent model and the third one contains an unknown correction. The first 2 determine the turning energies. Indeed, by Section 5 the strict inequality $M_1(e)>F_1(M_0(e))$ holds precisely for $\Delta<e<\Lambda$. If every allowed correction is bounded by a power of $\beta$ times $\exp(-\beta\Lambda)$, any 2 explanations of the observations have the same $M_2$ below $\Lambda$. This suffices for the entire curve, since above the maxon the sublevel is an initial interval. If all 3 responses carry corrections of this size, we can still recover the sublevels below $\Lambda$ for competitors with this common maxon energy.

The threshold in the first assertion is exact for this class of errors. If $D<\Lambda$, choose a nonzero change in Theorem \ref{freedom} supported strictly between $\max(D,\Delta)$ and $\Lambda$. It preserves $M_0,M_1$ everywhere. Its effect on $\chi_3$ is exponentially smaller than $\exp(-\beta D)$ and can be absorbed into the allowed correction.

\subsection*{What happens to our pair at low temperature?}

Consider again the 2 curves of Section 11. The first energy at which a difference can occur is $l=0.8$ meV. This is above the roton minimum. In consistent physical units there are constants $b,c>0$ such that, as $t\downarrow0$,
\[
 \delta B(l+t)\sim b t^2,\qquad
 \delta M_2(l+t)\sim c t^2.
\]
Indeed the displacement $u$ in volume coordinates has a quadratic zero at $l$. The derivative of $B$ with respect to $u$ at fixed $M_0,M_1$ is strictly positive there, since each radius has positive derivative. By Lemma \ref{fiber} the same holds for $M_2$. Both derivatives are continuous near this regular level, which gives the equivalences.

Thus as $\beta\to\infty$ the absolute differences have the asymptotics
\[
 \delta G\sim\frac{A k_B l^2 b}{2\beta}\exp(-\beta l),\qquad
 \delta\chi_3\sim\frac{Ac\beta}{15}\exp(-\beta l).
\]
To see this, replace $f_\beta(1+f_\beta)$ and $f_\beta^{(4)}$ in Section 11 by $\exp(-\beta e)$ and $\beta^4\exp(-\beta e)$, respectively. The relative errors are uniformly $O(\exp(-\beta l))$ on the contributing interval. Now set $s=\beta(e-l)$ and use $\int_0^\infty s^2\exp(-s)\,ds=2$. Dominated convergence applies since both differences divided by $(e-l)^2$ are bounded.

The 2 experiments see exactly the same activation energy. Their powers of temperature differ by $2$. Decreasing the temperature indefinitely makes either experiment very insensitive to this change of spectrum, even with the roton peak itself perfectly resolved.

\subsection*{Back to helium}

For the values of Section 2 we have, in meV,
\[
 \Delta=0.7418,\qquad \Lambda=1.191,\qquad 2\Delta=1.4836 .
\]
Thus the whole interval of ambiguity lies below the energy of 2 independent rotons at their minimum. A correction starting at that energy would be harmless for exact identification in the sense above. A roton accompanied by a phonon of arbitrarily small momentum has no such separation in energy. Even a small power-law error in subtracting a purely acoustic contribution would overwhelm the required exponential accuracy.

\begin{question}
For interacting excitations in helium II, can one combine response coefficients so that, after accounting for the phonons, the unknown part has activation energy at least $\Lambda$?
\end{question}

Even in the independent model we are left with a question about the apparatus.

\begin{question}
Can one measure the isothermal $\chi_3(T)$ at fixed density in helium II with separate error bounds for the flow profile, thermal drift and vortex motion?
\end{question}

It would already be interesting to compare a few such values with the prediction from a neutron spectrum. The comparison would test the model in the part of the curve where heat capacity and both sounds can remain completely silent.

\end{document}